\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[sc]{mathpazo}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}

\usetikzlibrary{decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usepackage[ruled,vlined,linesnumbered]{algorithm2e}
\definecolor{accent}{HTML}{4B2E83}
\definecolor{ours}{HTML}{5B3FA8}
\definecolor{slate}{HTML}{4A5568}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{pdftitle={Four Deterministic Results on Subset Sum},pdfauthor={Dimche Kostadinov},pdfsubject={Exact exponential algorithms},pdfkeywords={Subset Sum, exact algorithms, counting, derandomization, meet in the middle, random instances, weight reduction}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ZM}{\Z/M\Z}
\newcommand{\Ostar}{O^{*}}
\newcommand{\floor}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1 \right\rceil}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cube}{\{0,1\}}
\newcommand{\bone}{\mathbf{1}}
\newcommand{\xor}{\oplus}
\newcommand{\piL}{\pi_{\mathrm L}}
\newcommand{\piR}{\pi_{\mathrm R}}
\newcommand{\mup}{\mu_{p}}
\newcommand{\mul}{\mu_{\lambda}}
\newcommand{\Dch}{D_{\mathrm{ch}}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\Ph}{\Phi}
\newcommand{\Pz}{\Phi_{0}}
\newcommand{\wsg}{w_{r}}
\newcommand{\hx}{\hat x}
\newcommand{\hy}{\hat y}
\newcommand{\tx}{\tilde x}
\DeclareMathOperator{\EE}{\mathbb{E}}

\setlist[enumerate]{topsep=3pt,itemsep=2pt}
\setlist[itemize]{topsep=3pt,itemsep=2pt}

\newcommand{\mult}{\operatorname{mult}}
\newcommand{\occ}{\operatorname{occ}}

\newcommand{\DR}{D_{\mathrm R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Zs}{\mathcal{Z}}
\newcommand{\Cn}{C}
\newcommand{\Dm}{D_m}
\newcommand{\vt}{\nu_2}

\newcommand{\CW}{C}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\Hb}{H}
\newcommand{\E}{\mathbb{E}}
\DeclareMathOperator{\Prob}{\mathbb{P}}

\crefname{part}{Part}{Parts}
\title{\textbf{Four Deterministic Results on Subset Sum}\\[4pt]
\large Random weights, exact counting, small space, and the size of the numbers}
\author{Dimche Kostadinov\thanks{Independent researcher, Zurich, Switzerland. This work was done in a
private capacity. \Cref{app:status} states what has been checked, by whom and how, and
describes the use of AI tools.}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent
\textsc{Subset Sum} asks whether some of $n$ given integers add up to a target $T$. The
classical \emph{meet in the middle} algorithm solves it in time $2^{n/2}$, and for
deterministic algorithms this bound has been hard to move. This paper collects four results
around that bound. Each is deterministic and each is proved in full.
\begin{enumerate}[label=\textbf{\Roman*.},leftmargin=2.2em]
\item \emph{Random weights, any target.} For $n$ random integers of $0.51n$ bits, one
algorithm answers every target exactly, with a certified NO, in time $O^*(2^{0.255n})$ with
high probability over the weights; on every input it is correct and never slower than
$O^*(2^{n/2})$.
\item \emph{Exact counting.} Solutions can be counted in time
$O^*(\min\{2^{n/2},\,2^{2n/5}\Delta^{2/5}\})$, where $\Delta$ is the largest number of subsets
sharing one sum; $\Delta$ need not be known. For distinct subset sums this is $O^*(2^{0.4n})$.
\item \emph{Worst case, small space.} \textsc{Subset Sum} can be decided, and a solution
found, in time $O^*(2^{0.4967n})$ and space $O^*(2^{0.3096n})$ on every input.
\item \emph{The size of the numbers.} Counting solutions for integers of arbitrary length
reduces, deterministically and in polynomial time, to counting on instances with
$n+O(\sqrt n\log n)$ positive numbers that sum to a power of two, with the target at half
the total.
\end{enumerate}
The four parts can be read independently. They are ordered so that each one adds one idea to
the previous ones: cutting lists instead of sums, replacing a solution by a nearby
representative, hashing without randomness, and finally trading the length of the numbers
for adaptive counting queries. \Cref{sec:guide} is a reading guide, and \cref{app:status}
states exactly what has and has not been verified.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Overview and reading guide}\label{sec:guide}

\subsection{The problem and the barrier}

We are given integers $w_1,\dots,w_n$ and a target $T$, all written in binary. A
\emph{solution} is a choice $x\in\{0,1\}^n$ with $\sum_iw_ix_i=T$. Trying all $2^n$ choices is
the trivial algorithm. \emph{Meet in the middle}~\cite{HS74} does better with one idea: split
the items into two halves, list the $2^{n/2}$ sums of each half, sort one list, and for every
sum $s$ of the other half look up $T-s$. This takes time and space about $2^{n/2}$, and the
space can be reduced to $2^{n/4}$~\cite{SS81}.

For forty years no algorithm was known that beats $2^{n/2}$ on every input. This changed
recently for randomized algorithms~\cite{RW26,LY26}, and deterministic algorithms followed
with exponents just below one half. The questions studied here are what determinism can
achieve near this barrier, and what exactly makes an instance hard: the structure of its
subset sums, the randomness of its weights, or the length of its numbers.

Throughout, $O^*$ hides factors polynomial in the input length. All algorithms in this paper
are deterministic: they use no random bits, and their answers are always correct.

\subsection{The four results}

\Cref{tab:four} states the four results side by side, and \cref{fig:map} shows how each of them
modifies meet in the middle. The precise statements are the first theorem of each part.

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.25}
\small
\begin{tabular}{@{}p{0.7cm}p{3.4cm}p{5.6cm}p{4.2cm}@{}}
\toprule
Part & Question & Result & Main new tool\\
\midrule
I & Are random instances easy for \emph{every} target, including those with no
solution? & Time and space $O^*(\sqrt M)=O^*(2^{0.255n})$ per target for weights uniform
in $\{1,\dots,M\}$, $\log M=0.51n$, with high probability; always correct
(\cref{R:thm:main}) & The cut lemma: keep the $K$ cheapest partial sums on each side of a
moving cut\\
II & Can solutions be \emph{counted} below $2^{n/2}$ without randomness? & Time
$O^*(\min\{2^{n/2},2^{2n/5}\Delta^{2/5}\})$, with $\Delta$ the largest number of subsets
sharing a sum (\cref{C:thm:main}) & Balanced representatives with an ownership rule; a
deterministic hash\\
III & How little space suffices below $2^{n/2}$ in the worst case? & Decision and witness in
time $O^*(2^{0.4967n})$ and space $O^*(2^{0.3096n})$ (\cref{T:thm:main}) & Signed labels
evaluated depth-first; a numerical certificate\\
IV & Does the \emph{length} of the numbers matter for counting? & Deterministic reduction to
$n+O(\sqrt n\log n)$ numbers of the same number of bits, with one fixed target
(\cref{W:thm:exact,W:thm:approx}) & The merge lemma: two equations become one with a short
multiplier\\
\bottomrule
\end{tabular}
\caption{The four results. Parts I--III are algorithms; Part IV is a reduction.}
\label{tab:four}
\end{table}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw=accent,rounded corners=3pt,align=center,inner sep=5pt,text width=3.9cm,fill=accent!5},
  mid/.style={draw=black!60,rounded corners=3pt,align=center,inner sep=6pt,text width=3.3cm,fill=black!4},
  arr/.style={-{Stealth[length=2mm]},black!60}]
\node[mid] (m) at (0,0) {\textbf{Meet in the middle}\\ two lists of $2^{n/2}$ sums};
\node[box] (a) at (-5.2,1.7) {\textbf{Part I}\\ shorten the lists:\\ keep the $K$ cheapest sums};
\node[box] (b) at (5.2,1.7) {\textbf{Part II}\\ shorten the lists:\\ one representative near every choice};
\node[box] (c) at (5.2,-1.7) {\textbf{Part III}\\ do not store the second list:\\ rebuild it from labels};
\node[box] (d) at (-5.2,-1.7) {\textbf{Part IV}\\ shorten the numbers:\\ merge equations by counting};
\draw[arr] (m) -- (a); \draw[arr] (m) -- (b); \draw[arr] (m) -- (c); \draw[arr] (m) -- (d);
\draw[arr,dashed] (b) -- node[right,font=\scriptsize,text=black!70]{hash, signed changes} (c);
\end{tikzpicture}
\caption{How the parts relate to meet in the middle. Part III reuses two tools of Part II.}
\label{fig:map}
\end{figure}

\subsection{The ideas, in the order in which they appear}

\paragraph{Cut the lists, not the sums (Part I).}
Meet in the middle fails to be fast because its lists are long. If only the $K$ smallest sums
are kept on each side, a solution may be lost. Part I shows that the loss can be detected:
either the shortened search is provably complete, or the input has at least $(K+1)^2$ subsets
of sum at most $T$. For random weights the second case happens only when solutions are so
plentiful that a short prefix of the items already contains one, and a Fourier argument makes
this precise for all targets simultaneously.

\paragraph{Replace a solution by a nearby representative (Part II).}
A different way to shorten a list is to store, in place of all $2^m$ choices on a block of
$m$ items, a polynomial number of words such that every choice is within Hamming distance
$m/2$ of one of them. A solution is then a stored word plus a \emph{signed change}. To count
solutions exactly, each solution must be produced by exactly one stored word; an ownership
rule arranges this. The lists are aligned by a hash function that is constructed bit by bit,
with no randomness.

\paragraph{Do not store what can be rebuilt (Part III).}
In the worst case the list of signed changes is the largest object. Part III never stores it.
The compatibility of a word and a change is expanded into a signed sum over short
\emph{labels}; the search walks through the labels of the stored side depth-first and, at
each leaf, rebuilds exactly those changes that fit. Which expansion to use at each step is
decided by a rule whose correctness rests on $132$ explicit numerical inequalities.

\paragraph{The length of the numbers is not the difficulty (Part IV).}
All algorithms above cost time exponential in $n$, whatever the size of the numbers. Part IV
shows that, for counting, nothing is lost by assuming that the numbers have about $n$ bits
and a very rigid form. The tool is a way to combine two linear equations into one whose
coefficients are barely longer, using counting queries to choose the multiplier one bit at a
time.

\paragraph{A principle shared by all four parts.}
Each part contains a step of the same shape: a nonnegative integer quantity is shown to
shrink by a constant factor, or to be squared, at every step, until it is below one, and is
therefore zero. In Part I it is the number of unreachable targets, in Parts II and III the number of
requests that the hash has not yet served, and in Part IV the number of spurious solutions of a
merged equation.

\subsection{How to read this paper}

Each part is self-contained: it has its own introduction with the precise statement,
a comparison with earlier work, an outline of the proof, and its own notation. Results are
numbered by section, so \cref{R:lem:cut} is in \cref{R:sec:cut}.
\begin{itemize}
\item \emph{For a first impression}, read this section and the first section of each part.
\item \emph{For the shortest complete proof}, read Part I up to the cut lemma
(\cref{R:sec:cut}) and Part IV up to the merge lemma (\cref{W:sec:merge}); both are elementary
and take two pages each.
\item \emph{For the algorithms near the barrier}, read Part II before Part III. Part III is the
longest and most technical part; its \cref{T:sec:intro} explains the pipeline before the
details begin.
\item \emph{For limits}, each part ends with what its method cannot do: a family of hard
instances in Part I (\cref{R:sec:limits}), the accounting floor in Part II
(\cref{C:sec:disc}), the open questions of Part III (\cref{T:sec:disc}) and the remarks on
decision oracles in Part IV (\cref{W:sec:conseq}).
\end{itemize}

\subsection{What is not claimed}

The exponents in Parts I--III are positive constants: these are exponential-time algorithms,
and nothing here suggests a subexponential algorithm for \textsc{Subset Sum}. Part I is a
statement about random weights, not about all inputs. Part II improves on meet in the middle
only when $\Delta<2^{n/4}$. Part III improves the exponent $1/2$ by a small amount, and
other recent deterministic algorithms exist; the comparison is in \cref{T:sec:intro}. Part IV
is a reduction that makes polynomially many adaptive counting queries; it is not a kernel and
does not make any instance easier to solve. The polynomial factors hidden by $O^*$ are large
in Parts I and II and are stated there. The results have not been refereed. No claim of
priority is made beyond what each part states about related work.

\clearpage
\part{Random Weights and Adversarial Targets}\label{part:R}

\noindent\fcolorbox{accent!40}{accent!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part I in brief.} Let $M$ be an integer with $\log_2 M=0.51\,n+O(1)$ and draw $w_1,\dots,w_n$ independently and
uniformly from $\{1,\dots,M\}$. We give a deterministic algorithm which, with probability
$1-O(n^{-5})$ over this one draw, answers \emph{every} target $T$ exactly, with a witness on
YES, in time and space $O^*(\sqrt M)=O^*(2^{0.255n})$ per target. On every input the
algorithm is correct and runs in time $O^*(2^{n/2})$. The target may be chosen after the
weights are seen, and no table over targets is built. The algorithm is meet in the middle with
the lists cut down to the $K$ cheapest partial sums on each side of a moving cut; a
deterministic \emph{cut lemma} shows that this either decides the query or exhibits
$(K+1)^2$ subsets with sum at most $T$. The probabilistic part is a \emph{coverage lemma}:
once a prefix of the items carries entropy $\log_2 M+O(\log n)$ at the tilt matched to the
target, every integer near the tilted mean is a subset sum of the prefix and of
$\lceil\log_2 n\rceil$ reserved items. Its proof conditions only on coarse information about
the weights, bounds the high frequencies of a truncated tilted measure by a second moment,
obtains a local limit through an explicit Fourier filter, counts holes by Parseval's identity,
and removes them with the reserved items, whose shifts square the fraction of holes. The
polynomial factor in the running time is large. We also record what transfers to arbitrary
weights and a family of instances on which the cut certificate fails at every subexponential
budget.}}
\bigskip

\section{Part I: the question and the result}\label{R:sec:intro}

Given integers $w_1,\dots,w_n$ and a target $T$, \textsc{Subset Sum} asks for a subset of the
weights with sum exactly $T$. The best worst-case bound for exact algorithms has stood near
$2^{n/2}$ since meet in the middle~\cite{HS74}. For \emph{random} weights the picture is
different, and it depends on the density $n/\log_2 M$, where $M$ bounds the weights. At density
below one, lattice reduction solves almost all instances in polynomial time~\cite{LO85,JW26}; at
density around one, the representation technique finds a planted solution in time
$2^{0.291n}$ and below~\cite{HGJ10,BCJ11,KKL26}; at density above one, Wagner's $k$-tree
algorithm and its rigorous versions find a solution faster still~\cite{Wag02,Lyu05,Sha08,MS12}.
All of these find a solution for a target that is known to have many solutions. None of them
answers NO, and none of them is meant for a target chosen by an adversary after the weights are
seen.

This part is about the other question: for random weights, can \emph{every} target be answered
exactly, with a NO where there is no solution, and faster than meet in the middle? We take the
density $1/0.51\approx1.96$, where the number of subset sums is close to its maximum $nM$ and
targets with no solution exist in abundance.

\begin{theorem}\label{R:thm:main}
Let $M$ be an integer with $\log_2M=0.51\,n+O(1)$, and draw $w_1,\dots,w_n$ independently and
uniformly from $\{1,\dots,M\}$. There is a deterministic algorithm such that, with probability
$1-O(n^{-5})$ over this one draw, every target $T$ is answered exactly, with a witness on YES,
in time and space $O^*(\sqrt M)$. On every input the algorithm is correct and uses time and
space $O^*(2^{n/2})$.
\end{theorem}

Here $O^*$ hides factors polynomial in $n$. Since $\sqrt M=2^{0.255n+O(1)}$, the theorem gives
the exponent $0.255$ with high probability, hence $0.255+\varepsilon$ for every fixed
$\varepsilon>0$. The polynomial factor coming out of the proof is of order $n^{100.5}$ before
the overhead of the search; we have made no attempt to reduce it, and the algorithm never has to
know it, because it doubles its budget until the answer is certain.

\paragraph{What the theorem does not say.}
The bound is a high-probability bound over the weights. It does not give an expected running
time of the same order, because the fallback to $2^{n/2}$ on a bad draw is not excluded from
the expectation. It is not a worst-case result: \cref{R:sec:limits} shows a family of weights on
which the method needs budget $2^{\Omega(n)}$. It also makes no claim about targets with many
solutions beyond what is needed for exactness; for those, the algorithms cited above are faster.

\subsection{Overview}

\paragraph{A deterministic cut (\cref{R:sec:cut}).}
Meet in the middle lists all $2^{n/2}$ partial sums on each side of a cut. We keep only the $K$
cheapest partial sums on every prefix and on every suffix, for all $n$ positions of the cut at
once, and we match the two lists for the target and for the target minus the item at the cut.
A YES found this way is a witness. A NO is certified by a test: if for every position $j$ the
$(K+1)$st smallest sum of the prefix $[1,j]$ plus the $(K+1)$st smallest sum of the suffix
$[j+1,n]$ exceeds $T$, then no solution has escaped the lists. If the test fails at some $j$, the
query is left unresolved, and then $(K+1)^2$ distinct subsets have sum at most $T$. So the
bounded query with budget $K$ is complete whenever fewer than $(K+1)^2$ subsets have sum at most
$T$. This replaces any concentration argument about balanced halves by a counting statement that
holds for every input.

\paragraph{The entropy crossing (\cref{R:sec:alg}).}
Exponential weighting bounds the number of subsets with sum at most $t$ by $2^{F_m(t)}$, where
$F_m$ is a minimum over tilts $u$ of a sum of binary entropies, and $F_m$ grows by at most one
per item. The algorithm reserves the last $r=\lceil\log_2n\rceil$ items and walks through the
prefixes. If $F$ stays below $A=\log_2M+200r$ on the whole input, the bounded query with
$K\approx2^{A/2}$ is complete. Otherwise there is a first prefix where $F$ crosses $A$, and
there $A\le F\le A+1$: the prefix is long enough to carry the target at its own tilt and short
enough that a bounded query on it, at the same budget, is complete. The coverage lemma says
that such a target is a sum of prefix items and reserved items, so one of the $2^r<2n$ reserve
choices yields a witness from the prefix query.

\paragraph{Coverage (\cref{R:sec:cover}).}
The coverage lemma is the probabilistic core. It must hold simultaneously for all prefixes and
all tilts, and it must not be proved target by target, since there are exponentially many
targets. The proof freezes coarse information first: each weight is assigned to one of $n^2$
intervals, and the tilt is rounded to a grid of $O(n^2)$ values. The finite family of pairs
(prefix, grid tilt) is then handled by a union bound. Conditional on the interval labels, the
fine offsets of the weights are independent uniforms on intervals of length $M/(2n^2)$ or more.
The tilted product measure is truncated to a band of subsets whose coarse sums are within
$O(\log n)$ standard units of the mean; the band is determined by the labels, so it is fixed
before the fine offsets are exposed. The conditional second moment of its Fourier transform at
frequencies $|\theta|\ge n^5/M$ is bounded through the full Hamming-distance polynomial, which
gives a bound of order $M^{-1}n^{-60}$ after Markov's inequality. At low frequencies a local
limit theorem gives mass of order $1/(M\sqrt n)$ at every integer near the tilted mean. An
explicit filter with a flat central part separates the two ranges, and Parseval's identity turns
the high-frequency bound into a bound of $Mn^{-50}$ on the number of \emph{holes}, integers in
the window that no retained subset reaches. The reserved items remove the holes: each new item
shifts the whole set of attainable sums, so the holes after it are contained in the intersection
of the old holes with their translate, and in expectation the fraction of holes is squared.
After $r$ items the expected number of holes is below one, so there are none.

\paragraph{Limits (\cref{R:sec:limits}).}
The cut lemma yields, for arbitrary weights, a deterministic bound in terms of a parameter
$\Delta(T)$ which counts distinct partial sums below the target on the two sides of the best
cut. We give an explicit family of NO instances with weights below $2^{0.51n}$ on which
$\Delta(T)\ge2^{\lceil n/4\rceil-2}$ in every ordering of the items, so the cut certificate
cannot by itself give a subexponential algorithm. The same family is dismissed by one modular
test, which shows what the certificate lacks.

\subsection{Related work}

The phase structure of random integer partitioning is understood in detail: Borgs, Chayes and
Pittel~\cite{BCP01} locate the threshold $M\approx2^n/n$ below which perfect partitions exist,
and Borgs, Chayes, Mertens and Pittel~\cite{BCMP04} extend this to constrained partitions. Their
analyses are local limit theorems for one target, the half of the total. Lueker~\cite{Lue98}
showed that $O(\log1/\varepsilon)$ random reals suffice to approximate every point of an
interval within $\varepsilon$ by a subset sum; da Cunha et al.~\cite{dCDGLNV23} give a short
proof. Conlon, Fox and Pham~\cite{CFP21} prove completeness results for random sequences of
$C\log x$ elements, with a large constant $C$. Our coverage lemma is an exact statement, for
every integer target in a window and for all prefixes and tilts at once, at density close to
two. The holes are counted by Parseval's identity rather than bounded one target at a time.

On the algorithmic side, the $k$-tree algorithm~\cite{Wag02} and its analyses for modular
subset sum~\cite{Lyu05,Sha08,MS12,LV24} find a solution in time $M^{1/(1+\log_2k)}$ when the
density allows lists of that size; at our density this is about $2^{0.13n}$, but only for
targets with exponentially many solutions and only with high probability. The representation
technique~\cite{HGJ10,BCJ11} and its recent provable versions~\cite{KKL26} address density one
with a planted solution. Austrin, Kaski, Koivisto and Nederlof~\cite{AKKN16} show that
instances of density at least $1.003$ are the hardest ones for randomized algorithms that beat
meet in the middle in the worst case. Pseudo-polynomial algorithms~\cite{Bri17,JM26} cost at
least $M$ here. For the worst case the best deterministic bounds are of the form
$2^{(1/2-\delta)n}$ for small $\delta$; see Parts~II and~III. We are not aware of an earlier
algorithm that answers every target exactly on random instances in time $M^{1/2+o(1)}$, and we
claim no more than that.

\subsection{Organization}

\Cref{R:sec:cut} defines the bounded query and proves the cut lemma. \Cref{R:sec:alg} states the
algorithm and the coverage lemma and derives \cref{R:thm:main} from the lemma.
\Cref{R:sec:cover} proves the lemma. \Cref{R:sec:limits} contains the transfer to arbitrary weights,
the obstruction, and open questions. \Cref{R:app:checks} describes the computational checks and
the use of AI tools. Logarithms are to base two unless written $\ln$; $\Hb(p)$ denotes the
binary entropy of $p\in[0,1]$.

\section{A deterministic cut and a safe NO test}\label{R:sec:cut}

\paragraph{Masks and lists.}
Let $W=(w_1,\dots,w_m)$ be a list of nonnegative integers. A \emph{mask} is a subset
$z\subseteq\{1,\dots,m\}$, with sum $w(z)=\sum_{i\in z}w_i$; equal sums of different masks are
kept apart. For $t\in\Z$ let
\[
      \CW_W(t)\;=\;\abs{\{z:\ w(z)\le t\}}
\]
count the masks of sum at most $t$. Fix a total order on masks that refines the order by sum,
for instance by sum and then by the integer whose bits are the mask. For an interval $U$ of
positions write $L_K(U)$ for the first $K$ masks of $U$ in this order and $b(U)$ for the sum
of the $(K+1)$st mask of $U$, or $+\infty$ if $U$ has at most $K$ masks. The lists
$L_{K+1}([1,j])$ for all $j$ are computed by merging $L_{K+1}([1,j-1])$ with its translate by
$w_j$ and truncating; the lists $L_{K+1}([j,m])$ likewise from the right. This costs
$O(mK)$ list operations and $O(mK)$ space, plus the cost of arithmetic on the sums.

\paragraph{The bounded query.}
Given $W$, $t$ and $K\ge1$:
\begin{enumerate}
\item If $t<0$ or $t>w(\{1,\dots,m\})$, answer NO.
\item If some mask in $L_K([1,m])$ has sum $t$, answer YES with that mask.
\item For $j=1,\dots,m$ and for $t'\in\{t,\,t-w_j\}$, look for a mask in $L_K([1,j-1])$ and a
mask in $L_K([j+1,m])$ with sums adding to $t'$, by one two-pointer scan of the sorted lists.
If found, answer YES with their union, plus item $j$ when $t'=t-w_j$.
\item If for some $j\in\{1,\dots,m\}$
\begin{equation}\label{R:eq:cut}
      b([1,j])+b([j+1,m])\;\le\;t ,
\end{equation}
answer UNRESOLVED. Otherwise answer NO.
\end{enumerate}
Empty intervals have the empty mask only, with sum $0$.

\begin{lemma}[Cut lemma]\label{R:lem:cut}
Every YES and every NO of the bounded query is correct. If the query answers UNRESOLVED then
$\CW_W(t)\ge(K+1)^2$. In particular the query is complete whenever $\CW_W(t)<(K+1)^2$.
\end{lemma}
\begin{proof}
A YES comes with a mask of sum $t$. Suppose a mask $z$ of sum $t$ exists and the query answers
NO. Then $z\notin L_K([1,m])$ by step 2. Let $j$ be the least position such that the restriction
$z\cap[1,j]$ is not in $L_K([1,j])$; it exists since $z\cap[1,m]=z$, and $z\cap[1,j-1]\in
L_K([1,j-1])$ by minimality (for $j=1$ this is the empty mask). The restriction $z\cap[j+1,m]$
is not in $L_K([j+1,m])$: otherwise step 3 at position $j$, with $t'=t$ if $j\notin z$ and
$t'=t-w_j$ if $j\in z$, would have found two masks with sums adding to $t'$ and answered YES.
A mask of $U$ outside $L_K(U)$ has sum at least $b(U)$. Hence
$t=w(z\cap[1,j])+w(z\cap[j+1,m])\ge b([1,j])+b([j+1,m])$, so~\eqref{R:eq:cut} holds at $j$ and
the answer was UNRESOLVED, not NO. This contradiction proves the first claim.

If~\eqref{R:eq:cut} holds at $j$, the $K+1$ masks of $L_{K+1}([1,j])$ have sums at most
$b([1,j])$ and the $K+1$ masks of $L_{K+1}([j+1,m])$ have sums at most $b([j+1,m])$. Their
$(K+1)^2$ unions are distinct masks with sum at most $t$.
\end{proof}

\begin{remark}[Two details that matter]\label{R:rem:details}
The matching lists in step 3 exclude position $j$ on both sides, while the test~\eqref{R:eq:cut}
includes $j$ on the left. Excluding $j$ in the test as well gives a false NO already for
$W=(1,1)$, $t=2$, $K=1$: the two singletons are the first masks on each side, the matching
step never sees the full mask, and the modified test does not fire. A NO from a bounded query
on a sublist of the items says nothing about the full input; the algorithm below uses such
queries only for their witnesses.
\end{remark}

\begin{lemma}[Termination]\label{R:lem:term}
If $K\ge2^{\lceil m/2\rceil}$ the bounded query never answers UNRESOLVED.
\end{lemma}
\begin{proof}
For every $j$ one of $[1,j]$ and $[j+1,m]$ has at most $\lceil m/2\rceil$ positions, hence at
most $K$ masks, and the corresponding $b$ is $+\infty$.
\end{proof}

Running the bounded query with $K=1,2,4,\dots$ until it is complete therefore always ends,
with total cost $O^*(K_{\mathrm{final}})$, and $K_{\mathrm{final}}\le2^{\lceil m/2\rceil+1}$.
Negative weights are handled by complementing the corresponding variables and adjusting the
target.

\section{The algorithm and the entropy crossing}\label{R:sec:alg}

\subsection{Exponential weighting}

Let $M$ be fixed, write $x_i=w_i/M$, and for a prefix length $m$ and a tilt $u\ge0$ let
\[
      Z_m(u)\;=\;\sum_{i\le m}\log\bigl(1+2^{-ux_i}\bigr),\qquad
      F_m(t)\;=\;\min_{0\le u\le64}\Bigl\{Z_m(u)+\frac{ut}{M}\Bigr\},\qquad
      p_i(u)\;=\;\frac{1}{1+2^{ux_i}} .
\]

\begin{lemma}\label{R:lem:tilt}
For all $m$, $t$ and the list $W=(w_1,\dots,w_m)$:
\begin{enumerate}[label=(\alph*)]
\item $\CW_W(t)\le2^{F_m(t)}$;
\item $F_m(t)\le F_{m+1}(t)\le F_m(t)+1$;
\item $\log(1+2^{-ux})+ux\,p=\Hb(p)$ for $p=1/(1+2^{ux})$. Consequently, if the minimum
defining $F_m(t)$ is attained at an interior point $u\in(0,64)$, then
$\sum_{i\le m}p_i(u)w_i=t$ and $F_m(t)=\sum_{i\le m}\Hb(p_i(u))$;
\item the derivative of $u\mapsto Z_m(u)+ut/M$ at $u=0$ equals $(t-\tfrac12\sum_{i\le m}w_i)/M$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For every $u\ge0$, $\CW_W(t)\le\sum_z2^{u(t-w(z))/M}=2^{ut/M}\prod_i(1+2^{-ux_i})$.
(b) The term for item $m+1$ lies in $[0,1]$ for every $u$; compare pointwise before taking the
minimum. (c) With $p=1/(1+2^{ux})$ one has $\log(1+2^{-ux})=\log(1+2^{ux})-ux$ and
$\Hb(p)=\log(1+2^{ux})-(1-p)ux$, and the identity follows. The derivative of
$Z_m(u)+ut/M$ is $-\sum_ix_ip_i(u)+t/M$, which vanishes at an interior minimizer; substituting
into $Z_m(u)+ut/M$ term by term gives the entropy sum. (d) is the derivative at $u=0$, where
$p_i=1/2$.
\end{proof}

\subsection{The algorithm}

Let $S_m=\sum_{i\le m}w_i$, $r=\lceil\log n\rceil$, $N=n-r$, $b=\lceil\log M\rceil$ and
\[
      A\;=\;b+200r .
\]
We assume $n$ large enough that $A<N$. Items $N+1,\dots,n$ are the \emph{reserve}; there are
$2^r<2n$ reserve masks. Given $T$, complement the answer if necessary so that
$0\le T\le S_n/2$ (a mask of sum $T$ is the complement of a mask of sum $S_n-T$).

\medskip
\noindent
For $K=1,2,4,\dots$:
\begin{enumerate}
\item Run the bounded query on $(w_1,\dots,w_n)$, $T$, $K$. A YES or NO ends the algorithm.
\item For every $m\le N$ form two goals: $t=T$, and the \emph{greedy goal} obtained from $T$
by subtracting $w_{m+1},w_{m+2},\dots$ in turn until the residual first falls to $S_m/2$ or
below or the items up to $N$ are exhausted. For each goal $t$ and each reserve mask of weight
$a$ with $t-a\ge0$, run the bounded query on $(w_1,\dots,w_m)$, $t-a$, $K$. If it answers YES,
output its mask together with the subtracted items and the reserve mask (undoing the
complementation) and end.
\end{enumerate}
By \cref{R:lem:cut} every output is correct, and by \cref{R:lem:term} the loop ends at the latest
when $K\ge2^{\lceil n/2\rceil}$, with total cost $O^*(2^{n/2})$. No real arithmetic enters the
algorithm; $F_m$ and the tilts appear only in the analysis.

\subsection{The coverage lemma}

\begin{lemma}[Coverage]\label{R:lem:cover}
Draw $w_1,\dots,w_n$ independently and uniformly from $\{1,\dots,M\}$ with
$\log M=0.51n+O(1)$. Except on an event of probability $O(n^{-5})$ the following holds
simultaneously for all $m$ with $A\le m\le N$ and all $u\in[0,64]$ with
$\sum_{i\le m}\Hb(p_i(u))\ge A$: every integer within $M$ of $\sum_{i\le m}p_i(u)w_i$ is the
sum of a mask of $\{1,\dots,m\}$ and a reserve mask.
\end{lemma}

\Cref{R:sec:cover} proves this. We first show that it implies the theorem.

\subsection{Proof of Theorem~\ref{R:thm:main} from the coverage lemma}

Let $K_0=2^{\lceil(A+r+2)/2\rceil}$, which is $\sqrt M$ times a polynomial in $n$, and assume the
event of \cref{R:lem:cover}, together with the two further events of probability
$1-e^{-\Omega(n)}$ used below. We show that the algorithm ends at a budget $K\le K_0$; since the
cost of one budget is $O^*(K)$ and the budgets double, the total cost is $O^*(K_0)$.

\emph{Case 1: $F_N(T)<A$.} By \cref{R:lem:tilt}(b), $F_n(T)\le F_N(T)+r<A+r$, so
$\CW(T)<2^{A+r}\le(K_0+1)^2$ by \cref{R:lem:tilt}(a), and the full query is complete at budget
$K_0$ by \cref{R:lem:cut}.

\emph{Case 2: $F_N(T)\ge A$ and $T\ge S_A/2$.} Consider $m=A$ and the greedy goal. The sum
$S_N-S_A$ of the subtractable items has $N-A=\Omega(n)$ terms, each of mean $(M+1)/2$, while
$S_n-S_N\le rM$; by Hoeffding's inequality $S_N-S_A\ge S_n-S_N$ except with probability
$e^{-\Omega(n)}$. Then $T\le S_n/2\le S_N-S_A/2$, so the residual does reach $S_A/2$ before
the items are exhausted, and since each step subtracts at most $M$, the greedy goal $t$
satisfies $S_A/2-M<t\le S_A/2$. Apply \cref{R:lem:cover} with $m=A$ and $u=0$: the entropy sum is
$A$, the tilted mean is $S_A/2$, and $t$ is within $M$ of it. So $t=w(z)+a$ for a mask $z$ of
$\{1,\dots,A\}$ and a reserve mask of weight $a$. The query on $(w_1,\dots,w_A)$, $t-a$, $K_0$
is complete, because $\CW_{[1,A]}(t-a)\le2^A<(K_0+1)^2$, and so it returns a witness.

\emph{Case 3: $F_N(T)\ge A$ and $T<S_A/2$.} Let $m$ be the least index with $F_m(T)\ge A$.
Since $F_m(T)\le Z_m(0)=m$, we have $m\ge A$, and by \cref{R:lem:tilt}(b), $A\le F_m(T)\le A+1$.
Also $T<S_A/2\le S_m/2$. Let $u$ be a minimizer in the definition of $F_m(T)$. By
\cref{R:lem:tilt}(d) the derivative at $0$ is negative, so $u\ne0$, and \cref{R:lem:endpoint} below
shows $u\ne64$. Hence $u$ is interior and by \cref{R:lem:tilt}(c) the tilted mean is exactly $T$
and the entropy sum is $F_m(T)\ge A$. \Cref{R:lem:cover} gives $T=w(z)+a$ with $z$ a mask of
$\{1,\dots,m\}$ and $a$ the weight of a reserve mask. The query on $(w_1,\dots,w_m)$, $T-a$,
$K_0$ is complete since $\CW_{[1,m]}(T-a)\le\CW_{[1,m]}(T)\le2^{A+1}<(K_0+1)^2$, and it returns
a witness.

\begin{lemma}[The upper endpoint]\label{R:lem:endpoint}
Except with probability $e^{-\Omega(n)}$, for every $m\ge A$ and every $t$ the minimum
defining $F_m(t)$ is not attained at $u=64$ alone; more precisely, if $64$ is a minimizer then
$F_m(t)<0.29n<A$.
\end{lemma}
\begin{proof}
If $64$ is a minimizer, the derivative there is nonpositive, so $t\le\sum_{i\le m}p_i(64)w_i$,
and by \cref{R:lem:tilt}(c), $F_m(t)\le Z_m(64)+64t/M\le\sum_{i\le m}\Hb(p_i(64))$. For
$x_i\ge1/8$ we have $p_i(64)\le1/257$ and $\Hb(p_i(64))<0.04$. Each $x_i$ is below $1/8$ with
probability at most $1/8$, so by Hoeffding's inequality fewer than $n/4$ of all $n$ weights
have $x_i<1/8$, except with probability $e^{-\Omega(n)}$. Then every sum of entropies is below
$n/4+0.04n=0.29n$, and $0.29n<0.51n\le A$.
\end{proof}

In all three cases the algorithm ends at a budget at most $K_0$, which proves
\cref{R:thm:main} given \cref{R:lem:cover}. The failure probability is the $O(n^{-5})$ of the lemma
plus two exponentially small terms.

\section{Proof of the coverage lemma}\label{R:sec:cover}

Throughout, $n$ is large, $\log M=0.51n+O(1)$, and all constants are absolute. We fix the
first $N$ weights in several stages and expose the reserve last.

\subsection{Freeze coarse information}\label{R:sec:freeze}

Split $\{1,\dots,M\}$ into $n^2$ consecutive intervals whose lengths differ by at most one. Let
$y_i$ be the left endpoint of the interval containing $w_i$, divided by $M$; the \emph{label}
of $w_i$ is this interval. Then $\abs{x_i-y_i}\le2/n^2$. Conditional on the labels of
$w_1,\dots,w_N$, the \emph{fine offsets} $w_i-My_i$ are independent and uniform on intervals of
length at least $M/(2n^2)$. The reserve is not exposed at this stage.

For $m\in[A,N]$ and $v$ in the grid $\{j/n^2:0\le j\le64n^2\}$ define
\[
      q_i=\frac{1}{1+2^{vy_i}},\qquad
      H=\sum_{i\le m}\Hb(q_i),\qquad
      \mu=M\sum_{i\le m}q_ix_i,\qquad
      \mu_c=\sum_{i\le m}q_iy_i .
\]
Only $\mu$ depends on the fine offsets. The functions $z\mapsto(1+2^z)^{-1}$ and
$z\mapsto\Hb((1+2^z)^{-1})$ have bounded derivatives on $[0,64]$. Given $m$ and a tilt
$u\in[0,64]$ with $\sum_{i\le m}\Hb(p_i(u))\ge A$, let $v$ be the grid point closest to $u$;
then $\abs{u-v}\le1/n^2$ and $\abs{x_i-y_i}\le2/n^2$ for each of at most $n$ terms, so
$H\ge A-1$ and $\abs{\mu-\sum_{i\le m}p_i(u)w_i}=O(M/n)\le M$. It therefore suffices to prove, for
every \emph{eligible} pair $(m,v)$, those with $H\ge A-1$, that every integer $t$ with
$\abs{t-\mu}\le2M$ is a sum of a prefix mask and a reserve mask. There are $O(n^3)$ pairs, and
eligibility is decided by the labels alone.

\subsection{A truncated tilted measure}

Let $P(z)=\prod_{i\in z}q_i\prod_{i\le m,\,i\notin z}(1-q_i)$ be the product measure on masks
$z\subseteq\{1,\dots,m\}$ with biases $q_i$. A direct computation gives
\begin{equation}\label{R:eq:logP}
      -\log P(z)\;=\;H+v\Bigl(\sum_{i\in z}y_i-\mu_c\Bigr).
\end{equation}
Let $D=r+2$ and retain the subprobability
\[
      R(z)\;=\;P(z)\,\mathbf 1\Bigl\{\Bigl|\sum_{i\in z}y_i-\mu_c\Bigr|\le D+2\Bigr\}.
\]
Both $R$ and its support are fixed by the labels. By~\eqref{R:eq:logP} and $H\ge A-1$,
\begin{equation}\label{R:eq:maxR}
      \max_zR(z)\;\le\;2^{-H+64(D+2)}\;\le\;2^{257}M^{-1}n^{-136},
\end{equation}
using $A-1\ge\log M+200r-1$, $64(r+4)=64r+256$ and $2^r\ge n$. Every discarded mask $z$ has
$\abs{\sum_{i\in z}y_i-\mu_c}>D+2$, and since the rounding errors in $\sum_{i\in z}x_i$ and in
$\mu/M$ are each at most $2/n$, its true sum $w(z)$ is at distance more than $M$ from every $t$
with $\abs{t-\mu}\le DM$. We never assume that the discarded probability is small.

\subsection{High frequencies after conditioning}

For a measure $U$ on masks write $U_w(t)=\sum_{z:\,w(z)=t}U(z)$ and
\[
      \widehat U(\theta)\;=\;\sum_zU(z)\exp\bigl(2\pi i\theta\,w(z)\bigr),\qquad
      -\tfrac12\le\theta\le\tfrac12 .
\]
Set $f=n^5/M$; for large $n$, $2f<1/2$.

\begin{lemma}\label{R:lem:char}
If $X$ is uniform on an interval of $L$ consecutive integers then
$\abs{\E\exp(2\pi i\theta X)}\le1/(2L\abs\theta)$ for $0<\abs\theta\le1/2$. Consequently,
conditional on the labels, every fine offset satisfies
$\abs{\E\exp(2\pi i\theta w_i)}\le\rho:=n^{-3}$ for $\abs\theta\ge f$.
\end{lemma}
\begin{proof}
The geometric sum has modulus $\abs{\sin(\pi L\theta)}/(L\abs{\sin\pi\theta})\le
1/(L\abs{\sin\pi\theta})\le1/(2L\abs\theta)$, since $\abs{\sin\pi\theta}\ge2\abs\theta$ on
$[-1/2,1/2]$. With $L\ge M/(2n^2)$ and $\abs\theta\ge n^5/M$ this is at most $n^{-3}$.
\end{proof}

\begin{lemma}[Conditional second moment]\label{R:lem:second}
Conditional on the labels, for every $\theta$ with $\abs\theta\ge f$,
\[
      \E\bigl[\abs{\widehat R(\theta)}^2\,\big|\,\text{labels}\bigr]\;\le\;2\max_zR(z).
\]
\end{lemma}
\begin{proof}
Expanding, $\abs{\widehat R(\theta)}^2=\sum_{z,z'}R(z)R(z')\exp(2\pi i\theta(w(z)-w(z')))$,
and $w(z)-w(z')=\sum_{i\in z\setminus z'}w_i-\sum_{i\in z'\setminus z}w_i$. Conditional on the
labels the $w_i$ are independent, so the expectation of the exponential is a product over the
coordinates in which $z$ and $z'$ differ of factors of modulus at most $\rho$ by
\cref{R:lem:char}, for either sign; equal coordinates contribute one. With $d$ the Hamming
distance,
\begin{align*}
      \E\abs{\widehat R(\theta)}^2
      &\le\sum_zR(z)\sum_{z'}R(z')\rho^{d(z,z')}
      \le\bigl(\max R\bigr)\sum_zR(z)\sum_{z'}\rho^{d(z,z')}\\
      &=\bigl(\max R\bigr)(1+\rho)^m\sum_zR(z)\le2\max R ,
\end{align*}
since $(1+n^{-3})^m\le e^{n^{-2}}\le2$ and $\sum_zR(z)\le1$.
\end{proof}

Bounding every off-diagonal term by $\rho$ alone would lose a factor exponential in $m$; the
whole distance polynomial is needed. No independence between subset sums is assumed.

\begin{corollary}\label{R:cor:high}
For every eligible pair $(m,v)$, except with probability $2^{258}n^{-76}$ over the fine
offsets,
\begin{equation}\label{R:eq:high}
      \int_{f\le\abs\theta\le1/2}\abs{\widehat R(\theta)}^2\,d\theta\;\le\;M^{-1}n^{-60}.
\end{equation}
\end{corollary}
\begin{proof}
Integrate \cref{R:lem:second} over the range, use~\eqref{R:eq:maxR}, and apply Markov's inequality
conditional on the labels: the expectation of the integral is at most $2^{258}M^{-1}n^{-136}$,
which is $2^{258}n^{-76}$ times the right side of~\eqref{R:eq:high}.
\end{proof}

A union bound over the $O(n^3)$ pairs, followed by averaging over the labels, shows that
\eqref{R:eq:high} holds for all eligible pairs except with probability $O(n^{-73})$. The pair
that the algorithm selects on a given target depends on the full weights, but since all pairs
are covered there is no selection bias. We have not conditioned on any event concerning the
fine offsets themselves.

\paragraph{Why the measure was truncated.}
The squared mass $\sum_zP(z)^2=\prod_i(q_i^2+(1-q_i)^2)$ of the untruncated measure can
exceed $2^{-H}$ by a factor exponential in $n$, which would ruin~\eqref{R:eq:maxR}. The band
restores the scale $2^{-H}$, at the price of possibly removing much of the probability. For
this reason the low-frequency estimate below starts from $P$, and a separate step shows that
its smoothed value at the target survives the truncation.

\subsection{A local estimate with an explicit filter}

Let $B_a(\theta)=(1-\abs\theta/a)_+$ and $W=2B_{2f}-B_f$. Then $0\le W\le1$, $W=1$ on
$[-f,f]$ and $W=0$ outside $[-2f,2f]$. For a measure $U$ on masks let
\[
      \mathcal LU(t)\;=\;\int_{-1/2}^{1/2}W(\theta)\,\widehat U(\theta)\,e^{-2\pi it\theta}\,d\theta
      \;=\;\sum_{s\in\Z}k(t-s)\,U_w(s),
\]
with the kernel
\[
      k(j)\;=\;4f\sinc^2(2fj)-f\sinc^2(fj),
\]
with $\sinc(z)=\sin(\pi z)/(\pi z)$ and $\sinc(0)=1$; the kernel follows by integrating each
triangle. For $j\ne0$, $\abs{\sinc(z)}\le1/(\pi\abs z)$ gives
$\abs{k(j)}\le2/(\pi^2fj^2)\le1/(fj^2)$.

\begin{lemma}[Leakage]\label{R:lem:leak}
For every $t$ with $\abs{t-\mu}\le DM$,
$\abs{\mathcal LP(t)-\mathcal LR(t)}\le1/(fM^2)=1/(Mn^5)$.
\end{lemma}
\begin{proof}
$P-R$ is supported on discarded masks, whose sums are at distance more than $M$ from $t$. So
$\abs{\mathcal LP(t)-\mathcal LR(t)}\le\max_{\abs j\ge M}\abs{k(j)}\cdot\sum_z(P-R)(z)\le
1/(fM^2)$.
\end{proof}

\begin{lemma}[Uniform control of intermediate frequencies]\label{R:lem:mid}
With probability $1-e^{-\Omega(n)}$, for every $m\ge A$ one has $\sum_{i\le m}x_i^2\ge cn$ and
\[
      \sum_{i\le m}\sin^2(\pi sx_i)\;\ge\;cn\qquad\text{for all $s$ with }1/4\le\abs s\le2n^5,
\]
for an absolute constant $c>0$.
\end{lemma}
\begin{proof}
It suffices to use the first $\lfloor n/2\rfloor$ terms, as $A\ge n/2$. For $x$ uniform on
$\{1/M,\dots,1\}$ and $\abs s\ge1/4$, a Riemann sum gives
$\E\sin^2(\pi sx)=\tfrac12-\sin(2\pi s)/(4\pi s)+O(n^5/M)>0.17$. Apply Hoeffding's inequality
to the bounded summands at each point of a mesh of spacing $0.001$ in $[-2n^5,2n^5]$, and use
that $s\mapsto\sin^2(\pi sx)$ is $\pi$-Lipschitz, so that between mesh points the sum moves by
at most $0.002n$. A union bound over the $O(n^5)$ mesh points costs a polynomial factor against
$e^{-\Omega(n)}$. The first assertion follows in the same way from the second moment of a
uniform variable.
\end{proof}

\begin{lemma}[Local estimate]\label{R:lem:local}
On the event of \cref{R:lem:mid}, for every eligible pair and uniformly for $\abs{t-\mu}\le DM$,
\[
      \mathcal LP(t)\;=\;\frac{1+o(1)}{M\sqrt{2\pi V}},\qquad
      V=\sum_{i\le m}q_i(1-q_i)x_i^2 .
\]
Since $q_i\in[1/(1+2^{64}),1/2]$ and $\sum x_i^2\ge cn$, $V=\Theta(n)$ uniformly.
\end{lemma}
\begin{proof}
Write $\theta=s/M$. The factor of $\widehat P$ for item $i$ has squared modulus
$1-4q_i(1-q_i)\sin^2(\pi sx_i)$. For $\abs s\le1/4$, $\abs{\sin(\pi sx_i)}\ge2\abs sx_i$, so
the product has modulus at most $\exp(-c'ns^2)$; for $1/4\le\abs s\le2n^5$ it is at most
$\exp(-c'n)$ by \cref{R:lem:mid}; here $c'>0$ is absolute. For $\abs s\le n^{-2/5}$ expand the
logarithm of each factor around zero, using the branch near zero:
\[
      \ln\Bigl(\widehat P(s/M)\,e^{-2\pi is\mu/M}\Bigr)\;=\;-2\pi^2Vs^2+O(n\abs s^3),
\]
with a uniform remainder because the centred summands have modulus at most one. The phase
$e^{-2\pi is(t-\mu)/M}$ differs from one by $O(Dn^{-2/5})=o(1)$. Since $W=1$ on
$\abs s\le n^{-2/5}$ (as $n^{-2/5}\ll n^5=fM$), the integral over this range is
$(1+o(1))\int e^{-2\pi^2Vs^2}ds/M=(1+o(1))/(M\sqrt{2\pi V})$, with the Gaussian tail beyond
$n^{-2/5}$ of size $e^{-\Omega(n^{1/5})}$. The ranges $n^{-2/5}\le\abs s\le1/4$ and
$1/4\le\abs s\le2n^5$ contribute at most $e^{-c'n^{1/5}}$ and $e^{-c'n}$ times $4n^5/M$,
which is negligible against $1/(M\sqrt n)$. Outside $\abs s\le2n^5$ the filter vanishes.
\end{proof}

\subsection{Counting holes by Parseval's identity}

Fix the first $N$ weights on the intersection of the events of \cref{R:cor:high} (for all
eligible pairs) and \cref{R:lem:mid}. A \emph{hole} of a list of items in a window is an integer
of the window that is not the sum of any mask of the list.

\begin{lemma}\label{R:lem:holes}
For every eligible pair $(m,v)$, the number $h_0$ of holes of $\{1,\dots,m\}$ in the window
$\abs{t-\mu}\le DM$ satisfies $h_0\le Mn^{-50}$.
\end{lemma}
\begin{proof}
By \cref{R:lem:local,R:lem:leak}, $\mathcal LR(t)\ge c_0/(M\sqrt n)$ on the window for an absolute
$c_0>0$. At a hole, $R_w(t)=0$. By Parseval's identity, the flat part of $W$ and~\eqref{R:eq:high},
\[
      \sum_{t\in\Z}\abs{R_w(t)-\mathcal LR(t)}^2
      \;=\;\int_{-1/2}^{1/2}\abs{1-W(\theta)}^2\abs{\widehat R(\theta)}^2\,d\theta
      \;\le\;\int_{f\le\abs\theta\le1/2}\abs{\widehat R(\theta)}^2\,d\theta
      \;\le\;M^{-1}n^{-60}.
\]
Each hole contributes at least $c_0^2/(M^2n)$ to the left side, so
$h_0\le c_0^{-2}Mn^{-59}\le Mn^{-50}$ for large $n$. Only missing support is counted; no
estimate of individual multiplicities is needed.
\end{proof}

\subsection{Each reserved item shifts the whole support}

Expose the reserve weights $a_1,\dots,a_r$ in order. For an eligible pair let $E_j$ be the set
of holes of $\{1,\dots,m\}\cup\{N+1,\dots,N+j\}$ in the window $\abs{t-\mu}\le(D-j)M$, and
$h_j=\abs{E_j}$.

\begin{lemma}[One shift]\label{R:lem:shift}
$E_{j+1}\subseteq E_j\cap(E_j+a_{j+1})$, and
$\E[h_{j+1}\mid w_1,\dots,w_N,a_1,\dots,a_j]\le h_j^2/M$.
\end{lemma}
\begin{proof}
Let $t\in E_{j+1}$. Then $t$ is a hole for the smaller list, and $t-a_{j+1}$ is a hole for the
smaller list as well, since otherwise $t$ would be attained with item $N+j+1$; both $t$ and
$t-a_{j+1}$ lie in the old window because $1\le a_{j+1}\le M$. For the expectation, $a_{j+1}$
is uniform on $\{1,\dots,M\}$ and independent of the history, so
$\E h_{j+1}\le\sum_{t\in E_j}\Prob(t-a_{j+1}\in E_j)\le\sum_{t\in E_j}\abs{E_j}/M=h_j^2/M$:
each ordered pair of old holes is produced by at most one value of the shift.
\end{proof}

By Markov's inequality conditional on the history, except with probability $n^{-10}$ for each
pair and each step, $h_{j+1}/M\le n^{10}(h_j/M)^2$. Put $z_j=n^{10}h_j/M$. Then $z_0\le n^{-40}$
by \cref{R:lem:holes} and $z_{j+1}\le z_j^2$, so $z_r\le n^{-40\cdot2^r}\le n^{-40n}$ and
$h_r\le Mn^{-10-40n}<1$. Zero holes stay zero. Hence $h_r=0$: every integer in the final window
$\abs{t-\mu}\le2M$ is the sum of a prefix mask and a reserve mask.

\subsection{Assembling the quantifiers}

The same reserve serves every pair, and the conditional Markov bounds are applied for each of
the $O(n^3)$ eligible pairs and each of the $r$ steps, at total cost $O(n^3rn^{-10})$. Together
with the $O(n^{-73})$ from \cref{R:cor:high} and the exponentially small failure of
\cref{R:lem:mid}, the exceptional probability is $O(n^{-5})$. By \cref{R:sec:freeze}, every
continuous tilt $u$ with entropy at least $A$ at a prefix $m$ is within reach of an eligible
grid pair whose mean is within $M$ of the continuous mean, and the final window has radius
$2M$. This proves \cref{R:lem:cover}.

The lemma, and hence the algorithm, therefore handles a target chosen adversarially after the
weights are seen. The integer search is run anew for every query and no table over targets is
built. We note again that a polynomial bound on the probability of the fallback does not give an
expected time of order $\sqrt M$.

\section{Limits of the method and open questions}\label{R:sec:limits}

\subsection{What transfers to arbitrary weights}

The cut lemma uses nothing about the distribution of the weights. With one change it gives a
deterministic parameter for arbitrary nonnegative weights in a fixed order.

\begin{definition}
For an interval $U$ of positions and $s\in\Z$ let $D_U(s)$ be the number of distinct sums of
masks of $U$ that are at most $s$. For a target $T$ put
\[
      \Delta(T)\;=\;\max_{j,\ 0\le s\le T}\ \min\bigl\{D_{[1,j]}(s),\ D_{[j+1,n]}(T-s)\bigr\}.
\]
\end{definition}

\begin{proposition}[Distinct sums]\label{R:prop:distinct}
Modify the bounded query so that each list keeps the first $K+1$ \emph{distinct} sums, with
one representative mask per sum, merging and deduplicating after every item. Then every
definite answer is correct, the answer is UNRESOLVED if and only if $\Delta(T)>K$, and
$\Delta(T)^2\le\CW_W(T)$. Doubling the budget decides any instance deterministically in time
and space $O^*(1+\Delta(T))$, with no advance estimate of $\Delta(T)$.
\end{proposition}
\begin{proof}
A sum that is among the first $K+1$ distinct sums of $[1,j]$ is either among the first $K+1$
distinct sums of $[1,j-1]$ or is such a sum plus $w_j$: otherwise the $K+1$ smaller distinct
sums of $[1,j-1]$, or their translates, would be $K+1$ smaller distinct sums of $[1,j]$. So the
merge is exact. The proof of \cref{R:lem:cut} goes through with values in place of masks: let $j$
be the first position at which the value $w(z\cap[1,j])$ is not among the first $K$ distinct
sums of $[1,j]$; the representative of the value $w(z\cap[1,j-1])$ can replace the restriction
of $z$, and the value $w(z\cap[j+1,n])$ is not among the first $K$ distinct sums of $[j+1,n]$
by the matching step. Test~\eqref{R:eq:cut} now reads $b_L+b_R\le T$ with $b_L$, $b_R$ the
$(K+1)$st distinct sums; it holds at $j$ if and only if some $s$ has $D_{[1,j]}(s)\ge K+1$ and
$D_{[j+1,n]}(T-s)\ge K+1$, that is, if and only if $\Delta(T)>K$. Finally, one representative
per distinct sum on each side of the best cut gives $\Delta(T)^2$ distinct masks of sum at
most $T$.
\end{proof}

So any ordering of the items with $\log(1+\Delta(T))=o(n)$ gives a subexponential
deterministic algorithm for that instance. The next proposition shows that there are NO
instances with weights of the size considered in this part for which no ordering does.

\subsection{An obstruction with an easy modular explanation}

\begin{proposition}[Ladders]\label{R:prop:ladder}
Let $n=2d$ and let $q$ be an odd prime with $2^{0.02d-5}<q<2^{0.02d-4}$, which exists for
large $d$ by Bertrand's postulate. Take the $2d$ weights
\[
      2q\cdot2^j+1,\qquad 3q\cdot2^j+1,\qquad 0\le j<d,
\]
and the target $T=q\floor{5(2^d-1)/2}-1$. Then all weights are below $2^{0.51n}$, their
greatest common divisor is one, $T$ lies below half the total, the instance has no solution,
and $\Delta(T)\ge2^{\lceil d/2\rceil-2}$ in every ordering of the items. In the ordering
that lists one ladder and then the other, $\Delta(T)\ge2^{d-2}$.
\end{proposition}
\begin{proof}
The largest weight is $3q2^{d-1}+1<2^{1.02d}=2^{0.51n}$. The weights $2q+1$ and $4q+1$ are
coprime. The total is $5q(2^d-1)+2d$, so $T$ is below half of it. Every mask has sum congruent
to its size modulo $q$, while $T\equiv-1$; a solution would have size $q-1>2d$, which is
impossible. For the lower bound take any ordering and the cut after $d$ positions. Each side
holds $d$ weights from two ladders, hence at least $\lceil d/2\rceil$ from one ladder. Discard
the two members of that ladder with the highest $j$ on that side. The remaining members have
distinct subset sums, because the sum $cq\sum_{j\in S}2^j+\abs S$ determines $S$ (the first
term determines $S$ once $cq>d$), and all these sums are at most $3q(2^{d-2}-1)+d<T/2$ for
large $d$. Hence both $D_{[1,d]}(\floor{T/2})$ and $D_{[d+1,n]}(T-\floor{T/2})$ are at least
$2^{\lceil d/2\rceil-2}$. In ladder order one whole ladder lies on each side, which gives
$2^{d-2}$.
\end{proof}

Taking one item from each pair $\{2q2^j+1,3q2^j+1\}$ produces every value
$2q(2^d-1)+d+kq$, $0\le k<2^d$: an arithmetic progression of length $2^d$ and step $q$, so the
instance hits every residue modulo every modulus below $q$. The cut certificate therefore
cannot distinguish this NO instance from a dense YES instance at any subexponential budget,
and every restricted witness search fails on it as well. The example has no bearing on general
algorithms: a single modular test with the modulus $q=\gcd_i\abs{w_i-w_1}$ dismisses it, since
all mask sums are congruent to their sizes and $T\equiv-1\pmod q$. What the example shows is
that a certificate which only compares partial sums needs to be supplemented by arithmetic
information when an inexpensive cut fails.

\subsection{Why randomness is used, and open questions}

The random input law is used at exactly two places: the fine offsets of the weights are
independent given the labels, which drives the second moment of \cref{R:lem:second}; and the
reserve shifts are independent of everything before them, which drives the squaring in
\cref{R:lem:shift}. Neither property follows from the absence of short additive relations among
the weights, and we do not know a deterministic condition on the weights that implies the
coverage lemma.

\begin{enumerate}
\item \emph{Expected time.} Is there an algorithm with expected time $O^*(\sqrt M)$ over the
weights, for every target? A fallback cheaper than $2^{n/2}$ on bad draws would suffice.
\item \emph{The exponent.} On targets with exponentially many solutions, $k$-tree methods are
faster. The bottleneck of our bound is the transition region, where the number of masks below
the target is between a polynomial and $M$ times a polynomial. Can such targets be decided
faster than $\sqrt M$?
\item \emph{Other densities.} The constant $0.51$ was chosen so that $A<N$ with room to spare.
The argument should extend to $\log M=cn$ for every $c<1$ with the exponent $c/2$, and the
threshold $A$ and the reserve size are the quantities to re-examine.
\item \emph{A different certificate.} \Cref{R:prop:ladder} asks for a cheap test that settles a
cut when the partial-sum certificate fails. Modular tests settle the ladder family; an
obstruction with large moduli, or a certificate that combines partial sums with a few
congruences, would clarify how far \cref{R:prop:distinct} can be pushed.
\end{enumerate}

\clearpage
\part{Exact Counting with Balanced Representatives}\label{part:C}

\noindent\fcolorbox{accent!40}{accent!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part II in brief.} We give a deterministic algorithm that counts the solutions of a Subset Sum instance with $n$
arbitrary integer weights in time and space
\[
  \Ostar\!\bigl(\min\{\,2^{n/2},\; 2^{2n/5}\,\Delta^{2/5}\,\}\bigr),
\]
where $\Delta$ is the largest number of subsets that share one sum. The algorithm is not told
$\Delta$ and does not compute it. When all subset sums are distinct the bound is
$\Ostar(2^{0.4n})$ for every target, and it stays below the meet-in-the-middle bound whenever
$\Delta\le 2^{(1/4-\varepsilon)n}$. A solution can be recovered within the same bound.
The algorithm rests on three ingredients: a deterministic construction of short lists of
\emph{balanced representatives}, which cover the Boolean cube within half its dimension in
Hamming distance while keeping all hash values inside a small common set; a derandomized
multiplicative hash for arbitrary integers; and a join whose cost is measured before it is
carried out, which lets the algorithm adapt to the unknown $\Delta$. Every solution is produced
by exactly one pair of records, so the method counts, and it handles repeated, zero and negative
weights without change.}}
\bigskip

\section{Part II: the question and the result}\label{C:sec:intro}

In the \textsc{Subset Sum} problem we are given integers $w_1,\dots,w_n$ and a target $T$, all
in binary, and ask whether $\sum_i w_i x_i = T$ for some $x\in\cube^n$. This part is about the
counting version: compute the number of such $x$.

The meet-in-the-middle algorithm of Horowitz and Sahni~\cite{HS74} solves both versions in time
and space $\Ostar(2^{n/2})$, and Schroeppel and Shamir~\cite{SS81} reduced the space to
$\Ostar(2^{n/4})$. Both algorithms are deterministic and both count. Whether the exponent
$1/2$ can be improved in the worst case remained open for decades. Progress came first for
random instances, through the representation technique of Howgrave-Graham and
Joux~\cite{HGJ10} and Becker, Coron and Joux~\cite{BCJ11}, and then for structured worst-case
instances: Austrin, Kaski, Koivisto and Nederlof~\cite{AKKN15,AKKN16} parameterized the
problem by the \emph{maximum bin size}
\[
   \Delta \;=\; \max_{z\in\Z}\ \bigl|\{x\in\cube^n : \textstyle\sum_i w_i x_i = z\}\bigr| ,
\]
the largest number of subsets with the same sum, and gave randomized algorithms that beat
$2^{n/2}$ when $\Delta$ is small and a deterministic one when $\Delta$ is very large.
In 2026 the barrier was broken on all instances for the decision problem: randomized algorithms
reach time $O(2^{0.49n})$~\cite{Ope26} and $O(2^{0.49999\overline{7}\,n})$~\cite{LY26}, the
latter within the representation framework of Randolph and W\k{e}grzycki~\cite{RW26}, and the
preprint~\cite{Jai26} reports a deterministic exponent $0.4986298$. For instances with
structure much more is possible: Salas~\cite{Sal26} gave a deterministic
$\Ostar(2^{0.432838n})$ decision algorithm under the promise that all $2^n$ subset sums are
distinct, that is $\Delta=1$, and left open whether such an exponent survives when sums
collide.

\subsection{Result}

We give a deterministic counting algorithm whose running time degrades smoothly with $\Delta$
and never exceeds meet in the middle.

\begin{theorem}[Main theorem]\label{C:thm:main}
There is a deterministic algorithm that, given integers $w_1,\dots,w_n$ and $T$ in binary,
outputs the number of $x\in\cube^n$ with $\sum_i w_i x_i = T$ using time and space
\[
   \Ostar\!\bigl(\min\{\,2^{n/2},\; 2^{2n/5}\,\Delta^{2/5}\,\}\bigr),
\]
where $\Delta$ is the maximum bin size of the instance. The algorithm does not receive
$\Delta$ as input. If a solution exists, one can be found within the same bound.
\end{theorem}

Here $\Ostar$ suppresses factors polynomial in the bit length of the input; an explicit, loose
polynomial is given in \cref{C:app:poly}. Three consequences are worth stating.
\begin{itemize}
\item \emph{Distinct sums.} If $\Delta=1$ the bound is $\Ostar(2^{0.4n})$, for every target and
including all preprocessing. Under this promise the count is $0$ or $1$, so this is also a
decision bound.
\item \emph{Collisions.} If $\Delta\le 2^{\delta n}$ the exponent is
$\min\{\tfrac12,\ \tfrac25(1+\delta)\}$, which is below $\tfrac12$ exactly when
$\delta<\tfrac14$. The exponent $0.432838$ of~\cite{Sal26} is retained for all instances with
$\Delta\le 2^{0.082095n}$, since $0.4\,(1+0.082095)=0.432838$.
\item \emph{No promise.} No property of the input is assumed or verified. The algorithm tests a
quantity that it can measure directly (the number of candidate pairs of a join), and
\cref{C:sec:alg} shows that this quantity can be small even when $\Delta$ is exponentially large.
\end{itemize}

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.18}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Reference & Instances covered & Algorithm & Time exponent\\
\midrule
\cite{HS74,SS81} & all & deterministic, counting & $1/2$\\
\cite{AKKN15} & all, $\Delta=2^{\delta n}$ & randomized, decision & $0.3399+4\delta$\\
\cite{AKKN16} & $\Delta\le 2^{(1/2-\varepsilon)n}$, $0\le\varepsilon\le\frac16$ & Monte Carlo, decision
      & $\frac12-\frac{\varepsilon}{4}+\frac{3\varepsilon^2}{4}$\\
\cite{AKKN16} & $\Delta\ge 2^{0.661n}$ & deterministic, decision & $<1/2$\\
\cite{LY26} & all & randomized, decision & $0.49999\overline{7}$\\
\cite{Ope26} & all & randomized, decision & $0.49$\\
\cite{Jai26} & all & deterministic, decision & $0.4986298$\\
\cite{Sal26} & $\Delta=1$ (promise) & deterministic, decision & $0.432838$\\
\midrule
\textbf{This part} & all, $\Delta=2^{\delta n}$ (not given) & deterministic, counting
      & $\min\{\frac12,\ \frac25(1+\delta)\}$\\
\bottomrule
\end{tabular}
\caption{Exponential-time bounds for \textsc{Subset Sum} with $n$ arbitrary integer weights.
The exponent $c$ stands for time $\Ostar(2^{cn})$; $\Delta$ is the maximum bin size.}
\label{C:tab:compare}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.84\textwidth, height=6.6cm,
  xmin=0, xmax=0.5, ymin=0.33, ymax=0.515,
  xlabel={$\delta=\log_2\Delta/n$}, ylabel={time exponent},
  xtick={0,0.1,0.2,0.25,0.3,0.4,0.5},
  xticklabels={$0$,$0.1$,$0.2$,$0.25$,$0.3$,$0.4$,$0.5$},
  ytick={0.35,0.40,0.45,0.50},
  tick label style={font=\footnotesize}, label style={font=\small},
  legend style={font=\footnotesize, draw=none, fill=none, at={(0.985,0.05)}, anchor=south east,
                legend cell align=left},
  axis lines=left, clip=false]
\addplot[black!45, line width=0.6pt, domain=0:0.5, samples=2] {0.5};
\addlegendentry{meet in the middle \cite{HS74}}
\addplot[slate, dashed, line width=0.9pt] coordinates {(0,0.3399) (0.040025,0.5)};
\addlegendentry{\cite{AKKN15}, randomized decision}
\addplot[slate, densely dotted, line width=1.1pt, domain=0.3333:0.5, samples=40,forget plot]
   {0.5-(0.5-x)/4+0.75*(0.5-x)^2};
\addplot[slate, densely dotted, line width=1.1pt] coordinates {(0,0.479167) (0.3333,0.479167)};
\addlegendentry{\cite{AKKN16}, Monte Carlo decision}
\addplot[ours, line width=1.6pt] coordinates {(0,0.4) (0.25,0.5) (0.5,0.5)};
\addlegendentry{this part, deterministic counting}
\addplot[only marks, mark=*, mark size=2.2pt, black] coordinates {(0,0.432838)};
\addlegendentry{\cite{Sal26}, deterministic, $\Delta=1$}
\end{axis}
\end{tikzpicture}
\caption{Time exponent as a function of the bin-size exponent $\delta$. The bound of
\cref{C:thm:main} starts at $0.4$ for distinct sums and meets the meet-in-the-middle bound at
$\delta=1/4$.}
\label{C:fig:exponent}
\end{figure}

\paragraph{Comparison.}
\Cref{C:tab:compare} and \cref{C:fig:exponent} place the theorem next to earlier bounds. The
results are of different kinds: all other entries below the first line are decision
algorithms, most of them randomized, whereas the algorithm here is deterministic and counts.
In terms of exponents alone, the randomized bound of~\cite{AKKN15} is smaller for
$\delta<0.0167$; our exponent is smaller than that of~\cite{AKKN16} for $\delta<0.198$, than
the randomized exponent $0.49$ for $\delta<0.225$, and than the deterministic exponent
of~\cite{Jai26} for $\delta<0.2465$. For $\delta\ge\tfrac14$ the theorem gives nothing beyond
meet in the middle, and we know of no counting algorithm below $2^{n/2}$ in that range. Signed representations of a solution, which we also use,
appear in~\cite{LY26,Sal26}; the algorithm of~\cite{Sal26} exploits distinctness to bound the
number of partners of a record, while here multiplicities stay attached to representatives and
the measured number of candidate pairs controls a stopping rule. We make no claim of priority
for the distinct-sums case: \cite{Sal26} appeared first and announces further improvements.

\subsection{Overview of the algorithm}\label{C:sec:overview}

Meet in the middle splits the items into two halves and joins two lists of $2^{n/2}$ sums.
We split the items into three groups (\cref{C:fig:scheme}): an \emph{active} group of $m$ items
that both lists share, and two \emph{private} groups of $a$ and $b$ items. A solution is a
triple $(x,u,v)$ of masks. The left list stores, for each left-private mask $u$, only a few
\emph{representatives} $y\in\cube^m$ of the active group; the right list stores, for each
right-private mask $v$, \emph{signed changes} $e\in\{-1,0,1\}^m$ with at most $m/2$ nonzero
entries. A solution is recovered as $x=y+e$ from a left and a right record with equal keys.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small, >=Stealth]
  \draw[fill=ours!18, draw=ours!70!black] (0,0) rectangle (5.4,0.66);
  \draw[fill=black!5, draw=black!55] (5.4,0) rectangle (10.4,0.66);
  \draw[fill=black!14, draw=black!55] (10.4,0) rectangle (14.8,0.66);
  \node at (2.7,0.33) {active group, $m$ items};
  \node at (7.9,0.33) {left-private, $a$ items};
  \node at (12.6,0.33) {right-private, $b$ items};
  \node[above] at (2.7,0.66) {mask $x=y+e$};
  \node[above] at (7.9,0.66) {mask $u$};
  \node[above] at (12.6,0.66) {mask $v$};
  \node[draw=black!60, rounded corners=2pt, align=left, inner sep=6pt, text width=5.85cm,
        anchor=north west] (L) at (0,-0.85)
       {\textbf{Left record} $(u,y)$\\[2pt]
        representative $y$, one of $\le m^2/4+1$\\[2pt]
        key\quad $\alpha(u)+w(y)$};
  \node[draw=black!60, rounded corners=2pt, align=left, inner sep=6pt, text width=5.85cm,
        anchor=north east] (R) at (14.8,-0.85)
       {\textbf{Right record} $(v,e)$\\[2pt]
        $e\in\{-1,0,1\}^m$, $\le m/2$ nonzeros\\[2pt]
        key\quad $T-\beta(v)-w(e)$};
  \draw[<->, line width=0.9pt, ours] (L.east) -- node[above, text=black]{equal keys}
     node[below, text=black]{one owner} (R.west);
\end{tikzpicture}
\caption{The three groups of items and the two lists. A solution $(x,u,v)$ appears as exactly
one accepted pair of records with $x=y+e$.}
\label{C:fig:scheme}
\end{figure}

For this to pay off, three things are needed.

\begin{enumerate}
\item \emph{Few representatives suffice, and their hash values can be controlled}
(\cref{C:sec:balance}). For a hash $H$ into $\ZM$ and every residue $d$ we build a list $Y_d$ of
at most $m^2/4+1$ words such that every $x\in\cube^m$ is within Hamming distance $m/2$ of some
word of $Y_d$, and such that $H(w(y))+d$ lies in one common set $R$ of polynomial size for all
$d$ and all $y\in Y_d$. The left list then has about $2^{a}$ records, and the hash value of a
matching right record is confined to polynomially many residues. This thins the
$2^{3m/2+b}$ candidate right records by a factor of about $M$.
\item \emph{A deterministic hash for arbitrary integers, and a way to live with collisions}
(\cref{C:sec:hash,C:sec:prep}). We use $H(t)=\floor{At/W}\bmod M$ and fix the multiplier $A$ bit
by bit by the method of conditional expectations; no primes and no random bits are involved.
If the active group has only $N<2^m$ distinct sums, the hash range shrinks to $M\approx N$,
which weakens the filter; we compensate by moving $m-\ceil{\log_2 N}$ items into the
left-private group, whose number of distinct sums cannot exceed $2^m$.
\item \emph{The cost of the join can be read off before paying it}
(\cref{C:sec:alg}). After sorting, the number $P$ of candidate pairs is a sum of products of group
sizes. We show $P\le\Delta\cdot\DR$, where $\DR$ is the length of the right list, and run the
construction with budgets $2^j\DR$ for $j=0,1,2,\dots$, each with its own choice of $m$.
\end{enumerate}

With $a\approx m$ and $b=n-2m$ the left list has $\Ostar(2^m)$ records and the right list
$\Ostar(2^{n-3m/2})$; these balance at $m=2n/5$, which gives the exponent $2/5$ for distinct
sums, and a budget factor $2^j$ shifts the balance to $m=2(n+j)/5$.

Finally, an \emph{ownership rule} makes the method exact (\cref{C:sec:join}): among the
representatives close to $x$, only the first one in its list may produce $x$. Every solution
is then generated by exactly one pair of records, with no further bookkeeping for ties,
repeated items or negative weights.

\subsection{Organization}

\Cref{C:sec:prelim} fixes notation and the cost model. \Cref{C:sec:balance} constructs balanced
representatives and \cref{C:sec:hash} the hash. \Cref{C:sec:join} defines the two lists and proves
that solutions correspond to accepted pairs. \Cref{C:sec:prep} treats collisions among active
sums. \Cref{C:sec:alg} gives the adaptive algorithm and proves \cref{C:thm:main}, together with a
local criterion under which the first trial already succeeds. \Cref{C:sec:disc} discusses the
limits of the accounting and open questions. \Cref{C:app:poly} bounds the polynomial factors
and \cref{C:app:checks} reports the checks that were carried out.

\section{Preliminaries}\label{C:sec:prelim}

\paragraph{Instances.}
An instance consists of integers $w_1,\dots,w_n$ and $T$. Weights may be negative, zero or
repeated; two masks that differ only in which copy of a repeated weight they select are
different solutions. For a set $G$ of items and a word $y\in\cube^{G}$ we write
$w(y)=\sum_{i\in G}w_iy_i$, and we use the same notation for signed vectors
$e\in\{-1,0,1\}^{G}$. The \emph{maximum bin size} is
$\Delta=\max_{z}\abs{\{x\in\cube^n: w(x)=z\}}\ge 1$.

\begin{fact}\label{C:fact:restrict}
Fixing the values of some coordinates of $x$ yields an instance on the remaining items whose
maximum bin size is at most $\Delta$.
\end{fact}
\begin{proof}
Masks of the restricted instance with a common sum extend, by the fixed coordinates, to
distinct masks of the original instance with a common sum.
\end{proof}

\paragraph{Words.}
For $x,y\in\cube^m$, $\abs{x}$ is the Hamming weight, $x\xor y$ the coordinatewise sum
modulo two and $\bar y=\bone-y$ the complement. We put $\sigma(y)=2y-\bone\in\{-1,1\}^m$, so that
$\sigma(\bar y)=-\sigma(y)$ and
\begin{equation}\label{C:eq:sigma}
   \sigma(x)\cdot\sigma(y)=m-2\abs{x\xor y}.
\end{equation}
For $e\in\{-1,0,1\}^m$, $\supp(e)$ is the set of nonzero coordinates. The $2$-adic valuation of
a nonzero integer $t$ is $\nu_2(t)$. Logarithms are to base two unless written $\ln$.

\paragraph{Residues.}
For an integer $M\ge1$ we compute in $\ZM$; statements such as $H(t)+d\in R$ with
$R\subseteq\ZM$ are meant modulo $M$. For sets $R,C\subseteq\ZM$ we write
$R+C=\{r+c: r\in R,\ c\in C\}$.

\begin{fact}\label{C:fact:floor}
For real numbers $t_1,\dots,t_k$ we have
$\floor{t_1+\dots+t_k}-\floor{t_1}-\dots-\floor{t_k}\in\{0,1,\dots,k-1\}$.
\end{fact}
\begin{proof}
The difference is $\floor{\{t_1\}+\dots+\{t_k\}}$, where $\{t\}=t-\floor{t}\in[0,1)$.
\end{proof}

\paragraph{Cost model.}
We use a random-access machine and count bit operations. Let
\[
   \ell \;=\; n+\ceil{\log_2\bigl(2+\abs{T}+\textstyle\sum_i\abs{w_i}\bigr)} .
\]
All numbers and addresses that occur have $O(\ell)$ bits unless they are explicitly packed, and
$\Ostar(f)$ stands for $f\cdot\ell^{O(1)}$. Space is the number of working bits. We use
sorting and, for cyclic convolutions of integer vectors, fast integer
multiplication~\cite{HvdH21}; any quasi-linear multiplication algorithm would serve. All
choices among equal candidates are made by a fixed rule (smallest index first), so the
algorithm is deterministic.

\begin{fact}[Counting meet in the middle~\cite{HS74,SS81}]\label{C:fact:mitm}
The number of solutions of an instance with $n$ items can be computed deterministically in
time $\Ostar(2^{n/2})$ and space $\Ostar(2^{n/4})$.
\end{fact}
\begin{proof}
Split the items into halves and each half into quarters. Each half is enumerated as a sorted
stream of sums of two quarter lists, using a heap with one cursor per element of the first
quarter list. One stream is compared, in increasing order, with the target minus the other in
decreasing order; at a tie the lengths of the two runs of equal values are multiplied.
\end{proof}

\section{Balanced representatives}\label{C:sec:balance}

Throughout this section $m$ is a positive multiple of four, $M\ge1$ is an integer and
\[
    K \;=\; \frac{m^2}{4}+1 .
\]
The construction is stated for abstract labels; in the algorithm the label of an active word
$y$ will be its hash value $\lambda(y)=H(w(y))$.

\begin{definition}[Pool]\label{C:def:pool}
A \emph{pool} with parameter $c\ge1$ is a set $Y\subseteq\cube^m$ with a labelling
$\lambda\colon Y\to\ZM$ such that
\begin{enumerate}[label=(P\arabic*)]
\item $Y$ is closed under complementation;
\item $\abs{Y}\ge M/c$;
\item every label is carried by at most three words of $Y$.
\end{enumerate}
\end{definition}

The first lemma says that a short sequence of words chosen against the running sum of their
sign vectors comes close to every point of the cube.

\begin{lemma}[Covering]\label{C:lem:cover}
Let $y_1,\dots,y_K\in\cube^m$ and put $z_i=\sigma(y_1)+\dots+\sigma(y_i)$, $z_0=0$. If
$z_{i-1}\cdot\sigma(y_i)\le 0$ for all $i$, then $\norm{z_i}^2\le im$ for all $i$, and every
$x\in\cube^m$ satisfies $\abs{x\xor y_i}\le m/2$ for at least one $i$.
\end{lemma}
\begin{proof}
We have $\norm{z_i}^2=\norm{z_{i-1}}^2+2z_{i-1}\cdot\sigma(y_i)+m\le\norm{z_{i-1}}^2+m$, which
gives the first claim. Suppose $\abs{x\xor y_i}>m/2$ for all $i$. By~\eqref{C:eq:sigma} each
$\sigma(x)\cdot\sigma(y_i)$ is a negative integer, and it is even because $m$ is even, so it is
at most $-2$. Summing over $i$ and applying the Cauchy--Schwarz inequality,
\[
   2K\;\le\;\abs{\sigma(x)\cdot z_K}\;\le\;\sqrt{m}\cdot\sqrt{Km}\;=\;m\sqrt{K}\;<\;2K ,
\]
where the last step is $m^2<4K=m^2+4$. This is a contradiction.
\end{proof}

The next proposition builds one such sequence for every residue $d$, in such a way that all
shifted labels $\lambda(y)+d$ fall into a single small set.

\begin{proposition}[Balanced representatives]\label{C:prop:balance}
Let $(Y,\lambda)$ be a pool with parameter $c$, given as a list of labelled words. One can
compute deterministically, in time and space $M\cdot(m\log M)^{O(1)}$, a set $R\subseteq\ZM$
with
\[
    \abs{R}\;\le\; J \;:=\; K\,\ceil{3c\,(1+m\sqrt{K})(1+\ln M)}
\]
and, for every $d\in\ZM$, an ordered list $Y_d$ of at most $K$ distinct words of $Y$ such
that
\begin{enumerate}[label=(\roman*)]
\item $\lambda(y)+d\in R$ for every $y\in Y_d$, and
\item for every $x\in\cube^m$ there is $y\in Y_d$ with $\abs{x\xor y}\le m/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Stages and rounds.} For each $d$ we maintain a vector $z_d\in\Z^m$, initially zero, and a
list, initially empty. There are $K$ stages. In each stage every residue $d$ receives exactly
one new word $y$ with $z_d\cdot\sigma(y)\le0$; the word is appended to the list of $d$ and
$\sigma(y)$ is added to $z_d$. By \cref{C:lem:cover}, after $K$ stages the list of every $d$
satisfies~(ii), and $\norm{z_d}\le\sqrt{Km}$ holds throughout.

A stage consists of rounds. Let $D_0\subseteq\ZM$ be the set of residues that have not yet
received a word in the current stage. For $r\in\ZM$ define the score
\begin{equation}\label{C:eq:score}
   S(r)\;=\;\sum_{d\in D_0}\ \sum_{\substack{y\in Y\\ \lambda(y)=r-d}}
          \bigl(1-z_d\cdot\sigma(y)\bigr).
\end{equation}
A round picks a maximizer $r^\ast$ of $S$, inserts it into $R$, and then serves every
$d\in D_0$ that is \emph{eligible}, meaning that some word $y$ with $\lambda(y)=r^\ast-d$ has
$1-z_d\cdot\sigma(y)>0$. Such a word satisfies $z_d\cdot\sigma(y)\le0$ because the product is
an integer; the first such word is given to $d$, and $d$ leaves $D_0$. Every word placed in
the list of $d$ in this way has $\lambda(y)+d=r^\ast\in R$, which gives~(i).

\emph{Each round serves a fixed fraction.} Every pair $(d,y)\in D_0\times Y$ contributes to
exactly one score, namely $S(\lambda(y)+d)$, so
\[
   \sum_{r\in\ZM}S(r)\;=\;\sum_{d\in D_0}\Bigl(\abs{Y}-z_d\cdot\sum_{y\in Y}\sigma(y)\Bigr)
   \;=\;\abs{Y}\cdot\abs{D_0},
\]
because $\sum_{y\in Y}\sigma(y)=0$ by~(P1). Hence
$S(r^\ast)\ge\abs{Y}\abs{D_0}/M\ge\abs{D_0}/c$ by~(P2). A residue that is not eligible
contributes at most $0$ to $S(r^\ast)$. An eligible residue contributes at most three terms
by~(P3), each of size at most $1+\norm{z_d}\sqrt m\le1+m\sqrt K$. Therefore at least
\[
    \frac{\abs{D_0}}{3c\,(1+m\sqrt K)}
\]
residues are served in the round, and at least one whenever $D_0\neq\emptyset$. Put
\[
    t\;=\;\ceil{3c\,(1+m\sqrt K)(1+\ln M)} .
\]
After $t$ rounds of a stage fewer than $M\exp(-(1+\ln M))<1$ residues remain, so the stage is
complete. The total number of rounds, and hence $\abs{R}$, is at most $Kt=J$.

\emph{Cost of a round.} Let $\occ(t)=\abs{\{y\in Y:\lambda(y)=t\}}$ and, for each coordinate
$i$, $g_i(t)=\sum_{y:\lambda(y)=t}\sigma(y)_i$. Then~\eqref{C:eq:score} reads
\[
   S(r)=\sum_{d}[d\in D_0]\,\occ(r-d)\;-\;\sum_{i=1}^{m}\ \sum_{d}[d\in D_0]\,(z_d)_i\;g_i(r-d),
\]
that is, $m+1$ cyclic convolutions of integer vectors of length $M$ whose entries are bounded
by $K$ in absolute value. Splitting signed vectors into positive and negative parts and packing
each nonnegative vector into one integer, with a power-of-two base larger than $M$ times the
product of the two largest entries, reduces a convolution to one integer multiplication followed
by a reduction of the indices modulo $M$. With fast multiplication~\cite{HvdH21} a round costs
$M\cdot(m\log M)^{O(1)}$, including the search for eligible residues, which inspects at most
three words per residue. No word $x$ of the cube outside the pool is ever enumerated.

\emph{Removing repetitions.} Finally, in each list every later copy of a word that already
occurs is deleted, the order of first occurrences being preserved. This changes neither~(i)
nor~(ii), and the lists now consist of at most $K$ distinct words.
\end{proof}

\begin{remark}[Repetitions must be removed]\label{C:rem:dups}
The greedy rule can give the same word to a residue in two different stages: after $\sigma(y)$
is added, $z_d\cdot\sigma(y)$ is positive, but later additions may make it nonpositive again.
The final deletion step is therefore not cosmetic. The counting argument of \cref{C:sec:join}
and the bound of \cref{C:lem:Delta} both use that the words of a list are distinct; an example
where a retained repetition changes the count is given in \cref{C:app:checks}.
\end{remark}

\begin{remark}
\Cref{C:lem:cover} is a discrepancy-type statement: sign vectors whose partial sums stay short
cannot all have negative inner product with one fixed sign vector.
The content of \cref{C:prop:balance} is that such sequences can be found for all $M$ residues
simultaneously while using only polynomially many distinct values of $\lambda(y)+d$, and that
this takes time quasi-linear in $M$ although the cube has $2^m$ points.
\end{remark}

\section{Deterministic hashing of arbitrary integers}\label{C:sec:hash}

Let $M$ and $W=2^{w}$ be powers of two, $L=MW$, and let $A$ be an integer with $0\le A<L$. We
use the hash function
\begin{equation}\label{C:eq:hash}
    H(t)\;=\;\floor{\frac{A\,t}{W}}\bmod M ,\qquad t\in\Z .
\end{equation}
It is not additive, but it is additive up to a bounded carry.

\begin{lemma}[Rounding]\label{C:lem:round}
For integers $t_1,\dots,t_k$ there is $c\in\{0,1,\dots,k-1\}$ with
$H(t_1+\dots+t_k)=H(t_1)+\dots+H(t_k)+c$ in $\ZM$. This holds for negative integers as well.
\end{lemma}
\begin{proof}
Apply \cref{C:fact:floor} to the real numbers $At_i/W$ and reduce modulo $M$.
\end{proof}

\begin{lemma}[Choice of the multiplier]\label{C:lem:hash}
Let $S$ be a set of $N\ge2$ integers, let $M$ be the smallest power of two with $M\ge N$, and
let $W=2^{w}$ be the smallest power of two with $W>\max S-\min S$. One can compute
deterministically, in time and space $N\cdot(w+\log N)^{O(1)}$, a multiplier $A\in[0,L)$ such
that the bin occupancies $\occ(\beta)=\abs{\{t\in S:H(t)=\beta\}}$ of the hash~\eqref{C:eq:hash}
satisfy
\[
    \sum_{\beta\in\ZM}\occ(\beta)^2\;\le\;3N .
\]
Consequently at least $N/3$ bins are occupied, and $N\le M<2N$.
\end{lemma}

\begin{proof}
\emph{A relaxed collision event.} Let $u\ne v$ be in $S$ and write $Au=Wp+\eta$,
$Av=Wp'+\eta'$ with $0\le\eta,\eta'<W$. If $H(u)=H(v)$ then $p\equiv p'\pmod M$, hence
$A(u-v)\equiv\eta-\eta'\pmod L$ with $\abs{\eta-\eta'}<W$. Say that an integer $t$ is
\emph{near zero modulo $Q$} if $t\bmod Q$ has a representative in the half-open interval
$[-W,W)$. Thus a collision implies the event
\[
   \mathcal E_{u,v}(A):\qquad A(u-v)\ \text{ is near zero modulo } L .
\]
Let $E(A)$ be the number of ordered pairs $(u,v)$, $u\ne v$, for which $\mathcal E_{u,v}(A)$
holds. Then
$\sum_\beta\occ(\beta)^2=N+\abs{\{(u,v):u\ne v,\ H(u)=H(v)\}}\le N+E(A)$.

\emph{Conditional probabilities.} Fix $j\in\{0,\dots,\log_2L\}$ and $a\in[0,2^j)$, and let $A$
be uniform among the multipliers in $[0,L)$ with $A\equiv a\pmod{2^j}$. For a pair $(u,v)$ put
$\nu=\nu_2(u-v)$, which is less than $w$ because $0<\abs{u-v}<W$, and
\[
    q\;=\;\min\{L,\ 2^{\,j+\nu}\}.
\]
Writing $A=a+2^jA'$, the product $2^jA'(u-v)$ is uniform on the multiples of $q$ modulo $L$,
because $(u-v)/2^{\nu}$ is odd. Hence $A(u-v)\bmod L$ is uniform on the coset $a(u-v)+q\Z$
modulo $L$, which has $L/q$ points. If $q\le W$, the half-open interval $[-W,W)$ contains
exactly $2W/q$ points of every such coset. If $q>W$, then $q\ge 2W$ and the interval contains
at most one point of the coset, and it contains one exactly when $a(u-v)$ is near zero
modulo $q$. Writing $[\,\cdot\,]$ for the indicator of a condition, we get
\begin{equation}\label{C:eq:condprob}
  \Pr\bigl[\mathcal E_{u,v}(A)\,\big|\,A\equiv a \!\!\pmod{2^j}\bigr]=
  \begin{cases}
     2W/L, & q\le W,\\[3pt]
     (q/L)\cdot\bigl[\,a(u-v)\text{ is near zero modulo }q\,\bigr], & q>W.
  \end{cases}
\end{equation}

\emph{Conditional expectations.} Let $E_j(a)$ be the sum of~\eqref{C:eq:condprob} over all
ordered pairs. For $j=0$ every pair has $q=2^\nu<W$, so $E_0=N(N-1)\cdot 2W/L=2N(N-1)/M$.
Since $E_j(a)$ is the average of $E_{j+1}(a)$ and $E_{j+1}(a+2^j)$, we may fix the bits of $A$
from the lowest to the highest, each time keeping the value with the smaller conditional
expectation. After $\log_2L$ steps $A$ is determined and
\[
    E(A)\;\le\;\frac{2N(N-1)}{M}\;\le\;2(N-1),
    \qquad\text{so}\qquad \sum_\beta\occ(\beta)^2\le 3N .
\]
By the Cauchy--Schwarz inequality,
$N^2=(\sum_\beta\occ(\beta))^2\le\abs{\{\beta:\occ(\beta)>0\}}\cdot3N$.

\emph{Evaluating $E_j(a)$ without listing pairs.} Fix $j$, $a$ and a valuation
$\nu\in\{0,\dots,w-1\}$, and let $q=\min\{L,2^{j+\nu}\}$. The pairs with
$\nu_2(u-v)\ge\mu$ are the pairs that agree in their $\mu$ lowest bits. So the pairs with
valuation exactly $\nu$ are obtained by grouping $S$ according to the lowest $\nu$ bits,
counting, and subtracting the same count for the grouping according to the lowest $\nu+1$
bits, with the same $q$ in both counts.
If $q\le W$ the count for a grouping is $\sum g(g-1)$ over group sizes $g$.
If $q>W$, we sort the residues $au\bmod q$ inside each group and, for each $v$ of the group,
count by two binary searches the elements $u$ whose residue lies in the cyclic window
$[\,av-W,\ av+W)$ modulo $q$, which is the condition that $a(u-v)$ is near zero modulo $q$;
since $2W\le q$, the window does not overlap itself. The
diagonal pairs $u=v$ are counted once in the coarse and once in the fine grouping and
cancel. Each count costs $O(N\log N)$ operations on $O(w+\log N)$-bit numbers, and there are
$O(w)$ valuations, two candidate bits and $w+\log_2M$ bit positions.
\end{proof}

For a set with a single element we use the constant hash: $M=1$ and $H\equiv0$. With this
convention \cref{C:lem:round} holds trivially with $c=0$.

\paragraph{The pool of an active group.}
Let $G$ be a group of $m$ items, let $S=\{w(y):y\in\cube^{G}\}$ be its set of distinct sums and
$N=\abs S$. Enumerate the $2^m$ words once, sort their sums to obtain $S$, and let $H$ be the
hash of \cref{C:lem:hash} for $S$ (or the constant hash if $N=1$). For each occupied bin $\beta$
choose one \emph{representative} $y_\beta$ with $H(w(y_\beta))=\beta$, say the first in the
enumeration, and let
\[
    Y\;=\;\{\,y_\beta\,\}\ \cup\ \{\,\overline{y_\beta}\,\},\qquad \lambda(y)=H(w(y)),
\]
where $\beta$ ranges over the occupied bins and repeated words are kept once.

\begin{lemma}[Symmetrization]\label{C:lem:pool}
$(Y,\lambda)$ is a pool with parameter $c=6$. Moreover, every value $t\in S$ is the sum of at
most two words of $Y$, and of at most one word of $Y$ if $N=2^m$.
\end{lemma}
\begin{proof}
(P1) holds by construction. By \cref{C:lem:hash} there are at least $N/3>M/6$ representatives,
which gives~(P2); for $N=1$ we have $M=1$ and $\abs Y\ge1$.
For~(P3), note that $w(\bar y)=w(\bone)-w(y)$, so by \cref{C:lem:round} with $k=2$ the label of
$\overline{y_\beta}$ is $H(w(\bone))-\beta$ or $H(w(\bone))-\beta-1$. A fixed label $\gamma$
can therefore be the label of a complement only for the two bins
$\beta\in\{H(w(\bone))-\gamma,\ H(w(\bone))-\gamma-1\}$, and it is the label of exactly one
representative. Hence at most three words carry the label $\gamma$.

Two representatives have different labels and hence different sums, so at most one
representative has sum $t$. A complement $\overline{y_\beta}$ has sum $t$ only if
$w(y_\beta)=w(\bone)-t$, which again determines $\beta$. This gives the bound two. If
$N=2^m$, all words have different sums and the bound is one.
\end{proof}

\section{Two lists and one exact join}\label{C:sec:join}

\subsection{Setting}\label{C:sec:setting}

The items are divided into three disjoint groups: an \emph{active} group of $m$ items, $m$ a
positive multiple of four, whose positions we number $0,\dots,m-1$; a \emph{left-private}
group of $a$ items; and a \emph{right-private} group of $b$ items, $m+a+b=n$. Masks of the
three groups are written $x\in\cube^m$, $u\in\cube^a$, $v\in\cube^b$, and
\[
   \alpha(u),\qquad \beta(v)
\]
denote the sums of the private masks. A \emph{solution} is a triple $(x,u,v)$ with
$w(x)+\alpha(u)+\beta(v)=T$. Let $U=\{\alpha(u):u\in\cube^a\}$ be the set of distinct
left-private sums and $\mult(\alpha)=\abs{\{u:\alpha(u)=\alpha\}}$.

We are given a hash $H\colon\Z\to\ZM$ as in \cref{C:sec:hash}, with \emph{carry set}
$C=\{0,1,2,3\}$ (or $C=\{0\}$ for the constant hash), a pool $(Y,\lambda)$ of active words
with $\lambda(y)=H(w(y))$, the set $R$ and the lists $Y_d$ of \cref{C:prop:balance}, and a
\emph{rotation} $\rho\in\ZM$ to be chosen later.

\paragraph{Cuts.}
For $p\in\{0,\dots,m/2-1\}$ let $I_p=\{p,p+1,\dots,p+m/2-1\}$; the \emph{cut} $p$ splits the
active positions into $I_p$ and its complement. A signed vector $e\in\{-1,0,1\}^m$ is
\emph{balanced at $p$} if it has at most $m/4$ nonzero entries in $I_p$ and at most $m/4$
outside $I_p$.

\begin{lemma}[Balanced cut]\label{C:lem:cut}
Every $e\in\{-1,0,1\}^m$ with $\abs{\supp(e)}\le m/2$ is balanced at some cut
$p\in\{0,\dots,m/2-1\}$.
\end{lemma}
\begin{proof}
Let $t=\abs{\supp(e)}$ and, for $p=0,\dots,m/2$, let $c(p)$ be the number of nonzero entries in
the window of length $m/2$ starting at position $p$, so that the window for $p=m/2$ is the
complement of $I_0$. Then $c(m/2)=t-c(0)$ and $\abs{c(p+1)-c(p)}\le1$. The integers $2c(p)-t$
all have the parity of $t$, change by at most $2$ in each step, and take opposite values at
$p=0$ and $p=m/2$; hence $\abs{2c(p)-t}\le1$ for some $p$, and if this happens only for
$p=m/2$ it also happens for $p=0$. For this $p$ both $c(p)$ and $t-c(p)$ are at most
$\ceil{t/2}\le m/4$.
\end{proof}

We write $p(e)$ for the first cut at which $e$ is balanced; it exists by \cref{C:lem:cut}. We also fix a division of the
right-private items into two parts of $\ceil{b/2}$ and $\floor{b/2}$ items and write
$\beta(v)=\beta_1(v)+\beta_2(v)$ for the corresponding partial sums. For a cut $p$ put
\[
   s_1=w(e|_{I_p})+\beta_1(v),\qquad s_2=w(e|_{\overline{I_p}})+\beta_2(v),
   \qquad\text{so that}\quad s_1+s_2=w(e)+\beta(v).
\]

\begin{definition}[Records]\label{C:def:records}
\leavevmode
\begin{itemize}
\item A \emph{left record} is a pair $(\alpha,y)$ with $\alpha\in U$ and
$y\in Y_{d(\alpha)}$, where $d(\alpha)=H(\alpha)-\rho$. Its \emph{key} is $\alpha+w(y)$ and its
\emph{weight} is $\mult(\alpha)$.
\item A \emph{right record} is a pair $(v,e)$ with $v\in\cube^b$ and $e\in\{-1,0,1\}^m$,
$\abs{\supp(e)}\le m/2$, that passes the \emph{hash test} at the cut $p=p(e)$:
\begin{equation}\label{C:eq:test}
     H(s_1)+H(s_2)\ \in\ H(T)-R-\rho-C .
\end{equation}
Its key is $T-s_1-s_2=T-w(e)-\beta(v)$.
\item A left record $(\alpha,y)$ and a right record $(v,e)$ with equal keys form an
\emph{accepted pair} if $y+e\in\cube^m$ and $y$ is the first word of the list $Y_{d(\alpha)}$
within Hamming distance $m/2$ of $y+e$. We call this the \emph{ownership rule}.
\end{itemize}
\end{definition}

\subsection{Correctness}

\begin{lemma}[True solutions pass the hash test]\label{C:lem:pass}
Let $(x,u,v)$ be a solution, let $y\in Y_{d(\alpha(u))}$ and $e=x-y$. Then~\eqref{C:eq:test}
holds at every cut $p$.
\end{lemma}
\begin{proof}
We have $T=w(y)+\alpha(u)+s_1+s_2$. By \cref{C:lem:round} with four summands,
$H(T)=H(w(y))+H(\alpha(u))+H(s_1)+H(s_2)+c$ for some $c\in C$. By \cref{C:prop:balance}(i),
$H(w(y))+H(\alpha(u))-\rho=r$ for some $r\in R$. Hence $H(s_1)+H(s_2)=H(T)-r-\rho-c$.
\end{proof}

\begin{proposition}[One accepted pair per solution]\label{C:prop:bijection}
Every accepted pair $((\alpha,y),(v,e))$ corresponds to exactly $\mult(\alpha)$ solutions,
namely the triples $(y+e,u,v)$ with $\alpha(u)=\alpha$, and every solution arises from exactly
one accepted pair. Consequently the number of solutions equals the sum of the weights of the
left records over all accepted pairs.
\end{proposition}
\begin{proof}
Let $((\alpha,y),(v,e))$ be an accepted pair and $\alpha(u)=\alpha$. Equality of keys says
$\alpha+w(y)=T-w(e)-\beta(v)$, that is $w(y+e)+\alpha(u)+\beta(v)=T$, and $y+e$ is a binary
word, so $(y+e,u,v)$ is a solution.

Conversely let $(x,u,v)$ be a solution, $\alpha=\alpha(u)$ and $d=d(\alpha)$. By
\cref{C:prop:balance}(ii) the list $Y_d$ contains a word within distance $m/2$ of $x$; let $y$ be
the first one and $e=x-y$. Then $\abs{\supp(e)}=\abs{x\xor y}\le m/2$, the pair $(v,e)$ passes
the hash test at $p(e)$ by \cref{C:lem:pass} and is therefore a right record, the keys of
$(\alpha,y)$ and $(v,e)$ agree, and the ownership rule holds by the choice of $y$. So
$(x,u,v)$ arises from the accepted pair $((\alpha,y),(v,e))$.

It arises from no other accepted pair: if $(x,u,v)=(y'+e',u,v')$ for an accepted pair
$((\alpha',y'),(v',e'))$ with $\alpha(u)=\alpha'$, then $\alpha'=\alpha$, $v'=v$, and $y'$ is a
word of $Y_d$ within distance $\abs{\supp(e')}\le m/2$ of $x$ that is the first such word, so
$y'=y$ and $e'=e$. Since the words of $Y_d$ are distinct, $(\alpha,y)$ is a single left record.
\end{proof}

The argument does not distinguish between equal and distinct weights, and it uses no sign
condition. Ties among subset sums only affect the sizes of the groups of equal keys.

\subsection{Generating the right list}

Let $Z=R+C\subseteq\ZM$. A \emph{half-record} at a cut $p$ consists of the restriction of a
signed vector to one side of the cut, with at most $m/4$ nonzero entries, together with a mask
of the corresponding part of the right-private items. Since
\[
   \sum_{i\le m/4}\binom{m/2}{i}2^{i}\;\le\;2^{m/4}\cdot2^{m/2},
\]
each of the two lists of half-records at a cut has at most $2^{3m/4+\ceil{b/2}}$ entries, and
the two lists together determine at most $2^{3m/2+b}$ pairs.

\begin{lemma}[Right list]\label{C:lem:right}
A rotation $\rho$ and the list of all right records for this rotation can be computed in time
and space $\Ostar\bigl(2^{3m/4+b/2}+M+V\bigr)$, where the number $V$ of pairs of half-records
that are inspected satisfies
\begin{equation}\label{C:eq:V}
    \DR\;\le\;V\;\le\;\frac{m}{2}\,\abs{Z}\,\frac{2^{3m/2+b}}{M},
\end{equation}
and $\DR$ is the number of right records. In particular $\DR=\Ostar(2^{3m/2+b}/M)$.
\end{lemma}
\begin{proof}
For each cut $p$ generate the two lists of half-records together with the hash values
$H(s_1)$ and $H(s_2)$, and let $h_1^p,h_2^p\colon\ZM\to\Z$ be their histograms. The cyclic
convolution $h_1^p\ast h_2^p$ counts the pairs by the value of $H(s_1)+H(s_2)$; let $G$ be the
sum of these convolutions over the $m/2$ cuts. For a rotation $\rho$ the number of pairs,
over all cuts, that satisfy~\eqref{C:eq:test} is
\[
    V(\rho)\;=\;\sum_{z\in Z}G\bigl(H(T)-z-\rho\bigr),
\]
which is again a cyclic convolution and can be tabulated for all $\rho$ in time $\Ostar(M)$.
Since $\sum_\rho V(\rho)=\abs Z\sum_\gamma G(\gamma)\le\abs Z\,(m/2)\,2^{3m/2+b}$, the minimizer
$\rho$ satisfies the upper bound in~\eqref{C:eq:V} with $V=V(\rho)$.

For this $\rho$, store the half-records of each cut in bins according to their hash value. For
every occupied first bin $\gamma_1$ and every $z\in Z$, inspect all pairs formed with the
second bin $H(T)-z-\rho-\gamma_1$. Because $Z$ is a set, every ordered pair of bins is treated
at most once, so exactly $V(\rho)$ pairs are inspected. An inspected pair determines $(v,e)$;
it is output as a right record if and only if the current cut equals $p(e)$. Thus each right
record is output once, namely at its first balanced cut, whether or not the same $(v,e)$ would
also pass the test at another cut, and $\DR\le V(\rho)$.
\end{proof}

\paragraph{Summary of costs.}
Enumerating the active group, building the hash and the pool takes $\Ostar(2^m)$
(\cref{C:lem:hash}), the lists $Y_d$ take $\Ostar(M)$ (\cref{C:prop:balance}), and there are at
most $K\abs U$ left records. Together with \cref{C:lem:right}, all records can be generated and
sorted by key in time and space
\begin{equation}\label{C:eq:prepcost}
   \Ostar\Bigl(2^{m}+M+\abs U+2^{3m/4+b/2}+\frac{2^{3m/2+b}}{M}\Bigr),
\end{equation}
provided the set $U$ with its multiplicities is available within this bound.

\section{Using collisions twice}\label{C:sec:prep}

The cost bound~\eqref{C:eq:prepcost} is good when the hash range $M$ is close to $2^m$. If the
active group has few distinct sums, $M$ is small and the filter is weak. This section shows
that the loss can be recovered exactly: the group that lacks distinct sums can take over
additional private items at no cost.

\begin{lemma}[Preparation]\label{C:lem:prep}
Let $m$ be a multiple of four with $0<m\le n/2$. In time and space
\[
    \Ostar\bigl(2^{m}+2^{\,n/2-m/4}+2^{\,n-3m/2}\bigr)
\]
one can either compute the number of solutions, or construct a division of the items into
groups as in \cref{C:sec:setting} together with the sorted lists of left and right records, such
that the number of left records is at most $K2^m$ and the number of right records is
$\DR=\Ostar(2^{\,n-3m/2})$.
\end{lemma}

\begin{proof}
Take two disjoint blocks of $m$ items each and let $b_0=n-2m$ be the number of remaining
items. Enumerate the $2^m$ sums of each block and sort them. Call the block with more distinct
sums \emph{active} (the first block in case of a tie) and let $N$ be its number of distinct
sums; the other block then has at most $N$ distinct sums. Put
\[
     s\;=\;m-\ceil{\log_2N},\qquad\text{so that}\qquad N\,2^{s}\le2^{m}.
\]

\emph{Direct branch: $s\ge b_0$.} Form the list of all sums of a distinct active sum and a
mask of the remaining $b_0$ items, with multiplicities; it has at most $N2^{b_0}\le2^m$
entries. The other block has at most $2^m$ distinct sums with multiplicities. Sorting both
lists and matching complementary values gives the number of solutions in time $\Ostar(2^m)$.

\emph{Join branch: $s<b_0$.} Move $s$ of the remaining items to the other block. The resulting
left-private group has $a=m+s$ items and the right-private group $b=b_0-s$ items. Extending
the at most $N$ distinct sums of the other block by one moved item at a time, and merging equal
sums after each step, yields the set $U$ of distinct left-private sums with multiplicities;
all intermediate lists have at most $N2^{s}\le2^{m}$ entries.

Let $H$ be the hash of \cref{C:sec:hash} for the active sums. Its range is the smallest power of
two that is at least $N$, that is $M=2^{m-s}$. Build the pool (\cref{C:lem:pool}), the lists
$Y_d$ and the set $R$ (\cref{C:prop:balance}), and the records (\cref{C:sec:join}). There are at
most $K\abs U\le K2^m$ left records. In~\eqref{C:eq:prepcost} we have $M\le2^m$,
$\abs U\le2^m$,
\[
   \frac{3m}{4}+\frac b2\;\le\;\frac{3m}{4}+\frac{b_0}{2}\;=\;\frac n2-\frac m4,
   \qquad
   \frac{2^{3m/2+b}}{M}\;=\;2^{\,3m/2+b_0-s-(m-s)}\;=\;2^{\,m/2+b_0}\;=\;2^{\,n-3m/2},
\]
and $\abs Z\le4\abs R$ is polynomially bounded. This gives the stated bounds.
\end{proof}

The identity $2^{3m/2+b}/M=2^{n-3m/2}$ is the point of the construction: each hash bit lost
to collisions among the active sums is paid for by one item that leaves the right-private
group. The moved items do not increase the left list beyond $2^m$ distinct sums, because the
block they join has at most $N\le 2^{m-s}$ distinct sums of its own. Collisions are thus used
twice: once to choose the active block and once to compress the other one.

\section{The adaptive algorithm}\label{C:sec:alg}

\subsection{Pricing the join}

Suppose the join branch of \cref{C:lem:prep} has produced the two sorted lists. For a key $k$
let $L_k$ and $R_k$ be the sets of left and right records with key $k$, and let
\[
    P\;=\;\sum_{k}\abs{L_k}\cdot\abs{R_k}
\]
be the number of candidate pairs. $P$ is obtained from the run lengths of the sorted lists
without forming any pair. Expanding the join means examining all $P$ pairs, applying the
ownership rule to each, and adding the weights of the left records of the accepted pairs; by
\cref{C:prop:bijection} the result is the number of solutions. Since the ownership rule
inspects one list of at most $K$ words, expansion costs $\Ostar(P)$.

\begin{lemma}\label{C:lem:Delta}
$\abs{L_k}\le\Delta$ for every key $k$. Consequently $P\le\Delta\cdot\DR$.
\end{lemma}
\begin{proof}
For each $\alpha\in U$ fix one mask $u_\alpha$ with $\alpha(u_\alpha)=\alpha$. A left record
$(\alpha,y)$ with key $k$ defines the mask of the whole instance that equals $y$ on the active
group, $u_\alpha$ on the left-private group and $0$ on the right-private group; its sum is
$\alpha+w(y)=k$. Different records define different masks, because the words of each list are
distinct. So $\abs{L_k}$ is at most the number of masks with sum $k$, which is at most
$\Delta$. The second claim follows from $\sum_k\abs{R_k}=\DR$.
\end{proof}

The lemma uses no bound on the number of signed representations of a right key; the whole
dependence on collisions enters through the left list.

\subsection{Algorithm and proof of the main theorem}

\begin{algorithm}[t]
\caption{Deterministic counting of subset sums}\label{C:alg:count}
\DontPrintSemicolon
\KwIn{integers $w_1,\dots,w_n$ and $T$}
\KwOut{the number of $x\in\cube^n$ with $w(x)=T$}
\lIf{$n<10$}{\Return the count obtained by exhaustive enumeration}
\For{$j=0,1,\dots,\floor{n/4}$}{
   $m\gets4\floor{(n+j)/10}$\;
   run the preparation of \cref{C:lem:prep} with this $m$\;
   \lIf{the direct branch applies}{\Return its count}
   compute $\DR$ and $P=\sum_k\abs{L_k}\abs{R_k}$ from the sorted lists\;
   \If{$P\le2^{j}\,\DR$}{
      expand the join and \Return the sum of the weights of the accepted pairs\;
   }
   discard the lists\;
}
\Return the count obtained by meet in the middle (\cref{C:fact:mitm})\;
\end{algorithm}

\begin{proof}[Proof of \cref{C:thm:main}]
\emph{Correctness.} Every return statement of \cref{C:alg:count} outputs an exact count: by
exhaustive enumeration, by the direct branch of \cref{C:lem:prep}, by \cref{C:prop:bijection}, or
by \cref{C:fact:mitm}. The test $P\le2^j\DR$ affects only the running time.

\emph{Cost of one trial.} Let $n\ge10$, $0\le j\le n/4$ and $\tau_j=2(n+j)/5$. Then
$m=4\floor{(n+j)/10}$ satisfies $\tau_j-4<m\le\tau_j\le n/2$, so \cref{C:lem:prep} applies, and
\[
   \frac n2-\frac m4\;<\;\frac n2-\frac{\tau_j}{4}+1\;=\;\frac{4n-j}{10}+1\;\le\;\tau_j+1,
   \qquad
   n-\frac{3m}{2}\;<\;n-\frac{3\tau_j}{2}+6\;=\;\tau_j-j+6 .
\]
Hence the preparation costs $\Ostar(2^{\tau_j})$ and $\DR=\Ostar(2^{\tau_j-j})$. If the test
passes, the expansion costs $\Ostar(P)\le\Ostar(2^{j}\DR)=\Ostar(2^{\tau_j})$. So trial $j$
costs $\Ostar(2^{\tau_j})$ whether it succeeds or fails.

\emph{Stopping.} By \cref{C:lem:Delta} the test passes in every trial with $2^j\ge\Delta$. Let
$j^\ast=\ceil{\log_2\Delta}$. If $j^\ast\le\floor{n/4}$, the algorithm returns in trial
$j^\ast$ at the latest, after at most $n+1$ trials of cost $\Ostar(2^{\tau_{j^\ast}})$ each,
and
\[
     2^{\tau_{j^\ast}}\;\le\;2^{\,2(n+\log_2\Delta+1)/5}\;<\;2\cdot2^{2n/5}\Delta^{2/5}.
\]
Since $\tau_j\le n/2$ for all trials, the total is also $\Ostar(2^{n/2})$.
If $j^\ast>\floor{n/4}$, all trials together and the final meet in the middle cost
$\Ostar(2^{n/2})$, and in this case $\log_2\Delta>\floor{n/4}>n/4-1$, so
$2^{2n/5}\Delta^{2/5}>2^{n/2-2/5}$. In both cases the cost is
$\Ostar(\min\{2^{n/2},2^{2n/5}\Delta^{2/5}\})$.

\emph{Witness.} If the count is positive, fix $x_1,x_2,\dots$ in turn: set $x_i=0$ if the
instance on the remaining items with the current target has a solution, and otherwise set
$x_i=1$ and subtract $w_i$ from the target. This takes $n$ further counting calls on instances
with at most $n$ items whose maximum bin size is at most $\Delta$ by \cref{C:fact:restrict}, and
the bound is monotone in $n$ and $\Delta$.
\end{proof}

\begin{remark}
The algorithm can stop long before trial $\ceil{\log_2\Delta}$: what it tests is the number of
candidate pairs for the given target and the chosen blocks, not a global property of the
instance. For example, when $s=0$ the left-private group is one of the two blocks, and a left
record with key $k$ determines a mask of the two blocks with sum $k$. Distinctness of the
$2^{2m}$ sums of these $2m$ items alone therefore forces $P\le\DR$ in trial $j=0$.
\end{remark}

\subsection{A local criterion}\label{C:sec:local}

The next statement identifies a quantity, depending only on the two blocks, that can replace
$\Delta$ in \cref{C:lem:Delta}.

\begin{proposition}[Local bound]\label{C:prop:kappa}
In the join branch of \cref{C:lem:prep}, let $S$ be the set of distinct active sums, $U$ the set
of distinct left-private sums, and
\[
    \kappa\;=\;\max_{z\in\Z}\ \bigl|\,S\cap(z-U)\,\bigr| ,
\]
the largest number of ways to write an integer as a sum of an element of $S$ and an element of
$U$. Then
\[
     P\;\le\;\min\{\Delta,\ 2\kappa\}\cdot\DR ,
\]
and $P\le\min\{\Delta,\kappa\}\cdot\DR$ if all $2^m$ active sums are distinct.
\end{proposition}
\begin{proof}
A left record $(\alpha,y)$ with key $k$ has $y\in Y$ and $\alpha=k-w(y)\in U$, so it is
determined by $y$. Its active sum $t=w(y)$ lies in $S\cap(k-U)$, a set of at most $\kappa$
elements, and by \cref{C:lem:pool} every $t$ is the sum of at most two words of the pool, or of
at most one if all active sums are distinct. Since each list contains a word at most once,
$\abs{L_k}\le2\kappa$, respectively $\abs{L_k}\le\kappa$. Combine this with
\cref{C:lem:Delta}.
\end{proof}

\begin{example}[Exponentially many collisions, first trial succeeds]\label{C:ex:local}
Let $m$ be a multiple of four and $n=5m/2$. Let the first block consist of the powers of two
$1,2,\dots,2^{m-1}$, the second block of the numbers $i\cdot2^m$ for $1\le i\le m$, and let the
last $m/2$ items be arbitrary. In trial $j=0$ we have $4\floor{n/10}=m$. The first block has
$2^m$ distinct sums and the second at most $1+m(m+1)/2$, so the first block is active, $s=0$,
and all active sums are distinct. The left-private sums are multiples of $2^m$ and the active
sums are $0,\dots,2^m-1$, so every integer has at most one decomposition and $\kappa=1$. By
\cref{C:prop:kappa}, $P\le\DR$ and the first trial succeeds, in time $\Ostar(2^{2n/5})$. Yet the
second block alone has $2^m$ masks and at most $1+m(m+1)/2$ sums, so
\[
    \Delta\;\ge\;\frac{2^{m}}{1+m(m+1)/2}\;=\;2^{\,2n/5-O(\log n)} ,
\]
for which \cref{C:thm:main} by itself only guarantees the meet-in-the-middle bound.
\end{example}

\section{Discussion}\label{C:sec:disc}

\paragraph{What the exponent $2/5$ measures.}
The analysis charges three quantities, on a logarithmic scale: $m$ for enumerating the active
group, $a$ for the left-private masks, and $\tfrac32m+b-h$ for the signed changes after
thinning by a hash with $2^{h}=M\le2^m$ values. The value $\tfrac32m$ cannot be lowered within
this scheme, since already the vectors with exactly $m/2$ nonzero entries number
$\binom{m}{m/2}2^{m/2}=2^{3m/2-O(\log m)}$. The last two charges have mean
\[
    \frac{a+b+\tfrac32m-h}{2}\;=\;\frac{n+\tfrac12m-h}{2}\;\ge\;\frac n2-\frac m4 ,
\]
so the largest charge is at least $\max\{m,\ \tfrac n2-\tfrac m4\}\ge\tfrac{2n}{5}$, with
equality at $m=2n/5$. Within this accounting no other choice of the parameters gives an
exponent below $2/5$. This is a statement about one calculation. It does not limit algorithms
that compress the lists further, treat the rotations differently, or use other ideas.

\paragraph{Open questions.}
\begin{enumerate}
\item \emph{Unrestricted collisions.} \Cref{C:thm:main} improves on meet in the middle only for
$\Delta<2^{n/4}$. Is there a deterministic counting algorithm with exponent below $1/2$ for
every $\Delta$? For decision, the deterministic result of~\cite{AKKN16} covers
$\Delta\ge2^{0.661n}$, and the algorithms of~\cite{Ope26,LY26,Jai26} cover all instances.
\item \emph{A collision-free exponent.} Can an exponent such as $0.4$, or the exponent
$0.432838$ of~\cite{Sal26}, be kept deterministically for every collision pattern?
\item \emph{Space.} The algorithm stores both lists, so its space equals its time. Can the
right list be generated as a sorted stream, in the spirit of~\cite{SS81}?
\item \emph{Local structure.} \Cref{C:prop:kappa} shows that the relevant quantity is local to
two blocks of $m$ items. Which instances admit a choice of blocks with small $\kappa$, and can
such a choice be found within the time bound?
\item \emph{Polynomial factors.} The bound of \cref{C:app:poly} is far from what an
implementation would need; we made no attempt to optimize it.
\end{enumerate}

\clearpage
\part{The Worst Case in \texorpdfstring{Time $2^{0.4967n}$ and Space $2^{0.3096n}$}{Time 2\textasciicircum(0.4967n) and Space 2\textasciicircum(0.3096n)}}\label{part:T}

\noindent\fcolorbox{accent!40}{accent!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part III in brief.} We give a deterministic algorithm that decides \textsc{Subset Sum} for $n$ arbitrary integers
in time $\Ostar(2^{0.496700n})$ and space $\Ostar(2^{0.309561n})$, and finds a solution within
the same bounds. No promise on the input is used: equal subset sums, repeated weights and
negative weights are allowed. The algorithm follows the representation approach with partial
matching of Li and Ye and removes the randomness from it. Pairs of nearby words are found
through a spectral bound on Hamming spheres and fixed by conditional expectations; a
multiplicative hash with an offset replaces random moduli; and the test whether a word and a
signed change add up to a binary word is expanded into an explicit signed family of labels on
blocks of $\Theta(\sqrt n)$ coordinates, with the rule for each block chosen from the labels
seen so far. A depth-first evaluation of the resulting label tree reconstructs the right-hand
records from the labels emitted by the left-hand side, which keeps the space near the size of
one group of items rather than the size of the largest list. The exponents are certified by a
table of sixteen rational parameter sets and $132$ inequalities, which we re-verified in
interval arithmetic.}}
\bigskip

\section{Part III: the question and the result}\label{T:sec:intro}

In the \textsc{Subset Sum} problem we are given integers $w_1,\dots,w_n$ and a target $T$ in
binary and ask whether $\sum_i w_ix_i=T$ for some $x\in\cube^n$. Horowitz and
Sahni~\cite{HS74} solved it in time and space $\Ostar(2^{n/2})$ by meet in the middle, and
Schroeppel and Shamir~\cite{SS81} reduced the space to $\Ostar(2^{n/4})$. For half a century
no algorithm with a smaller exponent in the time bound was known for worst-case inputs.

This changed in 2026. Randomized algorithms now break the meet-in-the-middle barrier:
\cite{Ope26} reports time $O(2^{0.49n})$, and Li and Ye~\cite{LY26} obtain
$O(2^{0.49999\overline{7}n})$ by combining the representation technique~\cite{HGJ10} in the
form of Randolph and W\k{e}grzycki~\cite{RW26} with a nontrivial algorithm for partial match.
A deterministic bound below $2^{n/2}$ is reported in the preprint~\cite{Jai26}, with exponent
$0.4986298$; for instances whose subset sums are all distinct, Salas~\cite{Sal26} gives a
deterministic $\Ostar(2^{0.432838n})$ algorithm. On the side of space, the bound of~\cite{SS81} was improved, at time
$\Ostar(2^{n/2})$ and with randomization, to $\Ostar(2^{0.249999n})$ by Nederlof and
W\k{e}grzycki~\cite{NW21}, to $\Ostar(2^{0.246n})$ in~\cite{BCKM24}, and to $O(2^{n/5})$ words
in~\cite{OpeA}.

\subsection{Result}

\begin{theorem}[Main theorem]\label{T:thm:main}
There is a deterministic algorithm that, given integers $w_1,\dots,w_n$ and $T$ in binary,
decides whether $\sum_iw_ix_i=T$ has a solution $x\in\cube^n$ in time
$\Ostar(2^{0.496700\,n})$ and space $\Ostar(2^{0.309561\,n})$, and outputs a solution if one
exists. Equal subset sums, repeated weights and negative weights are allowed.
\end{theorem}

The star suppresses factors polynomial in the bit length of the input. \Cref{T:tab:compare}
below places the theorem among the bounds mentioned above.

Some remarks on what is and is not claimed.
\begin{itemize}
\item \emph{Decision, not counting.} The algorithm removes subsets with equal sums before it
searches, so it decides existence and recovers a solution by self-reduction, but it does not
count solutions.
\item \emph{Explicit and uniform.} Every object the algorithm uses is constructed within the
stated bounds: orientations and hash parameters by conditional expectations, set systems on
blocks of $\Theta(\sqrt n)$ coordinates by greedy covering, and one permutation per block by
exhaustive search.
\item \emph{Asymptotic.} The block length is a multiple of $200000$ and several estimates need
it to be large. The result is of theoretical interest only; we do not estimate a crossover
point.
\item \emph{Time and space.} The space bound is far below the time bound, but above the space
$2^{n/4}$ of~\cite{SS81}, which runs in time $2^{n/2}$. We do not know whether a time
exponent below $1/2$ is compatible with space $2^{n/4}$.
\end{itemize}

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.15}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Reference & Algorithm & Time exponent & Space exponent\\
\midrule
Horowitz--Sahni \cite{HS74} & deterministic & $0.5$ & $0.5$\\
Schroeppel--Shamir \cite{SS81} & deterministic & $0.5$ & $0.25$\\
Nederlof--W\k{e}grzycki \cite{NW21} & randomized & $0.5$ & $0.249999$\\
Belova et al.\ \cite{BCKM24} & randomized & $0.5$ & $0.246$\\
\cite{OpeA} (preprint) & randomized & $0.5$ & $0.2$\\
Li--Ye \cite{LY26} (preprint) & randomized & $0.49999\overline{7}$ & not stated\\
\cite{Ope26} (preprint) & randomized & $0.49$ & not stated\\
Jain \cite{Jai26} (preprint) & deterministic & $0.4986298$ & not stated\\
\midrule
\textbf{This part} & deterministic & $0.496700$ & $0.309561$\\
\bottomrule
\end{tabular}
\caption{Worst-case bounds for \textsc{Subset Sum} with $n$ arbitrary integers; an exponent
$c$ stands for $\Ostar(2^{cn})$. Entries marked as preprints are quoted as their authors state
them.}
\label{T:tab:compare}
\end{table}

\subsection{Overview of the algorithm}\label{T:sec:overview}

The algorithm derandomizes the approach of~\cite{LY26}. \Cref{T:fig:pipeline} shows its stages;
we describe them in the order in which this part treats them.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth,
   box/.style={draw=black!60, rounded corners=2pt, align=center, inner sep=4pt,
               text width=2.42cm, minimum height=2.05cm}]
  \node[box] (a) at (0,0) {\textbf{Pools}\\[2pt] two groups of $m$ items;\\ one word per sum\\[2pt] \S\ref{T:sec:prelim}};
  \node[box, right=0.42cm of a] (b) {\textbf{Layers}\\[2pt] dense sets have many pairs at distance $sm$\\[2pt] \S\ref{T:sec:layers}--\ref{T:sec:rows}};
  \node[box, right=0.42cm of b] (c) {\textbf{Hash filter}\\[2pt] one of $N$ neighbours survives per word\\[2pt] \S\ref{T:sec:hash}};
  \node[box, right=0.42cm of c, fill=ours!10, draw=ours!70!black] (d) {\textbf{Join}\\[2pt] $x=y+e$:\\ equal keys and\\ $y+e$ binary\\[2pt] \S\ref{T:sec:join}};
  \node[box, right=0.42cm of d] (e) {\textbf{Label tree}\\[2pt] signed count, depth first, right side rebuilt at leaves\\[2pt] \S\ref{T:sec:blocks}--\ref{T:sec:dfs}};
  \foreach \u/\v in {a/b,b/c,c/d,d/e} \draw[->, line width=0.7pt] (\u) -- (\v);
\end{tikzpicture}
\caption{The stages of the algorithm.}
\label{T:fig:pipeline}
\end{figure}

\paragraph{Representations.}
Two disjoint groups of $m\approx0.3096\,n$ items are singled out; the other items are
\emph{private} and are divided between a left and a right list. Let $x$ be the restriction of
a solution to one of the groups. We write $x$ as $y+e$, where $y$ is another subset of the
group at Hamming distance $sm$ from $x$ and $e\in\{-1,0,1\}^m$ is a \emph{signed change}. The
left list holds the sums $w(y)$ plus left-private sums, the right list holds the target minus
the sum of a subset of the other group, of a change $e$ and of right-private items. A solution
appears as a pair with equal keys such that $y+e$ is a binary word. Since $x$ has many
representations $y+e$, a hash filter that keeps about one of them makes both lists short.

\paragraph{Enough neighbours (\cref{T:sec:layers,T:sec:rows}).}
A representation needs a word $y$ of the same pool near $x$. A spectral estimate for the
Hamming sphere shows that every set of at least $2^{0.98m}$ words has many pairs at distance
$sm$. We peel the pool in layers: words that have many neighbours are \emph{served} and
removed, and what remains after polynomially many rounds is small enough to be treated by a
direct meet in the middle. A translation of the cube and a division into blocks of
$k=\Theta(\sqrt n)$ coordinates, both fixed by conditional expectations, bring the pairs into
a normal form in which the word and the change have prescribed weights in every block.

\paragraph{A hash that hits every translate (\cref{T:sec:hash}).}
For each served word we keep a \emph{row} of $N$ neighbours. One multiplicative hash with an
offset, fixed bit by bit, spreads at least half of the rows over a constant fraction of the
$M\approx N$ bins. A greedy argument then gives a set $R$ of $O(n)$ residues that meets every
translate of the occupied bins of each of these rows. Keeping only left records whose hash
value lies in a translate of $R$ retains at least one representation of every served word
and shrinks both lists by a factor of about $N$.

\paragraph{Legality as a signed sum of labels (\cref{T:sec:blocks,T:sec:tree}).}
Equal keys do not suffice: $y+e$ must be binary, which is a partial-match condition between
$y$ and $e$, and the number of pairs with equal keys can exceed every bound we can afford.
Instead of comparing pairs, we write the indicator of the condition, block by block, as a
signed sum over \emph{labels} that the word and the change emit independently of each other.
A \emph{rule} with two parameters trades the number of labels of the word against that of the
change. Which rule is used in a block depends on the \emph{colours} of the labels chosen in
the earlier blocks; an approachability argument keeps both totals within their budgets along
every path, and a table of sixteen rules certifies that a suitable rule always exists.

\paragraph{Small space (\cref{T:sec:dfs}).}
Storing the changes together with the right-private masks would take space $2^{0.3316n}$. We follow the labels
of the left side depth first and, at a leaf of the label tree, reconstruct exactly those
changes that emit the labels on the path. The reconstructed set is small, the remaining
arithmetic is a merge of sorted streams, and the largest stored object is a pool of $2^{m}$
words.

\subsection{Organization}

\Cref{T:sec:prelim} fixes notation and parameters. \Cref{T:sec:layers,T:sec:rows,T:sec:hash} construct
layers, rows and the hash filter. \Cref{T:sec:join} defines the join and proves its correctness.
\Cref{T:sec:blocks,T:sec:tree,T:sec:dfs} treat the label expansion, the choice of rules and the
depth-first evaluation. \Cref{T:sec:account} collects the resource bounds and proves
\cref{T:thm:main}; \cref{T:sec:cert} contains the numerical certificate. \Cref{T:sec:sparse}
describes an optional first pass that is faster when few illegal pairs exist, and
\cref{T:sec:disc} lists open questions.

\section{Preliminaries and parameters}\label{T:sec:prelim}

\subsection{Notation and cost model}

For a set $I$ of items and a word $x\in\cube^{I}$ we write $w(x)=\sum_{i\in I}w_ix_i$, and
similarly for signed vectors $e\in\{-1,0,1\}^{I}$. For $x,y\in\cube^m$, $\abs x$ is the
Hamming weight and $x\xor y$ the coordinatewise sum modulo two. Logarithms are to base two
unless written $\ln$. $H(t)=-t\log t-(1-t)\log(1-t)$ is the binary entropy, and
\[
    h(u,v)\;=\;u\,H(v/u)\qquad(0\le v\le u),\qquad h(0,0)=0 .
\]
We use the following standard facts. For integers $0\le V\le K'$ with $K'=uK$, $V=vK$,
\begin{equation}\label{T:eq:binom}
   \frac{2^{K h(u,v)}}{K'+1}\;\le\;\binom{K'}{V}\;\le\;2^{K h(u,v)} ,
\end{equation}
and for $0\le r\le D$ and $0<t<1$,
\begin{equation}\label{T:eq:tangent}
    h(D,r)\;\le\;\mathcal T(D,r,t)\;:=\;-r\log t-(D-r)\log(1-t),
\end{equation}
with equality at $r=Dt$; the right-hand side is affine in $r$.

We use a random-access machine and count bit operations; space is the number of working
bits. Let $\ell$ be the bit length of the input. $\Ostar(f)$ stands for $f\cdot\ell^{O(1)}$.
Factors of the form $2^{o(n)}$ that are not polynomial, such as $2^{O(\sqrt n\log n)}$, are
always written out. All choices among equal candidates are made by a fixed rule, so that the
algorithm is deterministic and every construction can be repeated with the same outcome.

\subsection{Parameters}\label{T:sec:param}

The algorithm depends on the following rational constants, which are used exactly as
written.
\begin{center}
\renewcommand{\arraystretch}{1.12}\small
\begin{tabular}{@{}lll@{}}
\toprule
Constant & Value & Role\\
\midrule
$s$ & $0.14943$ & relative Hamming distance between a word and its neighbour\\
$a$ & $0.06881$ & relative number of entries $-1$ of a change in a block\\
$z=s-a$ & $0.08062$ & relative number of entries $+1$ of a change in a block\\
$\lambda$ & $0.44042$ & relative weight of an oriented neighbour in a block\\
$p=\lambda+s-2a$ & $0.45223$ & relative weight of an oriented centre in a block\\
$\beta$ & $0.30956006$ & size of each of the two groups, relative to $n$\\
$\piL$ & $0.28363513$ & number of left-private items, relative to $n$\\
$\piR=1-2\beta-\piL$ & $0.09724475$ & number of right-private items, relative to $n$\\
$\cL^{\ast}$ & $0.296694$ & budget for the labels of the left side\\
$\cR^{\ast}$ & $0.140966$ & budget for the labels of the right side\\
\bottomrule
\end{tabular}
\end{center}
We also put $f=1-s$ and define two derived constants,
\begin{equation}\label{T:eq:L0R0}
\begin{aligned}
   \cR_0&=f-h(f,\lambda-a)&&=\;0.0097993\ldots,\\
   \cL_0&=\cR_0+s-h(s,a)+H(\lambda)-1\;=\;H(\lambda)-h(s,a)-h(f,\lambda-a)&&=\;0.0002064\ldots .
\end{aligned}
\end{equation}
In particular $0<\cL_0<\cL^{\ast}$ and $0<\cR_0<\cR^{\ast}$.

\paragraph{Blocks.}
For an instance with $n$ items let
\[
    k\;=\;200000\,\ceil{\sqrt n/200000},\qquad b\;=\;\floor{\beta n/k},\qquad m\;=\;kb .
\]
Thus $k=\Theta(\sqrt n)$, $b=\Theta(\sqrt n)$ and $m=\beta n-O(\sqrt n)$. Since $k$ is a
multiple of $200000$, the numbers $sk$, $ak$, $zk$, $\lambda k$, $pk$, $0.14k$, $0.18k$ and
$0.45k$ are integers, and $sk$ is even. If $m=0$ the instance is decided by exhaustive
search. All estimates below are for $n$ larger than a suitable absolute constant; smaller
instances are also decided by exhaustive search.

\paragraph{Groups.}
We fix two disjoint \emph{groups} $I_1,I_2$ of $m$ items each. The remaining $n-2m$ items are
\emph{private}: $\floor{\piL n}$ of them are \emph{left-private} and the other
$\piR n+O(\sqrt n)$ are \emph{right-private}. Masks of the left-private and right-private
items are denoted by $u$ and $v$. Within a group, positions are numbered $0,\dots,m-1$; a
\emph{layout} is a division of these positions into $b$ blocks of $k$ positions.

\paragraph{Pools.}
For each group we enumerate the $2^m$ words, sort them by their sum and keep one word for
every value. The set $F_0\subseteq\cube^m$ of kept words is the \emph{pool} of the group. Any
two words of a pool have different sums, and in a solution the restriction to a group can be
replaced by the pool word with the same sum. Hence the instance has a solution if and only if
it has one whose restrictions to $I_1$ and $I_2$ lie in the two pools.

\paragraph{Witnesses.}
A solution is recovered by self-reduction with $n$ further calls to the decision algorithm:
if a solution exists, test whether one exists that omits the first remaining item; if so
discard the item, otherwise include it and subtract its weight from the target. It therefore
suffices to prove the bounds of \cref{T:thm:main} for the decision problem.

\section{Layers and candidate pairs}\label{T:sec:layers}

\subsection{Layers of a pool}\label{T:sec:layerdef}

A pool is divided into \emph{layers} by the following procedure; the \emph{batch} it calls is
the subject of this section and of \cref{T:sec:rows,T:sec:hash}.

\begin{quote}
\textbf{Layering.} Let $F$ be the current set of words, initially the pool $F_0$.\\[2pt]
While $\abs F\ge2^{0.98m}$: call $F$ a \emph{snapshot}, with $U=\abs F$ and density
$\eta=U/2^m$. Put $G=F$. While $\abs G>U/2$, run a batch on $(F,G)$; it returns a nonempty set
of \emph{served centres} in $G$, which are deleted from $G$. The union of the served centres
of all batches is the \emph{removal layer} of the snapshot. Continue with $F=G$.\\[2pt]
The last set $F$, of size less than $2^{0.98m}$, is the \emph{final layer}.
\end{quote}

Every word of the pool lies in exactly one layer. Since a snapshot is at most half as large
as the previous one, there are at most $0.02m+2$ layers. While a snapshot is processed $F$
does not change; only $G$ shrinks. The layer of each word is recorded in an array indexed by
the pool. The batches of a snapshot are not stored: whenever they are needed again they are
recomputed, with the same outcome.

\subsection{The spectrum of a Hamming sphere}

Let $d=sm$ and $D=\binom md$. On functions $\cube^m\to\mathbb R$ we use the inner product
$\langle\phi,\psi\rangle=2^{-m}\sum_x\phi(x)\psi(x)$, and $P_d$ denotes the operator that
averages a function over the $D$ words at Hamming distance $d$:
$(P_d\phi)(x)=D^{-1}\sum_{\abs{x\xor y}=d}\phi(y)$. The characters
$\chi_S(x)=(-1)^{\sum_{i\in S}x_i}$ are eigenfunctions of $P_d$, and the eigenvalue $f_j$ of
$\chi_S$ depends only on $j=\abs S$: it is the expectation of $\chi_S$ on a uniform word of
weight $d$.

\begin{lemma}[Spectrum]\label{T:lem:spectrum}
For all $j$ we have $f_j>0$ if $j\le0.14m$ or $j\ge0.86m$, and
$\abs{f_j}\le2^{-0.02m}/4$ otherwise. In particular every eigenvalue of $P_d$ is at least
$-2^{-0.02m}/4$.
\end{lemma}
\begin{proof}
On a word of weight $d$ the signs $\chi_{\{i\}}$ sum to $m-2d=m(1-2s)$. Multiplying $\chi_S$
by this sum and taking expectations gives $f_0=1$, $f_1=1-2s$ and
\[
    (m-j)\,f_{j+1}\;=\;m(1-2s)\,f_j-j\,f_{j-1}.
\]
We show by induction that $f_{j+1}/f_j\ge0.45$ as long as $j\le0.14m$. This holds for $j=0$.
If $f_j/f_{j-1}\ge0.45$, then
\[
   \frac{f_{j+1}}{f_j}\;\ge\;\frac{m(1-2s)-j/0.45}{m-j}\;\ge\;0.45,
\]
because $1-2s-(j/m)/0.45\ge0.45\,(1-j/m)$ for $j/m\le0.14$; at $j/m=0.14$ this is the
inequality $0.39002\ldots>0.387$, and the difference of the two sides decreases with $j/m$.
Hence $f_j>0$ for $j\le0.14m$. Since $d$ is even, $f_{m-j}=f_j$.

Parseval's identity for the normalized indicator of the sphere reads
$\sum_j\binom mjf_j^2=2^m/D$. For $0.14m\le j\le0.86m$ we get, using~\eqref{T:eq:binom},
\[
   f_j^2\;\le\;\frac{2^m}{D\binom mj}\;\le\;(m+1)^2\,2^{-m(H(0.14)+H(s)-1)}
   \;\le\;\frac{2^{-0.04m}}{16},
\]
since $H(0.14)+H(s)-1>0.19$ and $16(m+1)^2\le2^{0.15m}$ for $m\ge200000$.
\end{proof}

\begin{lemma}[Many pairs at distance $d$]\label{T:lem:edges}
Let $F\subseteq\cube^m$ with $U=\abs F\ge2^{0.98m}$, $\eta=U/2^m$, and let $G\subseteq F$ with
$\abs G>U/2$. Then more than $U\eta D/8$ ordered pairs $(x,y)\in G\times G$ have Hamming
distance $d$.
\end{lemma}
\begin{proof}
Let $\delta=\abs G/2^m>\eta/2$. Write the indicator $1_G$ as $\delta$ plus a function
orthogonal to the constants, of squared norm $\delta(1-\delta)$. Since $\eta\ge2^{-0.02m}$,
all eigenvalues of $P_d$ are at least $-\eta/4$ by \cref{T:lem:spectrum}, so
\[
   \langle1_G,P_d1_G\rangle\;\ge\;\delta^2-\frac\eta4\,\delta(1-\delta)\;>\;\frac{\delta\eta}4 ,
\]
where the last step uses $\delta>\eta/2$. The left-hand side equals the number of ordered
pairs in question divided by $2^mD$, and $2^mD\cdot\delta\eta/4=\abs GD\eta/4>U\eta D/8$.
\end{proof}

\subsection{Balanced layouts}

We say that a set $\Delta$ of positions is \emph{balanced} in a layout if it has exactly $sk$
elements in every block.

\begin{lemma}[Layouts]\label{T:lem:layouts}
There is a family of $J\le m^{b-1}=2^{O(\sqrt n\log n)}$ layouts such that every set
$\Delta\subseteq\{0,\dots,m-1\}$ of size $sm$ is balanced in at least one of them. The family
can be enumerated with polynomial delay.
\end{lemma}
\begin{proof}
Let $C$ be a cyclically ordered set of $jk$ positions, $j\ge2$, and let $\Delta'\subseteq C$
have $jsk$ elements. Among the $\abs C$ cyclic intervals of length $k\floor{j/2}$ the average
number of elements of $\Delta'$ is the integer $sk\floor{j/2}$. This number changes by at
most one when the interval is shifted by one position, so some interval contains exactly
$sk\floor{j/2}$ elements. Split $C$ into this interval and its complement, each with the
inherited cyclic order, and continue with both parts, which consist of $\floor{j/2}$ and
$\ceil{j/2}$ blocks' worth of positions and contain the right number of elements of
$\Delta'$. Starting from all $m$ positions, after $b-1$ splits we arrive at $b$ blocks of $k$
positions, each with $sk$ elements of $\Delta$. A layout of the family is determined by the
starting position chosen at each of the $b-1$ splits, which gives at most $m^{b-1}$ layouts.
\end{proof}

For a layout let $K$ be the indicator of the words that have weight $sk$ in every block. For
sets $G\subseteq F$ as in \cref{T:lem:edges}, the number of ordered pairs
$(x,y)\in G\times F$ such that $x\xor y$ is balanced in the layout is
$\sum_{x\in G}(1_F\ast K)(x)$, where $\ast$ is convolution with respect to $\xor$. A
convolution is computed with the Walsh--Hadamard transform in $O(m2^m)$ operations on
$O(m)$-bit integers.

\begin{corollary}[Candidate pairs]\label{T:cor:E}
In time $2^{m+O(\sqrt n\log n)}$ and space $\Ostar(2^m)$ one can find a layout for which the
number $E$ of ordered pairs $(x,y)\in G\times F$ with $x\xor y$ balanced satisfies
\begin{equation}\label{T:eq:E}
     E\;\ge\;\frac{U\eta D}{8J}.
\end{equation}
\end{corollary}
\begin{proof}
By \cref{T:lem:edges,T:lem:layouts} the counts of the $J$ layouts add up to more than
$U\eta D/8$. Take a layout with the largest count.
\end{proof}

\section{Orientation, rows and batches}\label{T:sec:rows}

Throughout this section a snapshot $F$, a set $G\subseteq F$ with $\abs G>U/2$ and the layout
of \cref{T:cor:E} are fixed. A batch consists of the steps described here and in
\cref{T:sec:hash}.

\subsection{Types}

A \emph{translation} is a word $r\in\cube^m$; we write $\hx=x\xor r$ for the \emph{oriented}
word. A word $x$ is \emph{centre-typed} (with respect to $r$) if $\hx$ has weight $pk$ in
every block, and \emph{neighbour-typed} if $\hx$ has weight $\lambda k$ in every block. Put
\[
   D_0=\binom k{sk}^{\!b},\qquad
   \mup=\Bigl(2^{-k}\binom k{pk}\Bigr)^{\!b},\qquad
   \mul=\Bigl(2^{-k}\binom k{\lambda k}\Bigr)^{\!b},\qquad
   D_1=\Bigl[\binom{pk}{zk}\binom{(1-p)k}{ak}\Bigr]^{b}.
\]
$D_0$ is the number of balanced difference sets, $\mup$ and $\mul$ are the fractions of
centre-typed and neighbour-typed words, and $D_1$ is the number of \emph{candidates} of a
centre-typed word $x$: the words $y$ for which $\hy$ is obtained from $\hx$ by turning off
$zk$ ones and turning on $ak$ zeros in every block. A candidate is neighbour-typed because
$p-z+a=\lambda$, and it differs from $x$ in $sk$ positions of every block.

\begin{lemma}[Survival]\label{T:lem:theta}
Let $x,y$ be words such that $x\xor y$ is balanced. For a uniformly random translation $r$,
the probability that $x$ is centre-typed and $y$ is neighbour-typed is
\begin{equation}\label{T:eq:theta}
   \theta\;=\;\Bigl[2^{-k}\binom{sk}{ak}\binom{(1-s)k}{(\lambda-a)k}\Bigr]^{b}
   \;=\;\frac{\mup D_1}{D_0}.
\end{equation}
In this event $y$ is a candidate of $x$, and the signed vector $e=\hx-\hy$ has exactly $ak$
entries $-1$ and $zk$ entries $+1$ in every block.
\end{lemma}
\begin{proof}
The word $\hy$ is uniform, and $\hx$ differs from it exactly on the $sk$ positions of
$x\xor y$ in each block. If $\hy$ has $t$ ones on these positions and weight $\lambda k$ in
the block, then $\hx$ has weight $\lambda k-t+(sk-t)$ there, which equals $pk$ exactly when
$t=ak$. So in each block the event requires $ak$ ones among the $sk$ changed positions and
$(\lambda-a)k$ ones among the others, which gives the first expression. Then $e$ equals $-1$
on the $ak$ changed positions where $\hy$ is one and $+1$ on the other $zk$ changed
positions. The second expression follows by counting in two ways, within one block, the pairs
consisting of a word of weight $pk$ and one of its candidates:
$\binom k{pk}\binom{pk}{zk}\binom{(1-p)k}{ak}=
\binom k{sk}\binom{sk}{ak}\binom{(1-s)k}{(\lambda-a)k}$.
\end{proof}

\subsection{Choosing the translation}

For a translation $r$ let $Y_r$ be the set of neighbour-typed words of $F$ and let $E_r$ be
the number of the $E$ pairs of \cref{T:cor:E} that \emph{survive}, that is, pairs
$(x,y)\in G\times F$ with $x\xor y$ balanced, $x$ centre-typed and $y$ neighbour-typed.

\begin{lemma}[Orientation]\label{T:lem:orient}
In time $2^{m+O(\sqrt n)}$ and space $\Ostar(2^m)$ one can compute a translation $r$ with
\begin{equation}\label{T:eq:orient}
    2E_r\;\ge\;E\,\theta\,\Bigl(1+\frac{\abs{Y_r}}{U\mul}\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
For uniform $r$ we have $\EE E_r=E\theta$ by \cref{T:lem:theta} and $\EE\abs{Y_r}=U\mul$, so the
difference of the two sides of~\eqref{T:eq:orient} has mean zero. We fix $r$ block by block by
the method of conditional expectations. Suppose $r$ is fixed on the first $i$ blocks. Let
$E^{(i)}$ be the number of pairs $(x,y)\in G\times F$ with balanced difference whose
endpoints satisfy the type conditions on the first $i$ blocks, and let $Y^{(i)}$ be the number
of words of $F$ that satisfy the neighbour condition on these blocks. Since every later block
still contains $sk$ changed positions of every pair, the conditional expectations of $E_r$
and $\abs{Y_r}$ are $E^{(i)}\theta^{(b-i)/b}$ and $Y^{(i)}\mul^{(b-i)/b}$. For each of the
$2^k$ values of $r$ on the next block, $E^{(i+1)}$ is obtained by one convolution of the two
restricted indicator functions with $K$, and we keep a value that maximizes the conditional
expectation of $2E_r-E\theta(1+\abs{Y_r}/(U\mul))$. All quantities are rational numbers with
polynomially many bits.
\end{proof}

\subsection{Rows}

Fix $r$ as in \cref{T:lem:orient} and write $Y=Y_r$. The \emph{degree} of a centre-typed word
$x\in G$ is the number of its candidates that lie in $F$; these are the surviving pairs
$(x,y)$, so the degrees sum to $E_r$. One convolution yields all degrees. For
$i=0,\dots,m$ consider the class of centres with degree in $[2^i,2^{i+1})$ and choose the class
for which the product of its size $t$ and $N=2^i$ is largest. The centres of this class are
\emph{selected}. For a selected centre, its \emph{row} consists of the first $N$ of its
candidates that lie in $F$; a row is generated by enumerating the $D_1$ candidates and testing
membership in $F$. The sums of the words of a row are distinct because they belong to a pool.

\begin{lemma}[Rows]\label{T:lem:rows}
The number $t$ of selected centres and the row length $N$ satisfy
\begin{equation}\label{T:eq:tN}
    tN\;\ge\;\frac{U\eta\,\mup D_1}{32J(m+1)}\Bigl(1+\frac{\abs Y}{U\mul}\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
A class with parameters $(t',N')$ contributes less than $2t'N'$ to the sum of degrees, so
$E_r\le2(m+1)tN$. Combine this with~\eqref{T:eq:orient}, \eqref{T:eq:E}, \eqref{T:eq:theta} and
$D\ge D_0$.
\end{proof}

\Cref{T:sec:hash} shows how to \emph{serve} at least half of the selected centres; these are
the served centres that the batch returns.

\begin{lemma}[Sums over the batches of a snapshot]\label{T:lem:batches}
Let the batches of one snapshot have parameters $t_i,N_i$ and sets $Y_i$. Then
$\sum_it_i\le2U$,
\begin{equation}\label{T:eq:batchsum}
   \sum_i\frac1{N_i}\Bigl(1+\frac{\abs{Y_i}}{U\mul}\Bigr)\;\le\;\frac{64J(m+1)}{\eta\,\mup D_1},
\end{equation}
and the number of batches is at most $64J(m+1)/(\eta\mup)$. The total number of candidates
enumerated when all rows of the snapshot are generated once is at most $2UD_1$.
\end{lemma}
\begin{proof}
Each batch serves at least $t_i/2$ centres, which are deleted from $G$, and $\abs G\le U$;
this gives $\sum_it_i\le2U$. Dividing~\eqref{T:eq:tN} by $t_iN_i$ times the factor in front of
the bracket and summing over $i$ gives~\eqref{T:eq:batchsum}. Since $N_i\le D_1$ and the
bracket is at least one, every batch contributes at least $1/D_1$ to the left-hand side,
which bounds the number of batches. The last claim is $\sum_it_iD_1\le2UD_1$.
\end{proof}

A batch may serve far fewer than half of the words of $G$; the bound on the number of batches
is what pays for the repeated transforms.

\section{A deterministic hash filter}\label{T:sec:hash}

\subsection{The hash functions}

Let $N$ be the row length of a batch. Let $M$ be the smallest power of two with
$M\ge\max\{2,N\}$, let $W=2^{\omega}$ be the smallest power of two that exceeds the sum of the
absolute values of the weights of the group, and let $L=MW$. For integers $0\le A<L$ and
$0\le C<W$ define
\[
    \Ph(t)=\floor{\frac{At+C}W}\bmod M,\qquad \Pz(t)=\floor{\frac{At}W}\bmod M
    \qquad(t\in\Z).
\]
With the offset $C$, two different values collide with probability exactly $1/M$ on average
over the parameters, and the collision probability has a closed form (\cref{T:lem:collision})
that can be summed over all pairs of a row without listing them.

\begin{lemma}[Carry]\label{T:lem:carry}
For all integers $t_1,t_2$, the residue $\Ph(t_1)+\Pz(t_2)$ equals $\Ph(t_1+t_2)$ or
$\Ph(t_1+t_2)-1$.
\end{lemma}
\begin{proof}
$\floor{\xi_1+\xi_2}-\floor{\xi_1}-\floor{\xi_2}\in\{0,1\}$ for real $\xi_1,\xi_2$; apply this
to $(At_1+C)/W$ and $At_2/W$.
\end{proof}

For an integer $t$ and a modulus $Q$ let $\abs t_Q$ be the distance from $t$ to the nearest
multiple of $Q$, and write $(\xi)_+=\max\{\xi,0\}$.

\begin{lemma}[Collision probability]\label{T:lem:collision}
Let $\Delta$ be an integer with $0<\abs\Delta<W$ and $\nu=\nu_2(\Delta)$, and let $t\in\Z$.
\begin{enumerate}[label=(\roman*)]
\item For fixed $A$ and uniform $C\in[0,W)$,
$\ \Pr[\Ph(t+\Delta)=\Ph(t)]=(W-\abs{A\Delta}_L)_+/W$.
\item Let $0\le j\le\log L$ and $0\le a'<2^j$, and let moreover $A$ be uniform among the
multipliers in $[0,L)$ with $A\equiv a'\pmod{2^j}$. With $Q=\min\{L,2^{j+\nu}\}$,
\begin{equation}\label{T:eq:colprob}
   \Pr[\Ph(t+\Delta)=\Ph(t)]\;=\;
   \begin{cases}
       1/M, & Q\le W,\\[2pt]
       \dfrac{Q}{LW}\,\bigl(W-\abs{a'\Delta}_Q\bigr)_+, & Q>W.
   \end{cases}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The bins of $\Ph$ are the $M$ intervals of length $W$ of $\Z/L\Z$, and $M\ge2$. The points
$X=At+C$ and $X+A\Delta$ have cyclic distance $\delta=\abs{A\Delta}_L$ modulo $L$. If
$\delta\ge W$ they lie in different bins. If $\delta<W$ they lie in the same bin exactly when
adding the signed displacement to $X\bmod W$ does not leave $[0,W)$. As $C$ runs through
$[0,W)$, the residue $X\bmod W$ takes every value once, and $W-\delta$ of these values
qualify.

(ii) Write $A=a'+2^jA'$. Since $\Delta/2^\nu$ is odd, $A\Delta\bmod L$ is uniform on the coset
$a'\Delta+Q\Z$ modulo $L$, which has $L/Q$ points. By~(i) the probability is $Q/(LW)$ times
the sum of $(W-\abs g_L)_+$ over the coset. If $Q\le W$ then $Q$ divides $W$, and
$\sum_{g\in c+Q\Z}(W-\abs g)_+=W^2/Q$ for every $c$: the summand counts the pairs
$(i,i')\in[0,W)^2$ with $i-i'=g$, and for each $i'$ there are $W/Q$ values of $i$ with
$i-i'\equiv c\pmod Q$. If $Q>W$ then $Q\ge2W$; a point of the coset has distance at least
$\abs{a'\Delta}_Q$ from every multiple of $L$, one point attains this distance, and all others
are at distance at least $Q/2\ge W$.
\end{proof}

\subsection{The hash lemma}

\begin{lemma}[Hash lemma]\label{T:lem:hash}
Let $t$ rows of $N$ words each be given by a procedure that regenerates them one at a time;
the words of a row have distinct sums. One can compute $A$, $C$ and a set
$R\subseteq\ZM$ with $\abs R=O(n)$ such that at least $t/2$ of the rows have the following
property: if $S$ is the set of values $\Ph(w(y))$ for the words $y$ of the row, then
\begin{equation}\label{T:eq:hit}
     (S+d)\cap R\neq\emptyset\qquad\text{for every } d\in\ZM .
\end{equation}
The computation takes time $\Ostar(tN)$ plus $\ell^{O(1)}$ regenerations of all rows, and
space $\Ostar(N)$ in addition to one row.
\end{lemma}

The rows with property~\eqref{T:eq:hit} are called \emph{served}, and so are their centres.
Note that~\eqref{T:eq:hit} is invariant under translation: for every $\rho\in\ZM$ the set
$R+\rho$ also meets every translate of $S$.

\begin{proof}
For a choice of $(A,C)$ the \emph{score} of a row is the sum of the squares of its bin
occupancies, that is $N$ plus the number of ordered pairs of different words of the row with
equal hash value. Differences of sums within a row are nonzero and smaller than $W$ in
absolute value.

\emph{The multiplier.} For uniform $(A,C)$ every such pair collides with probability $1/M$
by~\eqref{T:eq:colprob} with $j=0$. We fix the bits of $A$ from the lowest to the highest so
that the conditional expectation, over the remaining bits and over $C$, of the total number
of colliding pairs of all rows never increases. By~\eqref{T:eq:colprob} this expectation is a
sum over pairs that is evaluated row by row without listing pairs. For each valuation
$\nu<\omega$, the pairs with $\nu_2(\Delta)=\nu$ are those that agree in the lowest $\nu$ bits
of their sums minus those that agree in the lowest $\nu+1$ bits; both groupings are treated
with the same $Q$. If $Q\le W$ only the numbers of pairs in the groups are needed. If $Q>W$,
the residues $a'\,w(y)\bmod Q$ of a group are sorted, and for each of them the sum of
$W-\abs{\cdot}_Q$ over the residues within cyclic distance $W$ is obtained from prefix sums of
counts and of residues over the two adjacent windows of length $W$, using copies of the sorted
list shifted by $\pm Q$. Equal residues are counted once, and the pairs of a word with itself
cancel in the subtraction.

\emph{The offset.} With $A$ fixed, the expected total score over uniform $C$ is at most
$t(N+N(N-1)/M)\le2tN$. We fix $C$ by bisection of $[0,W)$. For each row, a word changes its
bin at most once while $C$ runs through an interval, so the score of the row is a step
function of $C$ whose steps are found by sorting these events. Its integrals over the two
halves of the current interval are accumulated over all rows, and the half with the smaller
mean is kept. After $\omega$ steps $C$ is fixed and the total score is at most $2tN$.

\emph{Served rows.} A row is served if its score is at most $4N$. At least $t/2$ rows are
served, and by the Cauchy--Schwarz inequality a served row occupies at least $N^2/(4N)=N/4$
bins, which is at least $M/8$ since $M<2N$ for $N\ge2$ (and $M=2$ for $N=1$).

\emph{The set $R$.} For every served row with occupied set $S$ and every $d\in\ZM$ we
\emph{request} an element of $S+d$. There are at most $tM$ requests, and each can be
satisfied by at least $M/8$ residues, so some residue satisfies at least one eighth of the
pending requests. Choosing such a residue greedily leaves at most $tM(7/8)^i$ requests after
$i$ steps, hence $O(\log(tM+1))=O(n)$ steps suffice. To find the best residue, each row is
regenerated; its pending shifts are the $d$ outside $R-S$ for the current $R$, and the row
adds the cyclic convolution of the indicator of its pending shifts with $1_S$ to a common gain
array. A cyclic convolution of length $M$ is computed in time $\Ostar(M)$ by packing the
coefficients into one integer and using fast multiplication~\cite{HvdH21}.

All passes regenerate the rows, keep one row at a time and use arrays of length $M\le2N$.
\end{proof}

\section{The join of two layers}\label{T:sec:join}

\subsection{The top level}

The algorithm considers every pair consisting of a layer $\Lambda_1$ of the first pool and a
layer $\Lambda_2$ of the second pool.

\begin{itemize}
\item If both layers are final, the pair is decided directly (\cref{T:lem:final}).
\item Otherwise the layer with the larger snapshot is called \emph{active} and the other one
\emph{opposite}; a final layer is always opposite. Let $F$ be the snapshot of the active
layer, $U=\abs F$, and let $V$ be the size of the opposite layer; then $V\le U$, because a
layer is contained in its snapshot and a final layer is smaller than every snapshot. The
batches of $F$ are recomputed one after the other, and each batch is joined with the opposite
layer as described below.
\end{itemize}
The algorithm accepts if some pair of final layers or some batch reports a solution.

\begin{lemma}[Two final layers]\label{T:lem:final}
For two final layers the existence of a solution with restrictions in these layers is decided
in time $\Ostar(2^{\,n/2-0.02m})$ and space $\Ostar(2^{0.98m}+2^{(n-2m)/2})$.
\end{lemma}
\begin{proof}
Divide the private items into two halves. One side consists of the sums of a word of
$\Lambda_1$ and a mask of the first half, the other of the target minus the sums of a word
of $\Lambda_2$ and a mask of the second half; each side has fewer than
$2^{0.98m+(n-2m)/2+1}$ elements. Each side is produced as a sorted stream from the sorted list
of the sums of its private half, with one heap cursor per word of the layer, and the two
streams are merged.
\end{proof}

\subsection{Records}

Fix an active layer with snapshot $F$ in a group $I$, an opposite layer $\Lambda'$ in the other
group, and one batch of $F$ with its layout, translation $r$, set $Y$, hash parameters,
set $R$ and served centres. Words of $I$ are written $x,y$ and words of the other group $\tx$.

A \emph{change} is a vector $e\in\{-1,0,1\}^m$ with exactly $ak$ entries $-1$ and $zk$ entries
$+1$ in every block of the layout. The number of changes is
\[
    \Dch=\Bigl[\binom k{sk}\binom{sk}{ak}\Bigr]^{b},\qquad\text{and we put}\qquad
    \wsg(e)=\sum_i(1-2r_i)\,w_i\,e_i .
\]
A word $y$ and a change $e$ are \emph{compatible} if $\hy+e\in\cube^m$, that is, if $\hy$ is
one wherever $e$ is $-1$ and zero wherever $e$ is $+1$.

\begin{lemma}\label{T:lem:undo}
If $y$ and $e$ are compatible and $x$ is the word with $\hx=\hy+e$, then
$w(x)=w(y)+\wsg(e)$.
\end{lemma}
\begin{proof}
If $r_i=0$ then $x_i-y_i=e_i$, and if $r_i=1$ then $x_i-y_i=(1-\hx_i)-(1-\hy_i)=-e_i$.
\end{proof}

\begin{definition}[Records]\label{T:def:records}
Let $\rho\in\ZM$ be a \emph{rotation}.
\begin{itemize}
\item A \emph{left record} is a pair $(y,u)$ of a word $y\in Y$ and a left-private mask $u$
with
\[
     \Ph(w(y))+\Pz(w(u))\;\in\;R+\rho .
\]
Its \emph{key} is $w(y)+w(u)$.
\item A \emph{right record} is a triple $(\tx,e,v)$ of a word $\tx\in\Lambda'$, a change $e$
and a right-private mask $v$ with
\[
     \Ph\bigl(T-w(\tx)\bigr)+\Pz\bigl(-\wsg(e)-w(v)\bigr)\;\in\;R+\rho+\{-1,0,1\} .
\]
Its key is $T-w(\tx)-\wsg(e)-w(v)$.
\item A left record $(y,u)$ and a right record $(\tx,e,v)$ \emph{match} if their keys are
equal and $y$ and $e$ are compatible.
\end{itemize}
\end{definition}

\begin{proposition}[Correctness of a batch]\label{T:prop:batch}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If a left record $(y,u)$ and a right record $(\tx,e,v)$ match, then $(x,\tx,u,v)$ with
$\hx=\hy+e$ is a solution of the instance.
\item Let $(x,\tx,u,v)$ be a solution such that $x$ is a served centre of the batch and
$\tx\in\Lambda'$. Then for every rotation $\rho$ there is a matching pair of records.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By \cref{T:lem:undo} and the equality of keys,
$w(x)+w(u)=w(y)+\wsg(e)+w(u)=T-w(\tx)-w(v)$.

(b) Let $S$ be the set of hash values of the row of $x$ and $d=\Pz(w(u))-\rho$.
By~\eqref{T:eq:hit} the row contains a word $y$ with $\Ph(w(y))+d\in R$, so $(y,u)$ is a left
record. Since $y$ is a candidate of $x$, the vector $e=\hx-\hy$ is a change, and $y$ and $e$
are compatible. By \cref{T:lem:undo} the keys of $(y,u)$ and $(\tx,e,v)$ are equal; call their
common value $\kappa$. By \cref{T:lem:carry} both $\Ph(w(y))+\Pz(w(u))$ and
$\Ph(T-w(\tx))+\Pz(-\wsg(e)-w(v))$ lie in $\{\Ph(\kappa),\Ph(\kappa)-1\}$, so they differ by at
most one, and $(\tx,e,v)$ is a right record.
\end{proof}

\begin{corollary}\label{T:cor:toplevel}
The instance has a solution if and only if some pair of final layers has a solution or, for
some pair of layers and some batch of the active layer, there is a matching pair of records.
\end{corollary}
\begin{proof}
A matching pair gives a solution by \cref{T:prop:batch}(a). Conversely, take a solution whose
restrictions lie in the pools (\cref{T:sec:param}) and consider the pair of layers containing
them. If the pair is not final, the restriction to the active group lies in the removal layer
of the active snapshot and is a served centre of one of its batches;
\cref{T:prop:batch}(b) applies to this batch.
\end{proof}

It is immaterial whether the word $x$ recovered from a matching pair lies in the current
layer, or in the pool at all.

\subsection{Rotation and list lengths}

Let $n_{\mathrm L}=\floor{\piL n}$ and $n_{\mathrm R}$ be the numbers of left-private and
right-private items.

\begin{lemma}[Rotation]\label{T:lem:rotation}
There is a rotation $\rho$ for which the numbers of left and right records satisfy
\begin{equation}\label{T:eq:lists}
   \#\text{left}\;\le\;\frac{4\abs R}{M}\,\abs Y\,2^{n_{\mathrm L}},\qquad
   \#\text{right}\;\le\;\frac{4\abs R}{M}\,V\,\Dch\,2^{n_{\mathrm R}} .
\end{equation}
It is found from four histograms over $\ZM$, of the values $\Ph(w(y))$, $\Pz(w(u))$,
$\Ph(T-w(\tx))$ and $\Pz(-\wsg(e)-w(v))$, by cyclic convolutions; the last histogram is built
by enumerating all pairs $(e,v)$ once without storing them.
\end{lemma}
\begin{proof}
The convolution of the first two histograms counts the pairs $(y,u)$ by the value of
$\Ph(w(y))+\Pz(w(u))$, and similarly for the right side. For a uniformly random rotation a
pair $(y,u)$ is a left record with probability $\abs R/M$ and a triple $(\tx,e,v)$ is a right
record with probability at most $3\abs R/M$. Hence for some $\rho$ the fraction of pairs that
are left records plus the fraction of triples that are right records is at most
$4\abs R/M$. The two fractions are obtained for all $\rho$ by correlating the convolved
histograms with the indicators of $R$ and of $R+\{-1,0,1\}$.
\end{proof}

\begin{lemma}[List lengths]\label{T:lem:lengths}
Summed over all batches of one snapshot, and for the rotations of \cref{T:lem:rotation}, the
numbers of left and right records are at most
\[
   2^{\,n(\piL+\beta(1+\cL_0-H(s)))+o(n)}\qquad\text{and}\qquad
   2^{\,n(\piR+\beta(1+s+\cR_0))+o(n)} ,
\]
respectively, where the terms $o(n)$ are $O(\sqrt n\log n)$.
\end{lemma}
\begin{proof}
Since $M\ge N_i$ and $V\le U=\eta2^m$, \eqref{T:eq:lists} and~\eqref{T:eq:batchsum} bound the two
sums by $\abs R\,J\,\ell^{O(1)}$ times
\[
    2^{n_{\mathrm L}}\,2^m\,\frac{\mul}{\mup D_1}\qquad\text{and}\qquad
    2^{n_{\mathrm R}}\,2^m\,\frac{\Dch}{\mup D_1}.
\]
By~\eqref{T:eq:theta}, $\mup D_1=\theta D_0$. Applying~\eqref{T:eq:binom} to each block,
\[
    \frac{\mul}{\theta D_0}=2^{\,m(H(\lambda)-H(s)-h(s,a)-h(f,\lambda-a))+O(b\log k)},
    \qquad
    \frac{\Dch}{\theta D_0}=2^{\,m(1-h(f,\lambda-a))+O(b\log k)} ,
\]
and by~\eqref{T:eq:L0R0} the two exponents are $m(\cL_0-H(s))$ and $m(s+\cR_0)$. Finally
$m\le\beta n$, $n_{\mathrm L}\le\piL n$, $n_{\mathrm R}=\piR n+O(\sqrt n)$ and
$J=2^{O(\sqrt n\log n)}$.
\end{proof}

What remains is to decide, for one batch, whether a matching pair exists. Comparing all pairs
of records with equal keys is not affordable, since the number of such pairs is not bounded
by the list lengths. \Cref{T:sec:blocks,T:sec:tree,T:sec:dfs} compute the \emph{number} of matching
pairs instead, without comparing pairs.

\section{Compatibility on one block as a signed sum of labels}\label{T:sec:blocks}

Compatibility of a word and a change is a conjunction over the $b$ blocks. In this section we
treat one block of $k$ positions. A \emph{word} is a vector $y\in\cube^k$ of weight
$\lambda k$. A \emph{query} is a pair $(O,Z)$ of disjoint sets of positions with $\abs O=ak$
and $\abs Z=zk$; for a change $e$ these are the positions where $e$ is $-1$ and $+1$. The
word \emph{satisfies} the query if it is one on $O$ and zero on $Z$. For a set $S$ of
positions we write $y_S=\prod_{i\in S}y_i$, so that the indicator of satisfaction is
$y_O\prod_{j\in Z}(1-y_j)$.

\subsection{A family of expansions}

\begin{lemma}[Triangular expansion]\label{T:lem:triangular}
For every $I\subseteq Z$ let $D_I\subseteq Z\setminus I$ be an arbitrary set, and define
integers $\gamma_I$ by recursion on $\abs I$:
\begin{equation}\label{T:eq:gamma}
   \gamma_I\;=\;(-1)^{\abs I}\;-\!\!\sum_{\substack{I'\subsetneq I\\ I\setminus I'\subseteq D_{I'}}}
       \!\!(-1)^{\abs I-\abs{I'}}\,\gamma_{I'} .
\end{equation}
Then for every $y\in\cube^k$,
\begin{equation}\label{T:eq:expansion}
    y_O\prod_{j\in Z}(1-y_j)\;=\;\sum_{I\subseteq Z}\gamma_I\;y_{O\cup I}\prod_{j\in D_I}(1-y_j),
\end{equation}
and $\abs{\gamma_I}\le(1+2^k)^{k+1}$.
\end{lemma}
\begin{proof}
Expanding the products, the right-hand side of~\eqref{T:eq:expansion} is a combination of the
monomials $y_{O\cup V}$, $V\subseteq Z$, in which $y_{O\cup V}$ has the coefficient
$\sum(-1)^{\abs V-\abs I}\gamma_I$ over all $I\subseteq V$ with $V\setminus I\subseteq D_I$. On
the left-hand side its coefficient is $(-1)^{\abs V}$. The term $I=V$ always occurs, so the
two coefficients agree exactly when~\eqref{T:eq:gamma} holds for $V$. The bound follows by
induction from $\abs{\gamma_I}\le1+2^{\abs I}\max_{I'\subsetneq I}\abs{\gamma_{I'}}$.
\end{proof}

The two extreme choices are instructive. If $D_I=Z\setminus I$ for all $I$, then
$\gamma_\emptyset=1$ and all other coefficients vanish, and~\eqref{T:eq:expansion} is the
definition. If $D_I=\emptyset$ for all $I$, then $\gamma_I=(-1)^{\abs I}$ and
\eqref{T:eq:expansion} is inclusion--exclusion. In the first case a term tests all of $Z$, in
the second it tests nothing outside $O\cup I$ but there are $2^{zk}$ terms. Intermediate
choices of $D_I$ interpolate between the two, and this is the trade-off that the rules below
exploit.

\subsection{Rules, restriction sets and labels}

A \emph{triangular rule} is given by two rational parameters $g,c\in[0,1]$ with
$s+c\le0.45$. For $\phi\in\{0,\frac1k,\dots,z\}$ put
\[
   \bar\varepsilon_\phi=\floor{g(z-\phi)k},\qquad \bar c=\floor{ck},\qquad
   q_\phi=(a+\phi)k+\bar\varepsilon_\phi+\bar c .
\]
Let $X$ and $Z'$ be disjoint sets of positions with $\abs X=(a+\phi)k$ and
$\abs{Z'}=(z-\phi)k$. A set $P$ of $q_\phi$ positions is \emph{suitable} for $(X,Z')$ if
\[
    X\subseteq P,\qquad \abs{P\cap Z'}=\bar\varepsilon_\phi,\qquad
    \abs{P\setminus(X\cup Z')}=\bar c .
\]

\begin{lemma}[Covers]\label{T:lem:covers}
For every $\phi$ there is a family $\cP_\phi$ of sets of $q_\phi$ positions that contains a
suitable set for every pair $(X,Z')$ as above, with
\[
     \abs{\cP_\phi}\;\le\;1+k\ln3\cdot
     \binom k{q_\phi}\Big/\binom{(z-\phi)k}{\bar\varepsilon_\phi}\binom{fk}{\bar c} .
\]
All families of a rule can be constructed in time $2^{O(k)}$.
\end{lemma}
\begin{proof}
A uniformly random set of $q_\phi$ positions is suitable for a fixed pair with probability
$\binom{(z-\phi)k}{\bar\varepsilon_\phi}\binom{fk}{\bar c}/\binom k{q_\phi}$, because
$k-\abs X-\abs{Z'}=fk$. There are at most $3^k$ pairs. Choosing greedily a set that is
suitable for the largest number of pairs not yet covered covers at least this fraction of
them in every step, so fewer than one pair is left after $\floor{k\ln3/\text{(probability)}}+1$
steps.
\end{proof}

\begin{definition}[Labels of a triangular rule]\label{T:def:labels}
Fix a rule $(g,c)$ and its families $\cP_\phi$.
\begin{itemize}
\item \emph{Queries.} Let $(O,Z)$ be a query. For $I\subseteq Z$ with $\abs I=\phi k$ let $P_I$
be the first set of $\cP_\phi$ that is suitable for $(O\cup I,\,Z\setminus I)$, let
$D_I=P_I\cap(Z\setminus I)$, and let $\gamma_I$ be defined by~\eqref{T:eq:gamma}. The $\bar c$
positions of $P_I$ outside $O\cup Z$ are called \emph{free}. For every $I$ with
$\gamma_I\ne0$ and every set $S$ of free positions the query \emph{emits} the label
$(\phi,\,P_I,\,O\cup I\cup S)$ with \emph{coefficient} $\gamma_I$.
\item \emph{Words.} A word $y$ emits, for every $\phi$ and every $P\in\cP_\phi$, the label
$(\phi,\,P,\,\supp(y)\cap P)$.
\item The \emph{colour} of a label $(\phi,P,X)$ is the pair $(\phi,\psi)$ with
$\psi k=\abs X-(a+\phi)k$. For a label emitted by a query, $\psi k=\abs S\in[0,\bar c]$; labels
with $\psi$ outside this range are discarded.
\end{itemize}
\end{definition}

\begin{lemma}[Exactness of the labels]\label{T:lem:labels}
A query emits pairwise different labels. For every word $y$ and every query $(O,Z)$, the sum
of the coefficients of the labels that are emitted by both equals $1$ if $y$ satisfies the
query and $0$ otherwise.
\end{lemma}
\begin{proof}
A label $(\phi,P,X)$ emitted by the query for $(I,S)$ determines $I=X\cap Z$ and
$S=X\setminus(O\cup Z)$, which proves the first claim. The word emits the label
$(\phi,P_I,O\cup I\cup S)$ for some set $S$ of free positions if and only if
$\supp(y)\cap P_I$ contains $O\cup I$ and is disjoint from $D_I$, since
$P_I=(O\cup I)\cup D_I\cup\{\text{free positions}\}$; and then $S$ is unique. Hence the sum in
question is $\sum_I\gamma_I\,y_{O\cup I}\prod_{j\in D_I}(1-y_j)$, and
\cref{T:lem:triangular} applies.
\end{proof}

\begin{definition}[Direct rule]\label{T:def:direct}
Let $q\in\{0.18,\,0.45\}$ and let $\mathcal Q$ be a family of sets of $qk$ positions such that
every set of $sk$ positions is contained in a member of $\mathcal Q$. A query $(O,Z)$ selects
the first $P\in\mathcal Q$ with $O\cup Z\subseteq P$ and emits the labels $(P,\,O\cup S)$ with
coefficient $1$ for all $S\subseteq P\setminus(O\cup Z)$. A word $y$ emits the labels
$(P,\,\supp(y)\cap P)$ for all $P\in\mathcal Q$. All labels have the same colour.
\end{definition}

As in \cref{T:lem:covers}, a family $\mathcal Q$ with
$\abs{\mathcal Q}\le1+k\binom k{sk}/\binom{qk}{sk}$ exists and is constructed in time
$2^{O(k)}$. The statement of \cref{T:lem:labels} holds for the direct rule as well: the word
emits $(P,O\cup S)$ for some $S\subseteq P\setminus(O\cup Z)$ if and only if it is one on $O$
and zero on $Z$.

\subsection{How many labels}

For a triangular rule $(g,c)$ and a colour $(\phi,\psi)$ define the \emph{rates}
\begin{align}
   \cL(\phi,\psi)&=\cL_0+h(\lambda,\,a+\phi+\psi)+h\bigl(1-\lambda,\;g(z-\phi)+c-\psi\bigr)
                   -h(f,c)-(z-\phi)H(g),\label{T:eq:Lrate}\\
   \cR(\phi,\psi)&=\cR_0+h(z,\phi)+h(c,\psi),\label{T:eq:Rrate}
\end{align}
and for the direct rule with parameter $q$ and its single colour
\begin{equation}\label{T:eq:directrate}
   \cL=\cL_0+H(s)-h(q,s),\qquad \cR=\cR_0+q-s .
\end{equation}
The constants $\cL_0,\cR_0$ are included so that the rates can be added directly to the
exponents of \cref{T:lem:lengths}.

\begin{lemma}[Label counts]\label{T:lem:counts}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A query emits at most $2^{k(\cR-\cR_0)}$ labels of each colour, for either kind of
rule.
\item Under a triangular rule, let $y$ be a word and let the positions of the block be
permuted by a uniformly random permutation before the labels are formed. The expected number
of labels of colour $(\phi,\psi)$ emitted by $y$ is at most
$k^{O(1)}\,2^{k(\cL(\phi,\psi)-\cL_0)}$.
\item Under a direct rule a word emits at most $k^{O(1)}\,2^{k(\cL-\cL_0)}$ labels.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For a triangular rule the labels of colour $(\phi,\psi)$ correspond to the choices of
$I$ and $S$, of which there are at most $\binom{zk}{\phi k}\binom{\bar c}{\psi k}\le
2^{k(h(z,\phi)+h(c,\psi))}$ by~\eqref{T:eq:binom}. For a direct rule there are $2^{(q-s)k}$
labels.

(b) For a fixed $P\in\cP_\phi$ the permuted support meets $P$ in exactly $(a+\phi+\psi)k$
positions with the hypergeometric probability
\[
    \binom{\lambda k}{(a+\phi+\psi)k}\binom{(1-\lambda)k}{\bar\varepsilon_\phi+\bar c-\psi k}
    \Big/\binom k{q_\phi}.
\]
Multiplying by the bound of \cref{T:lem:covers}, the factor $\binom k{q_\phi}$ cancels and the
expectation is at most
\[
   (1+k\ln3)\;\binom{\lambda k}{(a+\phi+\psi)k}\binom{(1-\lambda)k}{\bar\varepsilon_\phi+\bar c-\psi k}
   \Big/\binom{(z-\phi)k}{\bar\varepsilon_\phi}\binom{fk}{\bar c} .
\]
By~\eqref{T:eq:binom} each binomial coefficient is, up to a factor $k+1$, a power of two with an
exponent of the form $k\,h(\cdot,\cdot)$. Replacing $\bar\varepsilon_\phi/k$ and
$\bar c/k$ by $g(z-\phi)$ and $c$ moves the second arguments by less than $2/k$, which
changes each exponent by $O(\log k)$ since $\abs{h(u,v)-h(u,v')}=O(\delta\log(1/\delta))$ for
$\abs{v-v'}\le\delta$. Hence the expectation is at most
$k^{O(1)}2^{k(\cL(\phi,\psi)-\cL_0)}$.

(c) The word emits one label per member of $\mathcal Q$, and
$\binom k{sk}/\binom{qk}{sk}\le k^{O(1)}2^{k(H(s)-h(q,s))}$.
\end{proof}

\section{The label tree and the choice of rules}\label{T:sec:tree}

We return to one batch and its records (\cref{T:def:records}). Left records with the same word
$y$ emit the same labels, so we group them.

\begin{definition}[References]\label{T:def:refs}
The left-private sums are stored in \emph{bins} according to $\Pz(w(u))$. A \emph{left
reference} is a pair $(y,B)$ of a word $y\in Y$ and a nonempty bin $B$ whose index lies in
$R+\rho-\Ph(w(y))$; it stands for the left records $(y,u)$ with $u\in B$, and its
\emph{weight} is $\abs B\ge1$. A word has at most $\abs R$ references, and the total weight
of all references is the number $X$ of left records.
\end{definition}

In block $j$ of the layout, an oriented word $\hy$ restricts to a word $y^{(j)}$ in the sense
of \cref{T:sec:blocks}, and a change $e$ restricts to a query $(O_j,Z_j)$. The word $y$ and the
change $e$ are compatible if and only if $y^{(j)}$ satisfies $(O_j,Z_j)$ for every $j$.

\subsection{The tree}

A \emph{node} of depth $i$ is a sequence $\nu=(\ell_1,\dots,\ell_i)$ of labels; the root is the
empty sequence and the \emph{leaves} are the nodes of depth $b$. Every node $\nu$ of depth
$i<b$ carries a rule and a permutation $\pi_\nu$ of the positions of block $i+1$. Words and
queries of block $i+1$ emit labels at $\nu$ according to this rule, after their positions
have been permuted by $\pi_\nu$. The rule depends only on the colours of
$\ell_1,\dots,\ell_i$ and is specified in \cref{T:sec:rules}; the permutation is specified in
\cref{T:sec:perm}.

For a node $\nu=(\ell_1,\dots,\ell_i)$ let $\mathrm{Left}(\nu)$ be the set of left references
$(y,B)$ such that $y^{(j)}$ emits $\ell_j$ at the node $(\ell_1,\dots,\ell_{j-1})$ for all
$j\le i$. For a change $e$ let $\gamma_\nu(e)$ be the product over $j\le i$ of the coefficients
with which $(O_j,Z_j)$ emits $\ell_j$ at $(\ell_1,\dots,\ell_{j-1})$, and $\gamma_\nu(e)=0$ if
one of these labels is not emitted.

\begin{lemma}[Tree identity]\label{T:lem:tree}
For every word $y\in Y$, every change $e$ and every assignment of rules and permutations to
the nodes,
\[
   \sum_{\nu\ \mathrm{leaf}}\bigl[\,y \text{ emits all labels of } \nu\,\bigr]\;\gamma_\nu(e)
   \;=\;\bigl[\,y \text{ and } e \text{ are compatible}\,\bigr].
\]
\end{lemma}
\begin{proof}
Satisfaction of a query is not affected by a permutation of the positions that is applied to
the word and the query alike. By \cref{T:lem:labels}, for a node $\nu$ of depth $i<b$ at which
$y$ emits all labels, the sum of $\gamma_{\nu'}(e)$ over the children $\nu'$ of $\nu$ at which
$y$ emits all labels equals $\gamma_\nu(e)$ if $y^{(i+1)}$ satisfies $(O_{i+1},Z_{i+1})$ and
$0$ otherwise. This holds whatever rule and permutation the node carries. The claim follows by
induction on the depth.
\end{proof}

For a leaf $\nu$ and an integer $\kappa$ let $L_\nu(\kappa)$ be the number of left records
with key $\kappa$ whose reference lies in $\mathrm{Left}(\nu)$, and let $R_\nu(\kappa)$ be the
sum of $\gamma_\nu(e)$ over the right records $(\tx,e,v)$ with key $\kappa$. By
\cref{T:lem:tree},
\begin{equation}\label{T:eq:count}
    \#\{\text{matching pairs of records}\}\;=\;\sum_{\nu\ \mathrm{leaf}}\ \sum_{\kappa}
    L_\nu(\kappa)\,R_\nu(\kappa).
\end{equation}
The individual terms can be negative; only the total is a count.

\subsection{Rules from colours}\label{T:sec:rules}

The rules are taken from a fixed list of eighteen: the two direct rules and sixteen
triangular rules. The list is indexed by a parameter $\tau\in[0,1]$ through
\cref{T:tab:cert} of \cref{T:sec:cert}, and it has the following property, proved there.

\begin{proposition}[Certificate]\label{T:prop:cert}
For every $\tau\in[0,1]$ the rule assigned to $\tau$ satisfies, for each of its colours,
\begin{equation}\label{T:eq:cert}
    \tau\,(\cL-\cL^{\ast})+(1-\tau)\,(\cR-\cR^{\ast})\;<\;-10^{-7}.
\end{equation}
\end{proposition}

The rule of a node is determined as follows. Let $c_1,\dots,c_i$ be the colours of its labels
and let $v_j\in\mathbb Q^2$ be a vector that exceeds
$(\cL(c_j)-\cL^{\ast},\ \cR(c_j)-\cR^{\ast})$, with the rates of the rule that was used for
block $j$, by at most $10^{-9}$ in each coordinate. Put $\Sigma=v_1+\dots+v_i$ and let
$\Sigma_+$ be its coordinatewise positive part. The node uses the rule assigned to
\[
    \tau\;=\;\frac{(\Sigma_+)_1}{(\Sigma_+)_1+(\Sigma_+)_2}\qquad
    (\tau=\tfrac12\ \text{if}\ \Sigma_+=0).
\]

\begin{lemma}[Bounded excess]\label{T:lem:excess}
For every node, with colours $c_1,\dots,c_i$ as above,
\[
    \sum_{j\le i}\bigl(\cL(c_j)-\cL^{\ast}\bigr)\;\le\;3\sqrt i\qquad\text{and}\qquad
    \sum_{j\le i}\bigl(\cR(c_j)-\cR^{\ast}\bigr)\;\le\;3\sqrt i .
\]
\end{lemma}
\begin{proof}
Let $\Sigma$ be the sum for the first $i$ blocks and $v=v_{i+1}$. Coordinatewise
$(\Sigma+v)_+\le\abs{\Sigma_++v}$, hence
\[
   \norm{(\Sigma+v)_+}^2\;\le\;\norm{\Sigma_+}^2+2\,\Sigma_+\!\cdot v+\norm v^2 .
\]
The vector $\Sigma_+$ is a nonnegative multiple of $(\tau,1-\tau)$, so
$\Sigma_+\!\cdot v\le0$ by~\eqref{T:eq:cert}, the margin $10^{-7}$ covering the error
$10^{-9}$ of the estimates. Every coordinate of $v$ is at most $2$ in absolute value, so
$\norm v^2\le8$ and $\norm{\Sigma_+}\le\sqrt{8i}<3\sqrt i$ by induction. Each of the two sums in the statement is at most
the corresponding coordinate of $\Sigma_+$.
\end{proof}

This is the approachability argument of Blackwell~\cite{Bla56} in its simplest form: \eqref{T:eq:cert} says
that for every direction $(\tau,1-\tau)$ in the positive quadrant some rule moves the excess
into the opposite half-plane whatever colour occurs, and steering by the current excess keeps
it within distance $O(\sqrt i)$ of the negative quadrant.

\subsection{Permutations and loads}\label{T:sec:perm}

The \emph{weight} of a node is the total weight of the references in $\mathrm{Left}(\nu)$.
Only nodes of positive weight are ever visited.

\begin{lemma}[Permutation]\label{T:lem:perm}
Let $\nu$ be a node of depth less than $b$ with a triangular rule. There is a permutation
$\pi_\nu$ such that, for every colour $c$, the total weight of the children of $\nu$ whose last
label has colour $c$ is at most $k^{O(1)}2^{k(\cL(c)-\cL_0)}$ times the weight of $\nu$. It is
found by trying all $k!$ permutations. For a direct rule the same bound holds for every
permutation.
\end{lemma}
\begin{proof}
The total weight in question is the sum, over the references of $\nu$, of the weight times
the number of labels of colour $c$ emitted by the word. For a uniformly random permutation
its expectation is bounded by \cref{T:lem:counts}(b). There are at most $(k+1)^2$ colours, so by
Markov's inequality and a union bound some permutation exceeds $2(k+1)^2$ times the
expectation for no colour. The direct case is \cref{T:lem:counts}(c).
\end{proof}

\begin{lemma}[Loads]\label{T:lem:loads}
With rules and permutations chosen as above, for every depth $i\le b$:
\begin{enumerate}[label=(\alph*)]
\item the total weight of the nodes of depth $i$ is at most
$X\cdot2^{\,ik(\cL^{\ast}-\cL_0)+O(k\sqrt b+b\log k)}$;
\item for every change $e$, the number of nodes $\nu$ of depth $i$ with
$\gamma_\nu(e)\ne0$ is at most\\ $2^{\,ik(\cR^{\ast}-\cR_0)+O(k\sqrt b+b\log k)}$.
\end{enumerate}
Since $k\sqrt b+b\log k=O(n^{3/4})$, and $\cL^{\ast}>\cL_0$, $\cR^{\ast}>\cR_0$, both bounds
are at most $X\cdot2^{m(\cL^{\ast}-\cL_0)+o(n)}$ and $2^{m(\cR^{\ast}-\cR_0)+o(n)}$ for all
depths.
\end{lemma}
\begin{proof}
Group the nodes of depth $i$ by their sequence of colours $(c_1,\dots,c_i)$; there are at most
$(k+1)^{2i}=2^{O(b\log k)}$ sequences. For a fixed sequence, \cref{T:lem:perm} applied along the
path shows that the total weight of its nodes is at most
$X\prod_{j\le i}k^{O(1)}2^{k(\cL(c_j)-\cL_0)}$, and \cref{T:lem:counts}(a) shows that the
number of its nodes with $\gamma_\nu(e)\ne0$ is at most $\prod_{j\le i}2^{k(\cR(c_j)-\cR_0)}$;
the latter count does not depend on the permutations. By \cref{T:lem:excess},
\[
   \sum_{j\le i}\bigl(\cL(c_j)-\cL_0\bigr)\;\le\;i\,(\cL^{\ast}-\cL_0)+3\sqrt b ,
\]
and likewise for $\cR$.
\end{proof}

\section{Depth-first evaluation in small space}\label{T:sec:dfs}

The sum~\eqref{T:eq:count} could be evaluated by pushing both lists of records down the tree.
The right list, however, is built from $\Dch\,2^{n_{\mathrm R}}$ pairs $(e,v)$, which is more
than the space bound allows. We therefore let the left side drive the traversal and
reconstruct the right side only at the leaves.

\subsection{Stored data}

For one batch and one opposite layer the following is kept in memory.
\begin{itemize}
\item The left-private sums $w(u)$, sorted within the bins of $\Pz$; these are
$2^{n_{\mathrm L}}$ numbers.
\item The numbers $T-w(\tx)$ for $\tx$ in the opposite layer, sorted within the bins of $\Ph$;
these are $V\le2^m$ numbers.
\item The left references (\cref{T:def:refs}); there are at most $\abs Y\abs R$ of them.
\end{itemize}
The pairs $(e,v)$ are never stored as a whole. The histogram needed for the rotation
(\cref{T:lem:rotation}) is accumulated while they are enumerated once.

\subsection{The traversal}

The tree of \cref{T:sec:tree} is traversed depth first, visiting only nodes of positive
weight.

\paragraph{At an inner node $\nu$ of depth $i$.}
The rule is computed from the colours on the path (\cref{T:sec:rules}) and the permutation
from $\mathrm{Left}(\nu)$ (\cref{T:lem:perm}); neither requires any information about the right
side. The references of $\mathrm{Left}(\nu)$ are distributed to the children according to the
labels that their words emit in block $i+1$. For each child label $\ell$ we build its
\emph{inverse table}: the list of all queries $(O,Z)$ of block $i+1$, in the original
coordinates, that emit $\ell$ at $\nu$ with a nonzero coefficient, together with these
coefficients. The table is obtained by running through all at most $3^k$ queries. A child with
an empty table is skipped.

\paragraph{At a leaf $\nu=(\ell_1,\dots,\ell_b)$.}
The path holds one inverse table per block.
\begin{enumerate}
\item \emph{Right stream.} For every element of the Cartesian product of the $b$ tables,
assemble the change $e$ and the product $\gamma_\nu(e)$ of the coefficients. For every
right-private mask $v$ compute $\sigma=-\wsg(e)-w(v)$ and, for each residue in
$R+\rho+\{-1,0,1\}-\Pz(\sigma)$ whose bin of opposite values is nonempty, open a cursor on
this bin. A heap over all cursors yields the keys $T-w(\tx)+\sigma$ of the right records in
increasing order, each with the signed weight $\gamma_\nu(e)$.
\item \emph{Left stream.} For every reference $(y,B)\in\mathrm{Left}(\nu)$ open a cursor on
$B$. A heap yields the keys $w(y)+w(u)$ in increasing order.
\item \emph{Merge.} For every key $\kappa$ that occurs in both streams, multiply the number
$L_\nu(\kappa)$ of its occurrences in the left stream by the sum $R_\nu(\kappa)$ of the signed
weights in the right stream, and add the product to a global counter.
\end{enumerate}
The batch reports a solution if the counter is positive after the whole tree has been
traversed.

\begin{lemma}[Exactness]\label{T:lem:exact}
At the end of the traversal the counter equals the number of matching pairs of records.
\end{lemma}
\begin{proof}
By construction of the inverse tables, the changes assembled at a leaf $\nu$ are exactly the
changes with $\gamma_\nu(e)\ne0$, and the cursors opened for $(e,v)$ run through exactly the
right records $(\tx,e,v)$, by the definition of the hash test; so the right stream realizes
$R_\nu$. The left stream realizes $L_\nu$. Nodes that are not visited have empty
$\mathrm{Left}$ or an empty table and contribute nothing. The claim is~\eqref{T:eq:count}.
\end{proof}

All integers that occur have polynomially many bits: by \cref{T:lem:triangular} the
coefficients $\gamma_\nu(e)$ are bounded by $(1+2^k)^{(k+1)b}$ in absolute value.

\subsection{Space and time}

\begin{lemma}[Leaf size]\label{T:lem:leaf}
The number of pairs $(e,v)$ assembled at one leaf is at most
\[
    2^{\,n\,(\piR+\beta\,[\,h(0.45,a)+h(1-a,z)\,])+o(n)}\;\le\;2^{0.305699\,n}.
\]
\end{lemma}
\begin{proof}
Let $(O,Z)$ be a query in the inverse table of a label. The label names a set $P$ of
positions, of size at most $0.45k$ for every rule: for a triangular rule
$q_\phi\le(a+z+c)k=(s+c)k$, and the direct rules use $0.18k$ and $0.45k$. In either case
$O\subseteq P$ after the permutation. So there are at most $\binom{0.45k}{ak}$ possibilities
for $O$ and at most $\binom{(1-a)k}{zk}$ for $Z$. Taking the product over the blocks and
multiplying by the $2^{n_{\mathrm R}}$ masks $v$ gives the first bound, and
$\piR+\beta\,[h(0.45,a)+h(1-a,z)]=0.3056981\ldots$
\end{proof}

\begin{lemma}[Cost of a batch]\label{T:lem:batchcost}
Let $X$ and $X'$ be the numbers of left and right records of a batch. Its traversal takes
time
\[
    2^{o(n)}\Bigl(X\,2^{m(\cL^{\ast}-\cL_0)}+X'\,2^{m(\cR^{\ast}-\cR_0)}
                 +\Dch\,2^{n_{\mathrm R}}\,2^{m(\cR^{\ast}-\cR_0)}\Bigr)
\]
and space $2^{o(n)}\bigl(2^m+2^{n_{\mathrm L}}+2^{0.305699n}\bigr)$, where the terms $o(n)$
are $O(n^{3/4})$.
\end{lemma}
\begin{proof}
\emph{Left side.} A visited node has weight at least one, so the number of visited nodes and
the total number of references in them are at most the total weight of all nodes, which is
$b\,X\,2^{m(\cL^{\ast}-\cL_0)+o(n)}$ by \cref{T:lem:loads}(a). At an inner node the search for
the permutation, the emission of labels and the inverse tables of the children cost
$2^{O(k\log k)}$ per reference. At a leaf the left stream has as many elements as the weight
of the leaf.

\emph{Right side.} A change $e$ is assembled at a leaf only if $\gamma_\nu(e)\ne0$, which
happens at no more than $2^{m(\cR^{\ast}-\cR_0)+o(n)}$ leaves by \cref{T:lem:loads}(b). Summing
over all changes and all masks $v$ bounds the number of assembled pairs $(e,v)$; each costs
$O(\abs R)$ bin lookups, whether or not the bins are empty. By the same lemma a right record
appears in the right streams of at most $2^{m(\cR^{\ast}-\cR_0)+o(n)}$ leaves. Heap
operations add a polynomial factor.

\emph{Space.} Besides the stored data, the path from the root to the current node holds, for
each of its at most $b$ nodes, the references of the node and of its pending children and one
inverse table per child, which is $b\,2^{O(k\log k)}$ times the number of references
$\abs Y\abs R\le2^m\ell^{O(1)}$. A leaf additionally holds the cursors of its two streams:
at most $2^m\ell^{O(1)}$ on the left and $3\abs R$ per assembled pair on the right, bounded by
\cref{T:lem:leaf}.
\end{proof}

\begin{remark}[Why not tiles]
A more obvious way to respect the space bound would be to cut the array of the pairs $(e,v)$
into tiles of $2^{0.31n}$ pairs and to repeat the computation of the left side for every
tile. This multiplies the time by $2^{(c^{\ast}-0.31)n}$ with
$c^{\ast}=\piR+\beta(H(s)+h(s,a))=0.3316\ldots$ and yields only about $2^{0.5184n}$.
Reconstructing the changes from the labels avoids this factor. The comparison concerns this
particular alternative and is not a lower bound.
\end{remark}

\section{Resource bounds and proof of the main theorem}\label{T:sec:account}

We collect the costs of all parts of the algorithm. Exponents are stated relative to $n$; for
example the number of words of a group is $2^m\le2^{\beta n}$. Put
\[
   d_1=h(p,z)+h(1-p,a),\qquad
   b^{\ast}=\beta\,(1-H(p)+0.02),\qquad
   c^{\ast}=\piR+\beta\,(H(s)+h(s,a)) .
\]
By~\eqref{T:eq:binom}, $D_1\le2^{md_1}$, $\mup^{-1}\le2^{m(1-H(p))+O(b\log k)}$ and
$\Dch\,2^{n_{\mathrm R}}\le2^{c^{\ast}n+O(\sqrt n)}$.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\small
\begin{tabular}{@{}lllr@{}}
\toprule
 & Work & Exponent relative to $n$ & Value $\le$\\
\midrule
1 & Enumeration of rows, hash lemma & $\beta(1+d_1)$ & $0.496699370$\\
2 & Number of batches of a snapshot & $b^{\ast}$ & $0.008232576$\\
3 & Layouts and orientations of all batches & $\beta+b^{\ast}$ & $0.317792636$\\
4 & One enumeration of the pairs $(e,v)$ & $c^{\ast}$ & $0.331633734$\\
5 & Per-batch preparation, all batches & $b^{\ast}+\max\{\beta,\piL,c^{\ast}\}$ & $0.339866309$\\
6 & Pairs $(e,v)$ assembled at leaves & $b^{\ast}+c^{\ast}+\beta(\cR^{\ast}-\cR_0)$ & $0.380470265$\\
7 & Two final layers & $0.5-0.02\,\beta$ & $0.493808799$\\
8 & Left side of the tree & $\piL+\beta\,(1-H(s)+\cL^{\ast})$ & $0.496699736$\\
9 & Right streams at the leaves & $\piR+\beta\,(1+s+\cR^{\ast})$ & $0.496699814$\\
\bottomrule
\end{tabular}
\caption{Time bounds. Each line is to be multiplied by $2^{O(n^{3/4})}\ell^{O(1)}$, which
accounts for all pairs of layers and all repetitions.}
\label{T:tab:resources}
\end{table}

\begin{proof}[Proof of \cref{T:thm:main}]
\emph{Correctness} is \cref{T:cor:toplevel} together with \cref{T:lem:exact}: the algorithm accepts
if and only if a pair of final layers has a solution or some batch has a positive number of
matching pairs. By \cref{T:sec:param} it suffices to bound the resources of the decision
procedure.

\emph{Time.} We refer to the lines of \cref{T:tab:resources}. There are $O(n)$ layers per pool
and $O(n^2)$ pairs of layers; for every pair with an active layer the batches of its snapshot
are recomputed once.

Line~2: by \cref{T:lem:batches} a snapshot has at most $64J(m+1)/(\eta\mup)$ batches, where
$\eta\ge2^{-0.02m}$. Line~3: by \cref{T:cor:E,T:lem:orient} a batch needs time
$2^{m+O(\sqrt n\log n)}$ for its layout and translation. Line~1: by \cref{T:lem:batches}
generating all rows of a snapshot once enumerates at most $2UD_1\le2^{m(1+d_1)+1}$
candidates, and by \cref{T:lem:hash} the hash lemma regenerates them polynomially often and
otherwise costs $\Ostar(t_iN_i)\le\Ostar(t_iD_1)$ per batch.

Lines~4 and~5: for each batch the private sums and the opposite layer are sorted into bins,
and the pairs $(e,v)$ are enumerated once for the rotation (\cref{T:lem:rotation}). Line~6: by
\cref{T:lem:batchcost} the pairs assembled at leaves cost $2^{m(\cR^{\ast}-\cR_0)+o(n)}$ times
the number of all pairs $(e,v)$, per batch.

Lines~8 and~9: by \cref{T:lem:batchcost} the remaining cost of a batch with $X$ left and $X'$
right records is
\[
     2^{o(n)}\bigl(X\,2^{m(\cL^{\ast}-\cL_0)}+X'\,2^{m(\cR^{\ast}-\cR_0)}\bigr),
\]
and \cref{T:lem:lengths} bounds the sums of $X$ and of $X'$ over the batches of a snapshot. The constants $\cL_0$ and
$\cR_0$ cancel:
\[
   \piL+\beta\,(1+\cL_0-H(s))+\beta\,(\cL^{\ast}-\cL_0)=\piL+\beta\,(1-H(s)+\cL^{\ast}),
\]
and similarly for the right side. Line~7 is \cref{T:lem:final}.

The largest value in the table is $0.496699814$. Since all additional factors are
$2^{O(n^{3/4})}\ell^{O(1)}$, the running time is $\Ostar(2^{0.496700\,n})$ for all
sufficiently large $n$, and smaller instances are decided by exhaustive search.

\emph{Space.} The pools with their layer indices and the arrays for the transforms take
$\Ostar(2^m)$. The hash lemma uses arrays of length $M\le2D_1$ and one row at a time, where
$\beta d_1<0.19$. A batch stores $2^{n_{\mathrm L}}\le2^{\piL n}$ left-private sums and at
most $2^m$ opposite values; the traversal needs $2^{o(n)}(2^m+2^{n_{\mathrm L}}+2^{0.305699n})$
by \cref{T:lem:batchcost}; and two final layers need
$\Ostar(2^{0.98m}+2^{(n-2m)/2})$ by \cref{T:lem:final}, where $(1-2\beta)/2<0.191$. The largest
exponent is $\beta=0.30956006$, and $2^{\beta n+O(n^{3/4})}\ell^{O(1)}$ is
$\Ostar(2^{0.309561\,n})$.
\end{proof}

Three lines of \cref{T:tab:resources} are within $5\cdot10^{-7}$ of each other. They are balanced
by the choice of the parameters: line~1 is the price of finding neighbours, and lines~8
and~9 are the two sides of the join. The margin to $0.4967$ is $1.8\cdot10^{-7}$.

\section{The numerical certificate}\label{T:sec:cert}

\begin{table}[p]
\centering
\renewcommand{\arraystretch}{1.05}
\setlength{\tabcolsep}{5pt}
\scriptsize
\begin{tabular}{@{}rlll@{\hspace{14pt}}ll@{}}
\toprule
 & $[\tau_0,\ \tau_1]$ & $g$ & $c$ & $x$ & $y$\\
\midrule
1 & $[0.32,\ 0.405]$ & $0.0200970285556$ & $0.0126712356156$ & $0.3834579460071$ & $0.0205092025856$\\
2 & $[0.405,\ 0.4475]$ & $0.0534718920533$ & $0.0349667078455$ & $0.4145502940615$ & $0.0564926615537$\\
3 & $[0.4475,\ 0.46875]$ & $0.0776313315073$ & $0.0517357390719$ & $0.4379322642744$ & $0.0841651870441$\\
4 & $[0.46875,\ 0.479375]$ & $0.0916152888540$ & $0.0616464013156$ & $0.4521767882478$ & $0.1008551638198$\\
5 & $[0.479375,\ 0.49]$ & $0.1016466277552$ & $0.0688413961623$ & $0.4627639229938$ & $0.1131477110185$\\
6 & $[0.49,\ 0.4953125]$ & $0.1095438475422$ & $0.0745539432402$ & $0.4713293695734$ & $0.1230199232605$\\
7 & $[0.4953125,\ 0.49796875]$ & $0.1136130660720$ & $0.0775136198142$ & $0.4758251600640$ & $0.1281754747540$\\
8 & $[0.49796875,\ 0.500625]$ & $0.1163706923245$ & $0.0795254745176$ & $0.4789043779807$ & $0.1316962795526$\\
9 & $[0.500625,\ 0.501953125]$ & $0.1184624903642$ & $0.0810548442393$ & $0.4812578635498$ & $0.1343816786799$\\
10 & $[0.501953125,\ 0.50328125]$ & $0.1198682683594$ & $0.0820842236934$ & $0.4828481827187$ & $0.1361935538172$\\
11 & $[0.50328125,\ 0.5059375]$ & $0.1219938300557$ & $0.0836430574416$ & $0.4852661210242$ & $0.1389441603394$\\
12 & $[0.5059375,\ 0.51125]$ & $0.1263059109135$ & $0.0868142072728$ & $0.4902212222632$ & $0.1445653718975$\\
13 & $[0.51125,\ 0.521875]$ & $0.1351750651782$ & $0.0933730559694$ & $0.5006272397534$ & $0.1563033855008$\\
14 & $[0.521875,\ 0.5325]$ & $0.1475133412253$ & $0.1025767082506$ & $0.5155986047740$ & $0.1730388853678$\\
15 & $[0.5325,\ 0.575]$ & $0.1809846688319$ & $0.1279855795227$ & $0.5593070132663$ & $0.2209783650493$\\
16 & $[0.575,\ 0.66]$ & $0.2779993589389$ & $0.2048376069113$ & $0.7161136084280$ & $0.3850403214744$\\
\bottomrule
\end{tabular}

\vspace{10pt}
\begin{tabular}{@{}rllll@{}}
\toprule
 & $u_0$ & $v_0$ & $u_1$ & $v_1$\\
\midrule
1 & $0.6131623123202$ & $0.2013223598078$ & $0.6606653006554$ & $0.1199133570995$\\
2 & $0.6540251037183$ & $0.2047874691734$ & $0.6808596670128$ & $0.1659914327965$\\
3 & $0.6757317428879$ & $0.2081942601543$ & $0.6899432695141$ & $0.1891949632684$\\
4 & $0.6867762171071$ & $0.2101748888511$ & $0.6940816606714$ & $0.2007666768960$\\
5 & $0.6917228136667$ & $0.2146832855006$ & $0.6991617206925$ & $0.2053335553134$\\
6 & $0.6972362953101$ & $0.2157621190727$ & $0.7010057255153$ & $0.2111080058484$\\
7 & $0.6999941184877$ & $0.2163126675564$ & $0.7018913331181$ & $0.2139906752275$\\
8 & $0.7011987991082$ & $0.2174556570811$ & $0.7031043509023$ & $0.2151370016450$\\
9 & $0.7025741635722$ & $0.2177354114256$ & $0.7035300648371$ & $0.2165773175453$\\
10 & $0.7031719296668$ & $0.2183083754475$ & $0.7041299150513$ & $0.2171510991692$\\
11 & $0.7035856231603$ & $0.2197458233515$ & $0.7055078479355$ & $0.2174337084971$\\
12 & $0.7043926087576$ & $0.2226178886641$ & $0.7082620808774$ & $0.2180032815570$\\
13 & $0.7059219016220$ & $0.2283500127429$ & $0.7137609978134$ & $0.2191582465178$\\
14 & $0.7103824763261$ & $0.2329520617645$ & $0.7183550278115$ & $0.2238073705681$\\
15 & $0.7087368235612$ & $0.2577399367887$ & $0.7419739607748$ & $0.2215965072291$\\
16 & $0.7093979479774$ & $0.3016427320912$ & $0.7825329564146$ & $0.2306788402425$\\
\bottomrule
\end{tabular}
\caption{The sixteen triangular rules $(g,c)$, the intervals $[\tau_0,\tau_1]$ of $\tau$ to
which they are assigned, and the tangent points $x,y$ and $u_0,v_0,u_1,v_1$ used in the proof
of \cref{T:prop:cert}; $u_0,v_0$ belong to $\tau_0$ and $u_1,v_1$ to $\tau_1$. All entries are
exact decimal numbers. For $\tau\in[0,0.32]$ the direct rule with $q=0.18$ is used and for
$\tau\in[0.66,1]$ the direct rule with $q=0.45$; at a common endpoint either rule may be
used.}
\label{T:tab:cert}
\end{table}

This section proves \cref{T:prop:cert}. The assignment of rules to values of $\tau$ is given in
\cref{T:tab:cert}; all rules satisfy $s+c\le0.45$, as required in \cref{T:sec:blocks}.

\begin{proof}[Proof of \cref{T:prop:cert}]
\emph{Direct rules.} A direct rule has one colour, and for it the left-hand side
of~\eqref{T:eq:cert} is an affine function of $\tau$ by~\eqref{T:eq:directrate}. It therefore
suffices to evaluate it at the endpoints: at $\tau=0$ and $\tau=0.32$ for $q=0.18$, and at
$\tau=0.66$ and $\tau=1$ for $q=0.45$. The four values are approximately $-0.1006$, $-0.0065$,
$-0.0089$ and $-0.1007$.

\emph{Triangular rules.} Fix one of the sixteen rules $(g,c)$, its interval
$[\tau_0,\tau_1]$ and the numbers $x,y,u_0,v_0,u_1,v_1$ of \cref{T:tab:cert}. The colours
range over $0\le\phi\le z$, $0\le\psi\le c$. For a fixed colour the left-hand side
of~\eqref{T:eq:cert} is affine in $\tau$, so it suffices to prove the inequality at $\tau_0$
and at $\tau_1$ for all colours. Let $i\in\{0,1\}$. By~\eqref{T:eq:tangent} with
$t=x/(1+x)$ and $t=y/(1+y)$ for the two entropy terms of~\eqref{T:eq:Lrate} that depend on the
colour, and with $t=u_i$ and $t=v_i$ for the two terms of~\eqref{T:eq:Rrate},
\begin{align*}
  \cL(\phi,\psi)&\le\cL_0+\mathcal T\bigl(\lambda,\,a+\phi+\psi,\,\tfrac x{1+x}\bigr)
     +\mathcal T\bigl(1-\lambda,\,g(z-\phi)+c-\psi,\,\tfrac y{1+y}\bigr)\\
     &\qquad-h(f,c)-(z-\phi)H(g),\\
  \cR(\phi,\psi)&\le\cR_0+\mathcal T(z,\phi,u_i)+\mathcal T(c,\psi,v_i).
\end{align*}
The arguments satisfy the conditions of~\eqref{T:eq:tangent} because
$a+\phi+\psi\le s+c<\lambda$ and $0\le g(z-\phi)+c-\psi\le z+c<1-\lambda$. Both right-hand
sides are affine in $(\phi,\psi)$. Hence the resulting upper bound for the left-hand side
of~\eqref{T:eq:cert} at $\tau_i$ is affine in $(\phi,\psi)$ and attains its maximum over the
rectangle $[0,z]\times[0,c]$ at one of the four corners. This gives eight numbers per rule.
All $16\cdot8+4=132$ numbers are smaller than $-1.04111\cdot10^{-7}$; the largest one occurs
for rule~8.
\end{proof}

\paragraph{Evaluating the certificate.}
The $132$ numbers involve logarithms of rational numbers. They were evaluated in two
independent ways: by the author's verifier, which normalizes a positive rational into
$[1,2)$ and extracts binary digits of its logarithm by repeated squaring, with all bounds
rounded outwards at $240$ fractional bits; and by an independent program using interval
arithmetic with $60$ decimal digits. Both confirm the bound; the largest of the $132$ values
is $-1.0411115\ldots\cdot10^{-7}$. The tangent points were found by numerical optimization,
but nothing depends on how they were found: \eqref{T:eq:tangent} holds for every $t\in(0,1)$.

\paragraph{Rates at run time.}
The algorithm of \cref{T:sec:rules} needs, for the colours it encounters, rational upper
estimates of the rates with error at most $10^{-9}$. These are obtained from
$\ln\xi=2\sum_{i\ \mathrm{odd}}\zeta^i/i$ with $\zeta=(\xi-1)/(\xi+1)$ for $1\le\xi\le2$, where
the remainder after the terms with $i<j$ is at most $2\zeta^{j}/(j(1-\zeta^2))$, and from a
similar enclosure of $\ln2$.

\section{A first pass when illegal meetings are rare}\label{T:sec:sparse}

The label machinery of \cref{T:sec:blocks,T:sec:tree,T:sec:dfs} is needed because records with equal
keys may fail to be compatible. This section records a simpler variant that compares such
records directly and is faster whenever few incompatible pairs exist. It is not used in the
proof of \cref{T:thm:main}.

For a group $I$ and $j\ge1$ let $C_j(I,T)$ be the number of integer vectors $\xi$ with
$\sum_iw_i\xi_i=T$ whose entries are in $\{-1,0,1,2\}$ on $I$ and in $\cube$ elsewhere, with
exactly $j$ entries in $\{-1,2\}$. With the parameters $\beta'=0.307$, $s'=0.12$, a group size
$m$ equal to $\beta'n$ rounded down to a multiple of $200000$, and $d=s'm$, put
\[
     V_T\;=\;\sum_I\ \sum_{j=1}^{d}\binom{m-j}{d-j}\,C_j(I,T),
\]
where $I$ ranges over the groups that are active for some pair of layers below.

\begin{proposition}\label{T:prop:sparse}
\textup{\textsc{Subset Sum}} is decided deterministically in time
$\Ostar\bigl(\min\{2^{0.496700\,n},\ 2^{0.46961\,n}+V_T\}\bigr)$ and space
$\Ostar(2^{0.309561\,n})$. The algorithm does not compute $V_T$.
\end{proposition}
\begin{proof}
Use $\beta'$, $s'$ and the private fractions $\piL'=0.3095$, $\piR'=0.0765$, which satisfy
$2\beta'+\piL'+\piR'=1$. No blocks, translations or labels are used.

\emph{Layers.} The proof of \cref{T:lem:spectrum} goes through with $0.175$ and $0.46$ in place
of $0.14$ and $0.45$, since $1-2s'-0.175/0.46>0.46\,(1-0.175)$, and gives
$f_j^2\le(m+1)^22^{-m(H(0.175)+H(s')-1)}\le2^{-0.198m}/16$ in the middle range, because
$H(0.175)+H(0.12)-1>0.19837$ and $16(m+1)^2\le2^{0.00037m}$ for $m\ge200000$. Hence
\cref{T:lem:edges} holds for all sets with $U\ge2^{0.901m}$. For such a snapshot $F$, at least
half of its words have at least $\eta D/8$ words of $F$ at distance $d$: otherwise the words
with fewer neighbours would form a set $G$ with $\abs G>U/2$ and fewer than $U\eta D/8$ pairs,
contradicting \cref{T:lem:edges}. Each of these words receives a row of
$N=\ceil{\eta D/8}$ neighbours. By \cref{T:lem:hash} at least half of the rows are served,
that is at least $U/4$ words, which form the removal layer. The final layer has fewer than
$2^{0.901m}$ words, and there are $O(m)$ layers.

\emph{Join.} For a pair of layers the larger snapshot $F$ is active. Left records are pairs
$(y,u)$ with $y\in F$; right records are triples $(\tx,e,v)$ where $e\in\{-1,0,1\}^m$ has
exactly $d$ nonzero entries and $\wsg$ is replaced by $w$; the private sums are made
distinct by keeping one mask per value. The hash tests, the rotation and
\cref{T:prop:batch} carry over unchanged. Both lists are produced as sorted streams from
cursors, one per reference on the left and one per pair $(e,v)$ and bin on the right. For
every common key the two runs of records are compared pair by pair until a compatible pair is
found, in which case the algorithm accepts. A left run contains at most one record per word
$y$ and a right run at most one per pair $(e,v)$, so both fit into the space bound; the
pairs $(e,v)$ number at most $2^{n(\piR'+\beta'(H(s')+s'))}\le2^{0.275854\,n}$.

\emph{Cost without comparisons.} With $V\le U$ and $N\ge\eta D/8$, the enumeration of rows,
the pairs of final layers, the left list and the right list have the exponents
\begin{align*}
  \beta'(1+H(s'))&<0.469514, & 0.5-0.099\,\beta'&<0.469608,\\
  \piL'+\beta'(1-H(s'))&<0.453987, & \piR'+\beta'(1+s')&=0.42034 .
\end{align*}

\emph{Comparisons.} Consider a compared pair that is not compatible, for an active group
$I$. Then $\xi=y+e$ on $I$, completed by $\tx$, $u$ and $v$, is a vector counted by
$C_j(I,T)$, where $j\ge1$ is the number of positions with $(y_i,e_i)\in\{(0,-1),(1,1)\}$. Given
$\xi$ and the set of the $d$ positions where $e$ is nonzero, both $y$ and $e$ are determined:
on the $j$ positions with $\xi_i\in\{-1,2\}$ they are forced, and on the others
$\xi_i\in\cube$ determines $(y_i,e_i)$ once it is known whether $e_i=0$. The support of $e$
contains the $j$ forced positions, which leaves $\binom{m-j}{d-j}$ choices. So a pair of
layers causes at most $V_T$ such comparisons, and there are polynomially many pairs of
layers.

\emph{Combination.} Run this procedure with a cap of $2^{0.496700\,n}$ on the number of
comparisons and fall back to the algorithm of \cref{T:thm:main} if the cap is reached.
\end{proof}

\begin{example}\label{T:ex:sparse}
Let the first group have the weights $(\varrho+1)\,4^i$ for $0\le i<m$ and let all other
$\varrho=n-m$ items have weight one. The pool of the second group has $m+1$ words and is
final at once, so only the first group is active. Let the target be the sum of a subset of
the first group plus $\floor{\varrho/2}$. Reducing the equation modulo $\varrho+1$ fixes the
number of selected items outside the first group, and since the digits $-1,0,1,2$ are
distinct modulo four, the remaining equation forces binary digits on the first group one
after the other. Hence $V_T=0$, although the instance has $\binom{\varrho}{\floor{\varrho/2}}$
solutions. A large value of $V_T$, on the other hand, implies no lower bound.
\end{example}

\section{Open questions}\label{T:sec:disc}

\begin{enumerate}
\item \emph{The exponent.} Randomized algorithms reach time $O(2^{0.49n})$~\cite{Ope26}. The
deterministic bound here is balanced among the cost of finding neighbours and the two sides
of the join (\cref{T:tab:resources}). Does a different way of finding neighbours, or a larger
family of rules, close the gap?
\item \emph{Space.} Is there an algorithm, deterministic or randomized, with a time exponent
below $1/2$ and space $\Ostar(2^{n/4})$, the bound of~\cite{SS81}? In the present algorithm
the space is governed by the size $2^m$ of a pool.
\item \emph{Counting.} The algorithm replaces subsets of a group that have equal sums by one
representative. Can the number of solutions be computed deterministically below
$2^{n/2}$ for all instances? For instances with few coinciding subset sums see~\cite{Sal26}
and the references there.
\item \emph{A simpler certificate.} The rules are certified by a table found numerically. Is
there a closed-form family of rules, or a rule with continuous parameters, that gives a
comparable exponent with a proof by hand?
\item \emph{Constants.} The block length $200000$ and the rational parameters with eight
digits serve the proof. We did not try to find the smallest $n$ from which the bounds hold.
\end{enumerate}

\clearpage
\part{The Size of the Numbers: a Weight Reduction for Counting}\label{part:W}

\noindent\fcolorbox{accent!40}{accent!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part IV in brief.} We show that counting the solutions of a \textsc{Subset Sum} instance with $n$ integers of
arbitrary bit length reduces, deterministically and in polynomial time, to counting on
instances of one rigid form: $m=n+O(\sqrt n\log n)$ positive integers whose sum is exactly
$2^m$, with target $2^{m-1}$. The reduction is an adaptive Turing reduction with polynomially
many queries and uses neither primes nor randomness. Hence every deterministic counting
algorithm for this family with running time $2^{cm+o(m)}$ yields one for arbitrary weights
with running time $2^{cn+o(n)}$ times a polynomial in the input length. The main tool is a
$2$-adic \emph{merge lemma}: two integer linear equations in $N$ Boolean variables are
replaced by one equation $F+aG=0$ whose multiplier $a$ has $N+1$ bits, independently of the
size of the coefficients, and $a$ is found bit by bit from counts by a conservation law. A
second ingredient recovers, after each bit of the input has been read, a short equation for
the current state from the kernel of a Gram matrix of counts. We also show that an oracle
which approximates the counts of the family within a factor of two suffices to decide the
problem and to find a solution, with $m=n+O(n/\log n)$.}}
\bigskip

\section{Part IV: the question and the result}\label{W:sec:intro}

For integers $w=(w_1,\dots,w_n)$ and $t$ let
\[
     \Cn(w,t)\;=\;\bigl|\{x\in\cube^n:\ \textstyle\sum_iw_ix_i=t\}\bigr|
\]
be the number of solutions of the \textsc{Subset Sum} instance $(w,t)$; equal weights at
different positions are distinguished. This part is about the role of the \emph{size} of the
numbers. Algorithms whose running time is measured in the number $n$ of items would like to
assume that the weights have $O(n)$ bits. With randomness this is easy: reducing all numbers
modulo a random prime of about $n$ bits preserves the answer with high probability, which
gives the randomized compression of Harnik and Naor~\cite{HN10} to $O(n^2)$ bits in total.
Without randomness much less is known. The theorem of Frank and Tardos~\cite{FT87} yields
weights of $O(n^3)$ bits and hence a deterministic kernel of $O(n^4)$ bits~\cite{EKMR17}.
Jansen, Roy and W\l{}odarczyk~\cite{JRW21} proved that kernels of $O(n^{2-\varepsilon})$ bits
are unlikely to exist, and asked whether the randomized upper bounds can be derandomized.

We give a deterministic reduction for the counting problem that reaches numbers of
$(1+o(1))\,n$ bits. It is not a kernel but an adaptive reduction to an oracle, and its target
is a single, very restricted family of instances.

\begin{definition}[Central instances]\label{W:def:central}
A \emph{central instance} of size $m$ is a list $a=(a_1,\dots,a_m)$ of positive integers with
$\sum_ia_i=2^m$. Its \emph{central count} is
\[
     \Dm(a)\;=\;\Cn\bigl(a,\,2^{m-1}\bigr),
\]
the number of sublists whose sum is exactly half of the total.
\end{definition}

Every number of a central instance has at most $m$ bits, the target is the same for all
instances of a given size, and the question is a \textsc{Partition} question: in how many ways
does the list split into two parts of equal sum.

\subsection{Results}

\begin{theorem}[Exact counting]\label{W:thm:exact}
There is a deterministic algorithm that, given integers $w_1,\dots,w_n$ and $t$ of total bit
length $P$, computes $\Cn(w,t)$ in time polynomial in $P$ with access to an oracle for central
counts. All queries are central instances of one size
\[
       m\;=\;n+O\bigl(\sqrt n\,\log(n+2)\bigr).
\]
\end{theorem}

\begin{theorem}[Approximate counts suffice for decision]\label{W:thm:approx}
Suppose an oracle returns, for every central instance $a$ of size $m$, an integer between
$\Dm(a)/2$ and $2\Dm(a)$. Then there is a deterministic polynomial-time algorithm with access
to this oracle that decides whether $\Cn(w,t)>0$ and outputs a solution if there is one, where
all queries have one size $m=n+O(n/\log(n+2))$.
\end{theorem}

In both theorems the algorithm performs arithmetic on the replies of the oracle; the replies
have at most $m+1$ bits. The reductions are adaptive and make polynomially many queries.

\begin{corollary}[Transfer of running times]\label{W:cor:transfer}
If central counts of size $m$ can be computed deterministically in time $T(m)$ for a
nondecreasing function $T$, then $\Cn(w,t)$ can be computed deterministically in time
$P^{O(1)}\cdot T\bigl(n+O(\sqrt n\log(n+2))\bigr)$. In particular, a bound $T(m)=2^{cm+o(m)}$
transfers as $2^{cn+o(n)}P^{O(1)}$, and a subexponential algorithm for central counts gives a
subexponential algorithm for arbitrary weights.
\end{corollary}

So for the design of deterministic counting algorithms it is no restriction to assume that the
input consists of positive $m$-bit numbers that add up to $2^m$ and that the target is half of
the total. No hash function has to be derandomized for this.

\paragraph{What the theorems do not say.}
\begin{itemize}
\item They are not kernelization results. A query has about $n^2$ bits, in agreement with the
lower bound of~\cite{JRW21}, but there are many queries and they depend on earlier answers.
The question of~\cite{JRW21} about deterministic kernels remains open.
\item The oracle counts. Even to decide whether a solution exists, the reduction uses counts
or, in \cref{W:thm:approx}, relative approximations of counts; an oracle that only decides
central instances is not shown to suffice.
\item The hypothesis of \cref{W:thm:approx} is strong. Approximating $\Dm$ within any factor
decides \textsc{Partition}. The deterministic approximation schemes for the number of
knapsack solutions~\cite{SVV12,GKMSVV11} count the $x$ with $\sum_iw_ix_i\le t$; they do not
give a relative approximation of the number of $x$ with equality.
\item The additive term in $m$ is $(3+o(1))\sqrt n\log n$ with the parameters we choose, so
$m$ is close to $n$ only for large $n$. We did not optimize it.
\end{itemize}

\subsection{Overview}

An integer equation $F(x)=0$ on the Boolean cube, with $F(x)=f_0+\sum_if_ix_i$, is the same as
a \textsc{Subset Sum} instance. The basic operation of the reduction combines two such
equations into one.

\paragraph{The merge lemma (\cref{W:sec:merge}).}
For rows $F,G$ in $N$ variables, the equation $F+aG=0$ has exactly the common solutions of
$F=0$ and $G=0$ unless $a$ equals $-F(x)/G(x)$ for some $x$ with $G(x)\ne0$. The textbook
choice $a>\sum_i\abs{f_i}$ avoids these at most $2^N$ values at the price of a multiplier as
long as the coefficients of $F$. We show how to find a good multiplier below $2^{N+1}$ by
fixing its bits from the lowest to the highest. A $2$-adic score counts the $x$ that can still
become false solutions; the scores of the two extensions of a prefix add up to the score of
the prefix, so one of them is at most half as large, and after $N+1$ bits the score is zero.
The scores are sums of counts of pairs of congruences modulo powers of two, and these are
again \textsc{Subset Sum} counts whose numbers have about $k+2v$ bits, where $k\le N+1$ is the
number of bits fixed so far and $2^v$ bounds the coefficients of the row $G$ that is being
added. The length of $F$ does not enter.

\paragraph{Two levels (\cref{W:sec:outer,W:sec:inner}).}
The reduction uses the merge lemma twice (\cref{W:fig:levels}). The \emph{outer level} removes
the dependence on the bit length. It reads the input bit by bit, from the most significant
bit, and maintains at most $n$ sets of partial solutions, one for each value of a carry. Each
set is the solution set of an equation whose coefficients are a prefix of the input and
therefore long. We replace it by a short equation: the kernel of the Gram matrix
$\sum_x(1,x)(1,x)^{\top}$ over the set consists of all affine equations that hold on it, it
has integer generators with entries at most $(n+1)^{(n+1)/2}$, and its common Boolean zeros
are exactly the set, because the long equation itself lies in the kernel. Merging the
generators gives one equation with $O(n\log n)$-bit coefficients. The entries of the Gram
matrix are counts for equations of this length.

The \emph{inner level} brings such an equation to numbers of $n+o(n)$ bits. It writes the
equation in base $2^b$ with $b\approx\sqrt n\log n$, which gives $O(\sqrt n)$ digit equations
with $b$-bit coefficients and $O(\sqrt n\log n)$ additional Boolean variables for the carries,
and merges the digit equations. Because the rows that are added are short, all requests have
$n+O(\sqrt n\log n)$ bits. Finally a padding step turns every request into a central instance
of the same size (\cref{W:lem:central}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth,
   box/.style={draw=black!60, rounded corners=2pt, align=center, inner sep=5pt,
               text width=3.05cm, minimum height=1.75cm}]
  \node[box] (a) at (0,0) {\textbf{Input}\\[2pt] $n$ integers,\\ $P$ bits in total};
  \node[box, right=0.75cm of a] (b) {\textbf{Short equations}\\[2pt] $n$ variables,\\ $O(n\log n)$-bit coefficients};
  \node[box, right=0.75cm of b] (c) {\textbf{Requests}\\[2pt] $n+O(\sqrt n\log n)$ variables and bits};
  \node[box, right=0.75cm of c, fill=ours!10, draw=ours!70!black] (d) {\textbf{Central instances}\\[2pt] $m$ positive integers,\\ sum $2^m$, target $2^{m-1}$};
  \draw[->, line width=0.7pt] (a) -- node[above]{\S\ref{W:sec:outer}} (b);
  \draw[->, line width=0.7pt] (b) -- node[above]{\S\ref{W:sec:inner}} (c);
  \draw[->, line width=0.7pt] (c) -- node[above]{\S\ref{W:sec:central}} (d);
\end{tikzpicture}
\caption{The two levels of the reduction and the final normalization. Each arrow stands for
polynomially many counting requests of the type on its right.}
\label{W:fig:levels}
\end{figure}

\paragraph{Approximate counts (\cref{W:sec:approx}).}
With counts known only up to a factor of two the merge lemma still works if several bits of
the multiplier are fixed at a time, which lengthens the multiplier to $N+O(N/\log N)$ bits. The
Gram matrix can no longer be computed. Instead we collect actual points of a set, found by
self-reduction, until no equation that vanishes on the points found so far is violated by
another point of the set; this only requires telling zero from nonzero.

\subsection{Related work}

Weight reduction for \textsc{Subset Sum} has been studied mainly for the decision problem and
for kernels, as described above~\cite{HN10,FT87,EKMR17,JRW21}. Nederlof, van Leeuwen and van
der Zwaan~\cite{NvLvdZ12} reduce problems with a target interval, such as \textsc{Knapsack},
to few exact queries. Austrin, Kaski, Koivisto and Nederlof~\cite{AKKN16} show that instances of density
$n/\log t$ at least $1.003$ are the hardest ones for algorithms that beat meet in the middle;
their result concerns randomized decision algorithms. Central instances have density
$m/(m-1)$, and our reduction is deterministic and preserves counts, but it needs a counting
oracle. We are not aware of
an earlier deterministic reduction that preserves the number of solutions and brings the
numbers to $n+o(n)$ bits, and we make no claim beyond that.

\subsection{Organization}

\Cref{W:sec:prelim} collects elementary transformations of equations and congruences.
\Cref{W:sec:merge} proves the merge lemma. \Cref{W:sec:outer,W:sec:inner} describe the two levels
and prove \cref{W:thm:exact}; \cref{W:sec:approx} proves \cref{W:thm:approx}. \Cref{W:sec:conseq}
contains a further normal form with few equations, remarks and open questions.

\section{Equations, congruences and queries}\label{W:sec:prelim}

Logarithms are to base two. For a nonzero integer $g$, $\vt(g)$ is the exponent of the highest
power of two that divides $g$.

\paragraph{Rows.}
A \emph{row} in $N$ variables is an integer vector $F=(f_0,f_1,\dots,f_N)$, read as the affine
function $F(x)=f_0+\sum_{i=1}^Nf_ix_i$ on $\cube^N$. Its \emph{norm} is
$\norm F=\sum_{i=0}^N\abs{f_i}$, so that $\abs{F(x)}\le\norm F$, and its \emph{zero set} is
\[
     \Zs(F)\;=\;\{x\in\cube^N:\ F(x)=0\}.
\]
A \emph{counter} for rows of a certain kind is a procedure that returns $\abs{\Zs(F)}$ for
every row $F$ of this kind. The \emph{length} of a row is the number of bits of its norm.

\begin{lemma}[Equations are queries]\label{W:lem:query}
For a row $F$ in $N$ variables, $\abs{\Zs(F)}$ is either determined directly or equals
$2^{z}\,\Cn(w,t)$ for a list $w$ of at most $N$ positive integers and a target with
$0<t<\sum_iw_i\le\norm F$, where $w$, $t$ and $z$ are computed from $F$ in linear time.
\end{lemma}
\begin{proof}
For each negative coefficient $f_i$ substitute $x_i=1-x_i'$. This is a bijection of the cube
and turns $F(x)=0$ into $\sum_i\abs{f_i}x_i'=t$ with $t=-f_0-\sum_{f_i<0}f_i$. Let $z$ be the
number of zero coefficients among $f_1,\dots,f_N$ and let $w$ consist of the nonzero
$\abs{f_i}$. Then $\abs{\Zs(F)}=2^z\Cn(w,t)$. If $t<0$ or $t>\sum_iw_i$ the count is $0$, and if
$t=0$ or $t=\sum_iw_i$ it is $1$.
\end{proof}

\begin{lemma}[A congruence is a disjoint union of equations]\label{W:lem:congruence}
Let $F$ be a row in $N$ variables, $h\ge0$, and let $\bar F$ be the row whose entries are the
residues of the entries of $F$ in $[0,2^h)$. Then
\[
    \{x:\ F(x)\equiv0 \!\!\pmod{2^h}\}\;=\;\bigsqcup_{j=0}^{N}\Zs\bigl(\bar F-j2^h\bigr),
\]
where $\bar F-j2^h$ denotes $\bar F$ with $j2^h$ subtracted from its constant entry, and
$\norm{\bar F-j2^h}\le(2N+1)\,2^h$.
\end{lemma}
\begin{proof}
$\bar F(x)\equiv F(x)$ modulo $2^h$, and $0\le\bar F(x)\le(N+1)(2^h-1)<(N+1)2^h$.
\end{proof}

\begin{lemma}[Packing]\label{W:lem:pack}
For rows $A,B$ in the same variables,
$\ \Zs(A)\cap\Zs(B)=\Zs\bigl(A+(\norm A+1)B\bigr)$.
\end{lemma}
\begin{proof}
If $B(x)\ne0$ then $\abs{(\norm A+1)B(x)}>\norm A\ge\abs{A(x)}$.
\end{proof}

Packing multiplies lengths: the packed row has norm at most $(\norm A+1)(\norm B+1)$. It is
used below only when one of the two rows is short.

\begin{lemma}[Fixing variables]\label{W:lem:fix}
Let $F$ be a row and $I$ a set of $q$ variables. Let $F_I$ be obtained from $F$ by adding the
coefficients $f_i$, $i\in I$, to the constant entry and replacing them by zero. Then
$\abs{\{x\in\Zs(F):x_i=1\text{ for }i\in I\}}=2^{-q}\abs{\Zs(F_I)}$, and
$\norm{F_I}\le\norm F$.
\end{lemma}
\begin{proof}
$F_I$ does not depend on the variables in $I$ and agrees with $F$ where they are one.
\end{proof}

\section{The merge lemma}\label{W:sec:merge}

Let $F,G$ be rows in $N$ variables. We look for an integer $a$ with
$\Zs(F+aG)=\Zs(F)\cap\Zs(G)$. Where $G(x)=0$ the row $F+aG$ agrees with $F$. A point $x$ with
$G(x)\ne0$ becomes a false solution for exactly one rational value of $a$, so all but at most
$2^N$ values of $a$ are good. The difficulty is to find a good value that is small.

\subsection{Scores and the conservation law}

For $k\ge0$ and an integer $a$ define the \emph{score}
\begin{equation}\label{W:eq:score}
    S_k(a)\;=\;\bigl|\{x\in\cube^N:\ G(x)\ne0,\ \
           F(x)+aG(x)\equiv0 \!\!\pmod{2^{\vt(G(x))+k}}\}\bigr| .
\end{equation}
It depends only on $a$ modulo $2^k$, because $2^kG(x)$ is divisible by $2^{\vt(G(x))+k}$. The
points counted by $S_k(a)$ are those that can still be false solutions of $F+a'G=0$ for some
$a'\equiv a$ modulo $2^k$; the score may overestimate their number.

\begin{lemma}[Conservation]\label{W:lem:conservation}
For all $k\ge0$ and all integers $a$,
\[
     S_{k+1}(a)+S_{k+1}(a+2^k)\;=\;S_k(a).
\]
\end{lemma}
\begin{proof}
Let $G(x)\ne0$ and $v=\vt(G(x))$. If $x$ is not counted by $S_k(a)$, it is counted by neither
term on the left, since both multipliers are congruent to $a$ modulo $2^k$. If it is counted,
$Q=(F(x)+aG(x))/2^{v+k}$ is an integer, and for $\epsilon\in\{0,1\}$
\[
    \frac{F(x)+(a+\epsilon2^k)G(x)}{2^{v+k}}\;=\;Q+\epsilon\,\frac{G(x)}{2^{v}} .
\]
Since $G(x)/2^v$ is odd, this integer is even for exactly one $\epsilon$.
\end{proof}

\begin{proposition}[Merge lemma]\label{W:prop:merge}
Let $F,G$ be rows in $N$ variables. Starting from the empty prefix, extend a prefix
$a<2^k$ to whichever of $a$ and $a+2^k$ has the smaller score $S_{k+1}$, for
$k=0,1,\dots,N$. The resulting integer $a<2^{N+1}$ satisfies
\[
       \Zs(F+aG)\;=\;\Zs(F)\cap\Zs(G).
\]
The procedure evaluates at most $N+1$ scores besides $S_0$, since the score of the second
extension follows from \cref{W:lem:conservation}.
\end{proposition}
\begin{proof}
$S_0\le2^N$, and by \cref{W:lem:conservation} the score of the chosen extension is at most half
the score of the prefix. After $N+1$ steps the score is an integer smaller than one, so
$S_{N+1}(a)=0$. A point $x$ with $G(x)\ne0$ and $F(x)+aG(x)=0$ would be counted by
$S_{N+1}(a)$. Hence $F+aG$ vanishes only where $G$ vanishes, and there it equals $F$. The
argument includes the cases in which $F$ or $G$ is identically zero.
\end{proof}

The length of the multiplier depends only on the number of variables, not on $F$ or $G$.

\subsection{Scores from counts}

\begin{lemma}[Scores from counts]\label{W:lem:scorecount}
Let $\norm G\le2^u$. Then
\begin{equation}\label{W:eq:scoresum}
   S_k(a)=\sum_{v=0}^{u}\ \bigl|\{x:\ G(x)\equiv2^v \!\!\pmod{2^{v+1}},\ \
      F(x)+aG(x)\equiv0 \!\!\pmod{2^{v+k}}\}\bigr| ,
\end{equation}
and each term is the sum of $\abs{\Zs(E)}$ over $(N+1)^2$ rows $E$ in $N$ variables with
\[
    \norm E\;\le\;(2N+2)^2\,2^{\,k+2v+1}.
\]
These rows are computed from $F$, $G$, $a$, $k$ and $v$ in polynomial time.
\end{lemma}
\begin{proof}
The condition $G(x)\equiv2^v$ modulo $2^{v+1}$ says that $G(x)\ne0$ and $\vt(G(x))=v$; the
classes are disjoint, and $v\le\log\abs{G(x)}\le u$. By \cref{W:lem:congruence} the two
congruences of a term hold exactly on the disjoint union, over $0\le j,j'\le N$, of the sets
$\Zs(A_j)\cap\Zs(B_{j'})$, where $A_j$ is the row $F+aG$ reduced modulo $2^{v+k}$ with $j2^{v+k}$
subtracted and $B_{j'}$ is the row $G-2^v$ reduced modulo $2^{v+1}$ with $j'2^{v+1}$
subtracted. By \cref{W:lem:pack} this set is $\Zs(E)$ for $E=A_j+(\norm{A_j}+1)B_{j'}$, and
$\norm E\le(\norm{A_j}+1)(\norm{B_{j'}}+1)\le(2N+2)2^{v+k}\cdot(2N+2)2^{v+1}$.
\end{proof}

The row of the larger modulus is placed first in the packing, and the norm of $F$ does not
occur in the bound: the requests have length $k+2v+O(\log(N+2))$.

\begin{corollary}[Merging many rows]\label{W:cor:many}
Let $G_1,\dots,G_s$ be rows in $N$ variables with $\norm{G_j}\le2^u$. One can compute
multipliers $a_1,\dots,a_s<2^{N+1}$ such that $F=\sum_ja_jG_j$ satisfies
\[
     \Zs(F)=\bigcap_{j}\Zs(G_j)\qquad\text{and}\qquad\norm F\le s\,2^{N+1+u},
\]
in polynomial time and with $O\bigl(s(N+1)^3(u+1)\bigr)$ calls to a counter for rows in $N$
variables of norm at most $(2N+2)^2\,2^{N+2u+2}$.
\end{corollary}
\begin{proof}
Start with $F=0$ and apply \cref{W:prop:merge} to $F$ and $G_j$ for $j=1,\dots,s$, replacing
$F$ by $F+a_jG_j$. The multiplier is always on the fresh row $G_j$, so
\cref{W:lem:scorecount} applies with $k\le N+1$ and $v\le u$ whatever the current $F$ is. Each
of the $N+1$ scores of a step consists of $u+1$ terms of $(N+1)^2$ counts.
\end{proof}

This is why repeated merging does not multiply lengths: after $s$ merges the row has $N+u+
\log s+1$ bits rather than $s$ times the length of a row.

\begin{example}\label{W:ex:merge}
Let $F=x_1-x_2$ and $G=x_3$. The bad multipliers are $-1,0,1$. Initially $S_0=4$. Both
extensions by one bit have score $2$; take $a=0$. Then $S_2(0)=2$ and $S_2(2)=0$, so $a=2$,
and $x_1-x_2+2x_3=0$ has exactly the common solutions $000$ and $110$.
\end{example}

\section{The outer level: from arbitrary to short coefficients}\label{W:sec:outer}

Let $(w,t)$ be an instance with $n\ge1$ items. By the substitution of \cref{W:lem:query} we may
assume $w_i\ge0$ for all $i$ and $t\ge0$. Let $\lambda$ be the largest bit length among
$w_1,\dots,w_n,t$, and write all numbers with $\lambda$ bits.

\subsection{States}

For $0\le j\le\lambda$ let $u^{(j)}_i$ and $v^{(j)}$ be the integers formed by the $j$ most
significant bits of $w_i$ and of $t$. The \emph{states} after $j$ bits are the sets
\[
     X^{(j)}_c\;=\;\{x\in\cube^n:\ u^{(j)}\!\cdot x=v^{(j)}-c\},\qquad c=0,1,\dots,n-1 .
\]
The index $c$ is the amount by which the lower bits still have to compensate. Before any bit
is read, $X^{(0)}_0=\cube^n$ and the other states are empty; at the end,
$X^{(\lambda)}_0$ is the set of solutions.

\begin{lemma}[Transition]\label{W:lem:transition}
Let $d\in\cube^n$ and $e\in\cube$ be the next bits of the weights and of the target, and
write $X_c$, $X'_{c'}$ for the states before and after these bits are read. Then for every
$c'\in\{0,\dots,n-1\}$
\begin{equation}\label{W:eq:transition}
    X'_{c'}\;=\;\bigsqcup_{c=0}^{n-1}\ \{x\in X_c:\ d\cdot x=e+2c-c'\}.
\end{equation}
\end{lemma}
\begin{proof}
The new prefixes are $2u+d$ and $2v+e$. Hence $x\in X'_{c'}$ if and only if
$2(u\cdot x-v)=e-c'-d\cdot x$, that is, $x\in X_c$ for $c=(d\cdot x-e+c')/2$. For
$x\in X'_{c'}$ this $c$ is an integer, and it lies between $0$ and $n-1$ because
$-1\le d\cdot x-e+c'\le2n-1$. The sets $X_c$ are pairwise disjoint.
\end{proof}

The states are solution sets of equations whose coefficients are prefixes of the input, of
unbounded length. The next two lemmas show that every state is also the solution set of a
short equation and that this equation can be found from counts.

\subsection{The Gram matrix of a state}

For a nonempty set $X\subseteq\cube^n$ let
\[
     M_X\;=\;\sum_{x\in X}\binom1x\binom1x^{\!\top}\ \in\ \Z^{(n+1)\times(n+1)} .
\]
Its entries are the numbers of points of $X$ with at most two prescribed coordinates equal to
one. We identify a vector $g\in\Q^{n+1}$ with the row $g(x)=g_0+\sum_ig_ix_i$.

\begin{lemma}[Kernel]\label{W:lem:kernel}
The kernel of $M_X$ consists of the rows that vanish on $X$. If $X=\Zs(E)$ for some row $E$,
then $X$ is the set of common Boolean zeros of any generating set of the kernel.
\end{lemma}
\begin{proof}
For $g\in\Q^{n+1}$ we have $g^{\top}M_Xg=\sum_{x\in X}g(x)^2$, which proves the first claim
since $M_X$ is positive semidefinite. Every row of the kernel vanishes on $X$. Conversely,
$E$ itself belongs to the kernel, so a common zero of the kernel is a zero of $E$.
\end{proof}

The second statement fails for general sets $X$: the common zeros of the kernel are the
Boolean points of the affine hull of $X$, which may be larger than $X$. It is essential here
that a state is cut out by one equation, however long.

\begin{lemma}[Short generators]\label{W:lem:short}
For nonempty $X\subseteq\cube^n$ the kernel of $M_X$ is generated by at most $n$ integer
vectors whose entries are at most $(n+1)^{(n+1)/2}$ in absolute value. They are computed from
$M_X$ in polynomial time.
\end{lemma}
\begin{proof}
Let $Z$ be the $0/1$ matrix whose rows are the vectors $(1,x)$, $x\in X$. Then
$M_X=Z^{\top}Z$ has the same kernel and the same linear dependencies among its columns as
$Z$. Choose a maximal independent set $J$ of columns; it has $\rho\ge1$ elements. For every
other column $c$ there are unique rationals $\mu_p$ with
$\mathrm{col}_c=\sum_{p\in J}\mu_p\,\mathrm{col}_p$, and the vectors
$e_c-\sum_{p\in J}\mu_pe_p$ generate the kernel. Let $B$ be a nonsingular
$\rho\times\rho$ submatrix of $Z$ in the columns $J$. By Cramer's rule
$\mu_p=\det(B_p)/\det(B)$, where $B_p$ is $B$ with column $p$ replaced by the entries of
column $c$. So the least common denominator $q$ of the $\mu_p$ divides $\det B$, and
$g=q\,(e_c-\sum_p\mu_pe_p)$ is an integer vector with entries bounded by
$\max\{\abs{\det B},\abs{\det B_p}\}\le\rho^{\rho/2}$, by Hadamard's inequality for $0/1$
matrices. The coefficients $\mu_p$ are obtained from $M_X$ by Gaussian elimination; the
matrices $Z$ and $B$ are not needed.
\end{proof}

\subsection{Counting through short rows}

Let $u_0=\frac{n+3}2\log(n+1)$, so that the generators of \cref{W:lem:short} have norm at most
$2^{u_0}$, and call a row in $n$ variables \emph{short} if its norm is at most
\[
    2^{\kappa},\qquad\kappa\;=\;n+2u_0+2\log(2n+2)+4\;=\;O\bigl(n\log(n+2)\bigr).
\]

\begin{proposition}[Outer level]\label{W:prop:outer}
Given $n$ integers and a target of total bit length $P$, the number of solutions can be
computed in time polynomial in $P$ with $O(P\,n^{6}\log(n+2))$ calls to a counter for short
rows.
\end{proposition}
\begin{proof}
We process the bits as above and maintain, for every nonempty state $X_c$, a row $E_c$ with
\begin{equation}\label{W:eq:invariant}
     \Zs(E_c)=X_c\qquad\text{and}\qquad\norm{E_c}\le n\,2^{\,n+1+u_0}.
\end{equation}
Initially $E_0=0$. Consider a transition and a value $c'$. For every nonempty state $X_c$ let
$T_c$ be the packing (\cref{W:lem:pack}) of the row $d\cdot x-(e+2c-c')$, which has norm at most
$3n+1$, with $E_c$. By~\eqref{W:eq:transition}, $X'_{c'}$ is the disjoint union of the sets
$\Zs(T_c)$, and $\norm{T_c}\le(3n+2)(\norm{E_c}+1)$, so $T_c$ and the rows obtained from it by
fixing variables are short. By \cref{W:lem:fix} the entries of the Gram matrix of $X'_{c'}$ are
\[
    M_{00}=\sum_c\abs{\Zs(T_c)},\qquad M_{0i}=M_{ii}=\tfrac12\sum_c\abs{\Zs((T_c)_{\{i\}})},
    \qquad M_{ij}=\tfrac14\sum_c\abs{\Zs((T_c)_{\{i,j\}})} ,
\]
which takes $O(n^3)$ calls. If $M_{00}=0$ the state is empty. Otherwise compute generators
$g_1,\dots,g_s$, $s\le n$, of the kernel by \cref{W:lem:short} and merge them by
\cref{W:cor:many} with $N=n$ and $u=u_0$. The result $E'_{c'}$ has zero set
$\bigcap_j\Zs(g_j)$, which equals $X'_{c'}$ by \cref{W:lem:kernel}, because $X'_{c'}$ is the
zero set of the prefix equation. Its norm is at most $n2^{n+1+u_0}$, which
restores~\eqref{W:eq:invariant}, and the merge uses $O(n(n+1)^3(u_0+1))$ calls for rows of norm
at most $(2n+2)^22^{n+2u_0+2}\le2^{\kappa}$.

There are $\lambda\le P$ transitions and $n$ values of $c'$ in each. After the last bit the
answer is $M_{00}$ for $c'=0$.
\end{proof}

The bound on the lengths is the same after every bit: the information about the bits read so
far is carried only by the current short equations.

\section{The inner level: from short rows to central instances}\label{W:sec:inner}

\subsection{Digit rows}

Let $w=(w_1,\dots,w_n)$ be nonnegative integers, $n\ge1$, and $t\ge0$. Fix $b\ge1$, put
$B=2^b$, and let $r$ be such that $B^r>\max\{t,\sum_iw_i\}$. Write $w_{i,j}$ and $t_j$ for the
digits of $w_i$ and $t$ in base $B$, $0\le j<r$. Let $h=\ceil{\log n}$. For $j=1,\dots,r-1$
introduce $h$ new Boolean variables $y_{j,0},\dots,y_{j,h-1}$ and the \emph{carry}
$c_j=\sum_q2^qy_{j,q}$; put $c_0=c_r=0$. The \emph{digit rows} are
\begin{equation}\label{W:eq:digit}
    G_j\;=\;\sum_{i=1}^nw_{i,j}\,x_i+c_j-B\,c_{j+1}-t_j,\qquad 0\le j<r ,
\end{equation}
rows in $N=n+(r-1)h$ variables with $\norm{G_j}\le5nB$.

\begin{lemma}[Digit rows]\label{W:lem:digits}
The projection $(x,y)\mapsto x$ is a bijection from $\bigcap_{j<r}\Zs(G_j)$ onto
$\{x\in\cube^n:\sum_iw_ix_i=t\}$.
\end{lemma}
\begin{proof}
Since $\sum_jB^jG_j=\sum_iw_ix_i-t+c_0-B^rc_r$, a common zero of the digit rows projects to a
solution. For a given $x$ the equations $G_j=0$ determine $c_1,c_2,\dots$ successively, so
the projection is injective. Let $x$ be a solution and put
$s_j=\sum_i(w_i\bmod B^j)\,x_i-(t\bmod B^j)$. Then $s_j$ is divisible by $B^j$ and
$-B^j<s_j<nB^j$, so $c_j=s_j/B^j$ is an integer in $\{0,\dots,n-1\}$, which has a unique
representation by the $h$ bits $y_{j,\cdot}$. Moreover $c_0=0$, $c_r=0$ because all numbers
are smaller than $B^r$, and $s_{j+1}-s_j=B^j(\sum_iw_{i,j}x_i-t_j)$ gives $G_j=0$.
\end{proof}

\begin{proposition}[Inner level]\label{W:prop:inner}
Let $E$ be a short row in $n$ variables. Then $\abs{\Zs(E)}$ can be computed in polynomial
time with $O(n^4\log(n+2))$ calls to a counter for rows in at most
\[
     N=n+O\bigl(\sqrt n\log(n+2)\bigr)\ \text{variables with norm at most}\ 2^{\beta},
     \qquad \beta=n+O\bigl(\sqrt n\log(n+2)\bigr).
\]
\end{proposition}
\begin{proof}
By \cref{W:lem:query} it suffices to compute $\Cn(w,t)$ for at most $n$ positive integers with
$t<\sum_iw_i\le2^{\kappa}$. Let
\[
     b=\ceil{\sqrt n}\,\ceil{\log(n+2)},\qquad r=\ceil{(\kappa+1)/b}=O(\sqrt n),
\]
and form the digit rows~\eqref{W:eq:digit}; they have $N=n+(r-1)\ceil{\log n}$ variables and
norm at most $2^u$ with $u=b+\ceil{\log(5n)}$. Merge them by \cref{W:cor:many}. The merged row
$F$ has norm at most $r2^{N+1+u}$, and $\abs{\Zs(F)}=\Cn(w,t)$ by \cref{W:lem:digits}. The
merge calls a counter for rows in $N$ variables of norm at most $(2N+2)^22^{N+2u+2}$, and one
more call returns $\abs{\Zs(F)}$. So $\beta=N+2u+2\log(2N+2)+2$ suffices, and the number of
calls is $O(r(N+1)^3(u+1))$.
\end{proof}

The digit rows are short, of length about $b$, so by \cref{W:lem:scorecount} the requests have
length $N+2b+O(\log n)$ although the equation that is being reassembled has length
$\kappa\approx n\log n$. Choosing $b$ balances the $2b$ bits against the $(r-1)h$ carry
variables. No call to a counter for short rows occurs inside this procedure, so the two
levels are not circular.

\subsection{Central normalization}\label{W:sec:central}

\begin{lemma}[Central normalization]\label{W:lem:central}
Let $w$ be a list of $q\ge1$ positive integers, let $0<t<\sum_iw_i$, and let $m$ satisfy
\begin{equation}\label{W:eq:mcond}
      m\ge q+2\qquad\text{and}\qquad 2^{m-1}>(m+1)\bigl(\textstyle\sum_iw_i+1\bigr).
\end{equation}
Then one can compute in linear time a central instance $a$ of size $m$ with
$\Cn(w,t)=\Dm(a)/2$.
\end{lemma}
\begin{proof}
Let $p=m-q-2\ge0$ and let $v$ be the list consisting of the numbers $(p+1)w_i$ and of $p$
ones. Its sum is $S=(p+1)\sum_iw_i+p$. Put $u=(p+1)t$. A sublist of $v$ with sum $u$ contains
a number of ones that is divisible by $p+1$, hence none, so $\Cn(v,u)=\Cn(w,t)$; moreover
$0<u<S$. Let $H=2^{m-1}$; then $H>S$ by~\eqref{W:eq:mcond}. Let $a$ be $v$ together with the two
numbers
\[
      H-u\qquad\text{and}\qquad H-S+u ,
\]
which are positive. The list $a$ has $m$ entries and sum $2H=2^m$. A sublist of $a$ with sum
$H$ cannot avoid both new numbers, since $S<H$, and cannot contain both, since the rest would
have to sum to $S-H<0$. If it contains the first, the rest is a sublist of $v$ with sum $u$;
if it contains the second, the rest has sum $S-u$, and complementation in $v$ matches these
with the sublists of sum $u$. Hence $\Dm(a)=2\,\Cn(v,u)$.
\end{proof}

\begin{example}\label{W:ex:central}
Let $w=(3,5,6)$ and $t=8$, so that $\Cn(w,t)=1$. The least admissible size is $m=9$. Then
$p=4$, $v=(15,25,30,1,1,1,1)$, $S=74$, $u=40$ and $H=256$, and
\[
      a=(15,\,25,\,30,\,1,\,1,\,1,\,1,\,216,\,222)
\]
has sum $512$. Exactly two sublists have sum $256$, namely $\{216,15,25\}$ and
$\{222,30,1,1,1,1\}$.
\end{example}

The ones pad the number of items, the factor $p+1$ keeps them out of every solution, and the
two large numbers move the target to the centre. The size $m$ is not determined by the query,
so all queries can be given one common size.

\subsection{Proof of Theorem~\ref{W:thm:exact}}

\begin{proof}
By \cref{W:prop:outer} it suffices to realize a counter for short rows, by \cref{W:prop:inner} a
counter for rows in at most $N$ variables with norm at most $2^{\beta}$, and by
\cref{W:lem:query} such a count is determined directly or equals $2^z\Cn(w',t')$ for at most
$N$ positive integers with sum at most $2^{\beta}$ and $0<t'<\sum_iw_i'$. Choose $m$ as the
least integer with $m\ge N+2$ and $2^{m-1}>(m+1)(2^{\beta}+1)$. Then~\eqref{W:eq:mcond} holds
for every such query, and \cref{W:lem:central} turns it into one central instance of size $m$.
Since $N$ and $\beta$ are $n+O(\sqrt n\log(n+2))$, so is $m$. The total number of oracle
calls is $O(P\,n^{10}\log^2(n+2))$, and all other computations are polynomial in $P$.
\end{proof}

\begin{remark}[The additive term]\label{W:rem:constant}
With the choices above, $\kappa=(1+o(1))\,n\log n$, hence $r=(1+o(1))\sqrt n$, the carries
contribute $(1+o(1))\sqrt n\log n$ variables and the term $2u$ another
$(2+o(1))\sqrt n\log n$ bits. Thus $m=n+(3+o(1))\sqrt n\log n$. A slightly different choice of
$b$ improves the constant $3$ to $2\sqrt2$; we have not tried to do better.
\end{remark}

\section{Approximate counts}\label{W:sec:approx}

An \emph{estimator} for a kind of rows returns, for every row $E$ of this kind, a number
between $\abs{\Zs(E)}/2$ and $2\abs{\Zs(E)}$. In particular it returns zero exactly when
$\Zs(E)$ is empty. By \cref{W:lem:query,W:lem:central}, an oracle as in \cref{W:thm:approx} is an
estimator for the rows that these lemmas turn into central instances of size $m$. The sum of
estimates for pairwise disjoint sets is an estimate for their union, so by
\cref{W:lem:congruence,W:lem:scorecount} every score~\eqref{W:eq:score} can be estimated within a
factor of two from the same requests as before. Differences of estimates are never formed.

\subsection{Merging with estimates}

\begin{lemma}[Merge with estimates]\label{W:lem:mergeapprox}
Let $F,G$ be rows in $N$ variables and put
\[\ell=\max\{3,\ceil{\log(N+1)}\}.\]
Starting from the
empty prefix, repeat $\floor{N/(\ell-2)}+1$ times: among the $2^{\ell}$ extensions of the
current prefix by $\ell$ further bits, choose one whose estimated score is smallest. The
resulting integer $a$ has
\[
      K\;=\;\ell\,\bigl(\floor{N/(\ell-2)}+1\bigr)\;=\;N+O\bigl(N/\log(N+2)\bigr)
\]
bits and satisfies $\Zs(F+aG)=\Zs(F)\cap\Zs(G)$.
\end{lemma}
\begin{proof}
By \cref{W:lem:conservation}, applied $\ell$ times, the true scores of the $2^{\ell}$ extensions
add up to the score $S$ of the prefix, so the smallest true score is at most $S/2^{\ell}$.
The chosen extension has an estimate no larger than the estimate of a true minimizer, which is
at most twice the smallest true score; and its true score is at most twice its estimate.
Hence its true score is at most $2^{2-\ell}S$. After $i$ steps the true score is at most
$2^{N-i(\ell-2)}$, which is below one for $i=\floor{N/(\ell-2)}+1$. The conclusion follows as
in \cref{W:prop:merge}.
\end{proof}

The procedure runs for a fixed number of steps; it does not need to know when the true score
has reached zero. The analogue of \cref{W:cor:many} holds with $K$ in place of $N+1$: rows
$G_1,\dots,G_s$ of norm at most $2^u$ are merged into a row of norm at most $s2^{K+u}$ with
polynomially many calls to an estimator for rows of norm at most $(2N+2)^22^{K+2u+1}$. The
merged row represents the intersection exactly, although it was found from estimates.

\subsection{Recovering the kernel from positivity}

The Gram matrix of a state cannot be computed from estimates. We replace it by the Gram matrix
of a few points of the state.

\begin{lemma}[Violated rows]\label{W:lem:violated}
Let $T_1,\dots,T_q$ be rows in $n$ variables with pairwise disjoint zero sets, let
$X=\bigsqcup_c\Zs(T_c)$, and let $g$ be an integer row with $\norm g\le2^u$. With
$O(q(n+1)(u+1)+n)$ calls to an estimator one can decide whether $g(x)\ne0$ for some
$x\in X$, and find such an $x$. The rows passed to the estimator have norm at most
$(2n+2)\,2^{u+1}\,(\max_c\norm{T_c}+1)$.
\end{lemma}
\begin{proof}
The condition $g(x)\ne0$ holds if and only if $g(x)\equiv2^v$ modulo $2^{v+1}$ for one
$v\in\{0,\dots,u\}$. By \cref{W:lem:congruence} this congruence is the disjoint union over
$j\le n$ of the equations $A_{v,j}=0$, where $A_{v,j}$ is the row $g-2^v$ reduced modulo
$2^{v+1}$ with $j2^{v+1}$ subtracted. So a point as required exists if and only if the packing
of $A_{v,j}$ with $T_c$ has a nonempty zero set for some $(c,v,j)$, which the estimator
decides. Given such a packed row, a point of its zero set is found by fixing the variables one
after the other: set the next variable to zero if the zero set remains nonempty, and to one
otherwise.
\end{proof}

\begin{lemma}[Kernel from points]\label{W:lem:points}
In the situation of \cref{W:lem:violated}, assume that $X=\Zs(E)$ for some row $E$. Then one can
decide whether $X$ is empty and otherwise compute at most $n$ integer rows with entries at
most $(n+1)^{(n+1)/2}$ in absolute value whose common Boolean zeros are exactly $X$, with
polynomially many calls to the estimator.
\end{lemma}
\begin{proof}
Decide whether some $\Zs(T_c)$ is nonempty and, if so, find a point as in the previous proof.
Let $Q\subseteq X$ be the set of points found so far. Compute generators of the kernel of
$M_Q$ by \cref{W:lem:short}, and test each of them by \cref{W:lem:violated}. If some generator $g$
is violated by a point $x\in X$, add $x$ to $Q$; the vector $(1,x)$ is not in the span of the
vectors $(1,x')$, $x'\in Q$, since $g$ vanishes on that span, so the rank of $M_Q$ increases.
This happens at most $n$ times. If no generator is violated, every row of the kernel of $M_Q$
vanishes on $X$, and conversely every row vanishing on $X$ vanishes on $Q$. So the kernels of
$M_Q$ and $M_X$ coincide, and \cref{W:lem:kernel} applies.
\end{proof}

Only the distinction between zero and nonzero is used in the last two lemmas; relative
accuracy is needed for the choice of multipliers alone.

\subsection{Proof of Theorem~\ref{W:thm:approx}}

\begin{proof}
We follow \cref{W:sec:outer,W:sec:inner} with three changes.

\emph{Inner level.} The digit rows of \cref{W:prop:inner} are merged by
\cref{W:lem:mergeapprox}. With $N=n+O(\sqrt n\log(n+2))$ variables the multipliers have
$K=N+O(N/\log(N+2))$ bits, and the requests have norm at most $2^{\beta'}$ with
$\beta'=K+2u+O(\log(n+2))=n+O(n/\log(n+2))$. The merged row is exact, and one estimate of
its zero set is an estimate of the zero set of the short row. This gives an estimator for
short rows.

\emph{Outer level.} For each transition and each $c'$, the rows $T_c$ of the proof of
\cref{W:prop:outer} have disjoint zero sets with union $X'_{c'}$, and $X'_{c'}$ is the zero set
of the prefix equation. \Cref{W:lem:points} decides whether the state is empty and otherwise
gives generators, which are merged by \cref{W:lem:mergeapprox} with $N=n$. The resulting row
represents the state exactly and has norm at most $n2^{K+u_0}$ with $K=n+O(n/\log(n+2))$.
All rows passed to the estimator have length $O(n\log(n+2))$, so they are short for a
suitably larger constant in the definition of $\kappa$, which changes $r$ in
\cref{W:prop:inner} by a constant factor only.

\emph{Decision and witness.} After the last bit, the instance has a solution if and only if
the state $X^{(\lambda)}_0$ is nonempty, and a point of this state, with the substitution of
\cref{W:lem:query} undone, is a solution.

As in the proof of \cref{W:thm:exact}, a common size $m$ with $m\ge N+2$ and
$2^{m-1}>(m+1)(2^{\beta'}+1)$ serves all queries, and $m=n+O(n/\log(n+2))$.
\end{proof}

The factor two does not accumulate: every merged row is an exact description of a set, so an
error made in one estimate cannot propagate to the next layer.

\section{Consequences, remarks and open questions}\label{W:sec:conseq}

\subsection{Few equations with small coefficients}

Central instances have about $n$ numbers of about $n$ bits. Cutting the numbers into digits
trades bits for equations.

\begin{corollary}[Digit systems]\label{W:cor:systems}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $K\ge1$ be an integer and $b=\ceil{K\log(m+2)}$. For every central instance $a$ of
size $m$ one can compute in polynomial time a system $Ax=d$ with
$(1+\tfrac1K+o(1))\,m$ Boolean variables, $O(m/(K\log m))$ equations and integer entries of
absolute value at most $m^{O(K)}$ whose number of Boolean solutions is $\Dm(a)$.
\item Let $b=\ceil{\log^2(m+2)}$ and $r=\ceil{(m+1)/b}$. For every central instance $a$ of
size $m$, $\Dm(a)$ is the sum of the numbers of Boolean solutions of at most
$m^{r-1}=2^{O(m/\log m)}$ systems $Ax=d$ in $m$ variables with $r=O(m/\log^2m)$ equations and
entries of $O(\log^2m)$ bits.
\item Conversely, the number of Boolean solutions of a system of $r$ integer equations in $m$
variables with entries of at most $b$ bits equals $\Cn(w,t)$ for $m$ integers of
$O(r(b+\log m))$ bits.
\end{enumerate}
Consequently, counting \textup{\textsc{Subset Sum}} solutions for arbitrary weights has a
deterministic algorithm with running time $2^{o(n)}P^{O(1)}$ if and only if the systems
of~\textup{(b)} can be counted deterministically in time $2^{o(m)}$.
\end{corollary}
\begin{proof}
(a) Apply \cref{W:lem:digits} to $a$ and $t=2^{m-1}$ with this $b$ and $r=\ceil{(m+1)/b}$. The
digit rows form the system; there are $m+(r-1)\ceil{\log m}$ variables, and the entries are
bounded by $2^b\cdot2m$.

(b) Use the digit rows with this $b$, but instead of carry variables enumerate the vector
$(c_1,\dots,c_{r-1})\in\{0,\dots,m-1\}^{r-1}$. For each vector the rows~\eqref{W:eq:digit}
become a system in $x$ alone, and by the proof of \cref{W:lem:digits} every solution of the
instance satisfies the system of exactly one vector.

(c) Let the equations be $L_j(x)=0$ and $R=2\max_j\norm{L_j}+2$. Then $\sum_jR^jL_j$ vanishes
exactly where all $L_j$ vanish: modulo $R$ the sum is congruent to $L_0$ and
$\abs{L_0(x)}<R$, so $L_0(x)=0$, and one continues after dividing by $R$.

For the last statement combine (b) with \cref{W:cor:transfer} in one direction and use~(c) in
the other.
\end{proof}

The standard dynamic program over the vector of partial sums of the $r$ equations has about
$(m2^b)^r=2^{m+o(m)}$ states for the systems in~(b), so the normal form by itself is not an
algorithm; it identifies a family of systems on which progress would transfer.

\subsection{Remarks}

\begin{remark}[Why counts]
The merge lemma compares scores, which are sizes of sets. A decision oracle can tell whether a
score is zero but cannot compare two nonzero scores, and we do not know how to choose the bits
of a multiplier from such information. In the outer level, by contrast, existence queries
suffice (\cref{W:lem:points}).
\end{remark}

\begin{remark}[Number of queries]
The proof of \cref{W:thm:exact} gives $O(P\,n^{10}\log^2(n+2))$ queries. The reduction is meant
as a statement about exponents, and this polynomial is far from optimized.
\end{remark}

\subsection{Open questions}

\begin{enumerate}
\item \emph{Decision.} Is there a deterministic polynomial-time Turing reduction from
\textsc{Subset Sum} with arbitrary weights to the decision problem for instances with
$n+o(n)$ numbers of $n+o(n)$ bits?
\item \emph{Kernels.} Can the many adaptive queries be replaced by one instance of size
$n^{2+o(1)}$ bits, which would answer the question of~\cite{JRW21}?
\item \emph{The additive term.} Can $m=n+O(\log n)$ be achieved, or at least
$m=n+O(\sqrt n)$?
\item \emph{Other problems.} The merge lemma applies to any pair of linear equations over a
finite ground set with a counting oracle. Does it give deterministic weight reductions for the
weighted clique and constraint satisfaction problems studied in~\cite{JRW21}?
\end{enumerate}

\clearpage
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}
\appendix

\section{Checks for Part I}\label{R:app:checks}

The proofs above are complete as written. This appendix reports what was checked by
computation. All programs are in Python and use small parameters; they test the logic of the
algorithm and the identities in the proof, not the asymptotic bounds.

\paragraph{Tests of the author's implementation.}
All ordered lists of one to six items with weights in $\{1,2,4\}$ were queried at every integer
target from zero to the total, with budgets $1,2,3,5,8$: $75{,}635$ calls, of which $24{,}598$
were unresolved, and for each of these the bound $\CW_W(t)\ge(K+1)^2$ of \cref{R:lem:cut} was
verified. All $15{,}127$ complete queries agreed with enumeration and every returned witness
was checked. A further $1{,}586$ queries on seeded instances with $9$, $12$ and $16$ items,
including a control with all weights even, were run through the full algorithm; at budget two,
$475$ were decided by the full query, $805$ used a nonempty reserve, $54$ used a prefix search
without reserve, and $252$ remained unresolved at that budget. The program also checked the
discrete approximation of the filter, $4{,}092$ small hole sets against \cref{R:lem:shift}, a
control with correlated shifts, and three finite ladder examples.

\paragraph{Independent reimplementation.}
The bounded query and the algorithm were implemented a second time from the text alone.
\begin{itemize}
\item \Cref{R:lem:cut}: $3{,}115{,}812$ queries on $700$ random lists of at most nine items,
with weights up to $1000$ and zero weights allowed, at budgets $1,2,3,5,8,13,40$ and every
target up to the total plus one. Of these $1{,}287{,}046$ were unresolved; no definite answer
was wrong, and no unresolved query had fewer than $(K+1)^2$ masks below its target.
\item \Cref{R:lem:term}: $24{,}555$ queries at budget $2^{\lceil m/2\rceil}$, none unresolved.
\item \Cref{R:rem:details}: the variant that excludes position $j$ on both sides of the test
answered NO on $(1,1)$, $t=2$, $K=1$, and gave $352$ false NO answers in $14{,}454$ random
queries.
\item The algorithm: $23{,}987$ targets on $260$ lists of at most eleven items, including
repeated weights, zero weights, powers of two, all-even weights and $20$-bit weights; every
answer agreed with enumeration and every witness was verified.
\item Random instances with $\log M=\mathrm{round}(0.51n)$: for $n=14$ all $2{,}705$ targets of
three instances, for $n=18$ a sample of $1{,}685$ targets, for $n=22$ a sample of $715$
targets; no wrong answer, and the final budget never exceeded $32$, against $\sqrt M=45$ at
$n=22$ and $2^{n/2}=2048$.
\item \Cref{R:lem:tilt}: the bound $\CW\le2^F$, the one-item step, the identities at an interior
minimizer and identity~\eqref{R:eq:logP} on $300$ random lists.
\item The filter: $0\le W\le1$ with the stated support, the kernel formula against numerical
integration (maximal deviation $3\cdot10^{-10}$), and $\max_j\abs{k(j)}fj^2=0.101\le1$.
\item \Cref{R:lem:char} on $2{,}000$ random intervals and frequencies; \cref{R:lem:shift} on $400$
random hole sets, with the expectation computed exactly.
\item \Cref{R:lem:local} at $n=60$, $M=2^{10}$: the locally averaged point masses of the tilted
measure agree with the Gaussian density within $1\%$ at tilt $0$ and within $10\%$ at tilt
$3$ on $\abs{t-\mu}\le2M$; at tilt $8$ and $n=80$ the variance $V$ is only $0.71$ and the
agreement is loose, as expected at that size.
\item \Cref{R:prop:ladder} for $d=4,\dots,8$ with the smallest admissible odd prime
$q\ge2d+3$: the target lies below half the total, no solution exists, the arithmetic
progression is attained, and the smallest resolving budget in $60$ random orderings
exceeded $2^{\lceil d/2\rceil-2}-1$ in every case, reaching $151$ at $d=8$.
\end{itemize}

\section{Polynomial factors in Part II}\label{C:app:poly}

This appendix records a deliberately loose bound on the factor hidden by $\Ostar$. It assumes
worst-case comparison sorting, arithmetic on $O(\ell)$-bit words charged at $O(\ell^2)$ bit
operations, and fast integer multiplication~\cite{HvdH21} for the packed convolutions. The
bound is unsuitable for predicting running times.

\paragraph{Balanced representatives.}
With $c=6$, the number of rounds over all $K$ stages, and hence $\abs R$, satisfies
\[
   \abs R\;\le\;\min\{M,J\},\qquad
   J=K\,\ceil{18\,(1+m\sqrt K)(1+\ln M)}=O(m^5).
\]
Each round uses $O(m)$ convolutions of $O(M\ell)$-bit integers and $O(mM)$ further word
operations. The bit work for one packed product is $O(M\ell\log(2M\ell))$.

\paragraph{Choice of the multiplier.}
Put $h=\log_2M$. For the $w+h$ bits of $A$, two candidate values per bit and $w$ valuations
there are at most $4w(w+h)$ grouped sorts of $N$ records, plus $O(w+1)$ initial sorts. Records
are sorted by the pair consisting of the low input bits and the residue $au\bmod q$. For each
anchor $av\bmod q$ the elements with residue in the half-open window from $av-W$ up to, but
excluding, $av+W$ are counted by two binary searches in the sorted group, extended by its
copies shifted by $\pm q$. The total is $O((w+1)(w+h+1)\,N\log(2N))$ word operations, with no
explicit loop over pairs.

\paragraph{Right list.}
In each of the $m/2$ cuts the half-records are enumerated by support size, by the signs on the
support, and by the private mask, with polynomial delay; each list has length at most
$D=2^{3m/4+\ceil{b/2}}$. The histograms are computed in a first pass and the half-records are
regenerated once the rotation is fixed. Beyond the histograms, the number of bin probes and
inspected pairs is $O(mD(1+\abs Z)+V)$, with $V$ bounded by~\eqref{C:eq:V} and
$\abs Z\le4\abs R$.

\paragraph{Total.}
In trial $j$, after the factor $2^{\tau_j}$ is taken out, the remaining factor in the numbers
of inspected pairs, probes and stored records is $O(\ell^6)$; this includes a passing join,
because the budget $2^j$ is part of $2^{\tau_j}$. Sorting, the computation of the first
balanced cut and the ownership rule take $O(\ell^3)$ word operations per record or pair. With
$O(\ell^2)$ bit operations per word operation and $O(\ell)$ trials, counting takes
\[
    O\bigl(\ell^{14}\,\min\{2^{n/2},\ 2^{2n/5}\Delta^{2/5}\}\bigr)
\]
bit operations and working bits. This covers the smaller costs of the balanced
representatives and of the choice of the multiplier.

\section{Checks for Part II}\label{C:app:checks}

The proofs in \cref{C:sec:balance,C:sec:hash,C:sec:join,C:sec:prep,C:sec:alg} are complete as written.
This appendix reports what was checked beyond reading them. None of it replaces the proofs:
all programs are in Python, run on small instances, and test logic only, not running time.

\paragraph{Tests of the author's implementation.}
The conditional choices of \cref{C:lem:hash} were compared with an explicit enumeration of
pairs on 24 examples. The first-balanced-cut rule was tested on 41{,}887 supports, and eight
generators of half-records were compared on 54{,}072 pairs. For $M=256$, two trials inspected
$12{,}176$ of $17{,}424$ and $24{,}540$ of $34{,}848$ pairs before the removal of duplicates.

\paragraph{Independent reimplementation.}
The counting procedure of \cref{C:sec:balance,C:sec:hash,C:sec:join,C:sec:prep} was implemented a
second time from the text alone and compared with exhaustive counting on 480 instances with
$8\le n\le21$ and $m\in\{4,8\}$: instances with distinct sums, small weights with many
collisions, signed weights, repeated weights, powers of two, and weights equal to zero. All
480 counts agreed. Of these instances, 450 reached the join branch and 30 were settled by the
direct branch of \cref{C:lem:prep}. The occupancy bound of \cref{C:lem:hash} was asserted in all
450 join instances, the covering property of \cref{C:prop:balance}(ii) was checked over the whole
cube in 250 of them, and the bound $P\le2\kappa\,\DR$ of \cref{C:prop:kappa} held in all 150
instances in which it was evaluated. Omitting the ownership rule changed the count in 69 of
the 90 join instances on which this was tried. The reimplementation
uses simple quadratic-time routines for the hash and for the scores, so it tests the counting
rule and not the cost bounds. For \cref{C:ex:local} with $m=8$, $n=20$ it measured $\kappa=1$,
$P=1787$ and $\DR=17{,}100$ on an instance with $\Delta=164$.

\paragraph{Repeated words.}
\Cref{C:rem:dups} is not hypothetical. In the author's implementation, for the weights
$(1,2,4,9,128,256,512,1024,2048,4096)$ and $T=3$, the list of one residue before the
deletion step is $(3,4,8,3,10)$, with words written as integers; keeping the second copy of
$3$ produces two accepted pairs for the single solution. In the reimplementation, keeping
repeated words gave a wrong count on 3 of 200 random instances, and removing them gave none.

\section{Checks for Part III}\label{T:app:checks}

The algorithm cannot be executed with its actual parameters, since a block has at least
$200000$ positions. The bounds of \cref{T:thm:main} therefore rest on the proofs alone. This
appendix lists what was checked by computation; all programs are in Python.

\paragraph{Constants and tables.}
The constants $\cL_0$, $\cR_0$, the two identities in the proof of \cref{T:lem:lengths}, the
nine values of \cref{T:tab:resources}, the bound of \cref{T:lem:leaf} and the numerical
inequalities used in \cref{T:lem:spectrum} and \cref{T:prop:sparse} were recomputed with $60$
digits. The $132$ inequalities of \cref{T:sec:cert} were re-verified in interval arithmetic by a
program independent of the author's verifier, reading the parameters as they are printed in
\cref{T:tab:cert}.

\paragraph{Spectrum.}
For the smallest admissible group size $m=200000$, $d=29886$, the eigenvalues $f_j$ were
computed exactly from the integer Krawtchouk recurrence. The ratios $f_{j+1}/f_j$ are at
least $0.4658$ for $j\le0.14m$, the first nonpositive eigenvalue occurs at $j=28774$, and
$f_j^2\le2^{-0.04m}/16$ holds in the middle range with a margin of more than $30000$ bits in
the exponent.

\paragraph{Hash.}
\Cref{T:lem:collision} was compared with exhaustive enumeration: part~(i) in $2740$ cases and
part~(ii) in $4667$ cases with $M\le8$, $W\le16$; \cref{T:lem:carry} in $20000$ random cases.

\paragraph{Labels.}
\Cref{T:lem:triangular} was checked on $18384$ evaluations with random sets $D_I$.
\Cref{T:lem:labels} was checked for all words and queries of blocks with $k\le8$, with covers
built greedily: $87465$ pairs for seven triangular rules and $60515$ pairs for four direct
rules. \Cref{T:lem:tree} and the leaf-driven evaluation of \cref{T:sec:dfs} were checked on a
tree with three blocks in which rules and permutations depend on the path; the count agreed
with direct comparison over $464$ leaves.

\paragraph{Join.}
One batch of \cref{T:sec:rows,T:sec:hash,T:sec:join} was implemented for two blocks of six positions
and $23$ items: a translation satisfying~\eqref{T:eq:orient}, rows, hash with offset, the set
$R$, rotation, both filters and compatibility. On $24$ instances, half of them with signed
weights, all $140939$ matching pairs were solutions, and all $3275$ solutions whose active
part was a served centre were found. The inequality $E_r\le2(m+1)tN$ from the proof of
\cref{T:lem:rows}, the occupancy bound of the hash lemma and the bound $4\abs R/M$ on the sum of
the two retained fractions in the proof of \cref{T:lem:rotation} were asserted in every run. These tests concern the logic only, not the exponents.

\section{Checks for Part IV}\label{W:app:checks}

The proofs above are complete as written. This appendix reports what was checked by
computation. All programs are in Python and use small parameters; they test the logic of the
reduction, not its asymptotic size bounds.

\paragraph{Tests of the author's implementation.}
The program checks, for every retained prefix in the small tests, both the count and the
actual set of points. The numbers of cases were: $400$ merges of two rows with direct checks
of the scores; $474$ small lists with all targets up to the total plus one; $80$ signed
inputs; $75$ short equations with an artificially small digit length; $180$ merges with
adverse factor-two estimates; $100$ recoveries of a kernel from positivity; $350$ central
normalizations; and $36$ end-to-end runs through an oracle for central counts with $m=48$,
for the exact and for the approximate version. A run that forced both levels on the instance
$(5,-3,8)$ with target $5$ made $11590$ oracle calls.

\paragraph{Independent reimplementation.}
The reduction was implemented a second time from the text alone. In all cases below the
results agreed with exhaustive enumeration.
\begin{itemize}
\item \Cref{W:prop:merge}: $400$ pairs of rows in at most six variables, with coefficients up to
$40$ bits, including identically zero rows; the conservation law of \cref{W:lem:conservation}
was asserted at every step, and formula~\eqref{W:eq:scoresum} was compared with the definition
of the score in $400$ cases.
\item \Cref{W:cor:many}: $60$ families of two to four rows; the norm bound held, and the
requests exceeded $N+1+2u$ bits by at most four.
\item \Cref{W:lem:central}: $347$ lists; $\Dm(a)=2\,\Cn(w,t)$ in every case.
\item \Cref{W:prop:inner} with a small digit length: $68$ equations, up to $14$ variables after
the carries are added.
\item \Cref{W:prop:outer}: $140$ instances with up to four items and weights of up to $45$
bits, including negative, repeated and zero weights.
\item Both levels together on six instances ($22997$ oracle calls), and $36$ equations for
which every request was answered literally by a central count with $m=30$.
\item \Cref{W:lem:mergeapprox}: $180$ pairs with estimates chosen adversely within the allowed
factor; the merged row was exact in every case.
\item \Cref{W:thm:approx}: $100$ instances, $68$ of them solvable, decided from adverse
estimates only; every reported solution was verified.
\end{itemize}

\section{Verification status and use of AI tools}\label{app:status}

This section states, for the whole paper, what has been checked and how. The preceding
appendices give the details for each part.

\paragraph{Human-readable proofs.}
Every statement used in the four parts is proved in the text. The proofs were developed in
many rounds of drafting and adversarial checking and were then read line by line and
rederived for the present version; the errors and gaps found in that process were repaired
and are not present here. The results have not been refereed.

\paragraph{Independent reimplementation.}
For each part, the algorithm or reduction was implemented a second time from the text alone
and compared with exhaustive enumeration on small instances
(\cref{R:app:checks,C:app:checks,T:app:checks,W:app:checks}). These programs test the logic.
They cannot test exponents: the constructions of Parts I and III become meaningful only at
sizes far beyond computation. The numerical certificate of Part III was recomputed
independently with interval arithmetic.

\paragraph{Formal verification.}
A Lean~4 development accompanies the project. It does \emph{not} formalize any of the four
main theorems, and none of the resource bounds. For each part one component statement has
been checked. The sources target Lean~4.19.0 with Mathlib~v4.19.0; the checks were run in
earlier audits on one machine, and no independent kernel review has been performed:

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{0.7cm}p{5.0cm}p{5.0cm}p{2.9cm}@{}}
\toprule
Part & Lean declaration & What it states & Premises\\
\midrule
I & \texttt{ReserveAudit.after\_draw} & A conditional probability bound for the reserve
argument; the probability of an initial failure remains a separate term & eleven, listed
explicitly\\
II & \texttt{Owners.conservation} & A counting identity for finite sets of records and
ownership maps, accounting for omissions and duplicates & none\\
III & \texttt{DecisionAudit.canonical} & Two equivalent formulations of the existence of a
solution chosen by a fixed rule, for an arbitrary predicate & none\\
IV & \texttt{GramAudit.equality\_support} & A membership test for a finite set based on a Gram
matrix & one: a given row vanishes exactly on the set\\
\bottomrule
\end{tabular}
\end{center}

\noindent
These statements are generic or conditional. They support confidence in individual steps, not
in the theorems. The natural next targets for formalization are the short deterministic cores:
the cut lemma (\cref{R:lem:cut}), the ownership bijection of Part II, the certificate
inequalities of Part III and the merge lemma (\cref{W:prop:merge}).

\paragraph{Use of AI tools.}
The author directed the research, chose the questions, requested and reviewed revisions, and
takes responsibility for the content. Proof ideas, parameter searches, program code, tests,
the Lean development and drafts were produced in interaction with OpenAI ChatGPT and Codex.
Anthropic's Claude and Google's Gemini contributed mathematical ideas and checked arguments.
Claude was also used for an independent reading and rederivation of the proofs, for the
independent reimplementations and the recomputation of the certificate, for the comparison
with related work, and for the exposition of this consolidated version. AI-assisted readings
and checks are not independent peer review. Final author review of this version is pending.

\end{document}